%% file: main.tex
\pdfoutput=1
\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,booktabs,array}
\usepackage{graphicx,xcolor}
\usepackage{tikz,multirow,needspace}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,
  urlcolor=blue!45!black]{hyperref}
\hypersetup{
  pdftitle={The Computational Power of Quantum Hidden Variables},
  pdfauthor={MohammadTaghi Hajiaghayi and Danny Mittal}
}
\setlist{itemsep=2pt,topsep=4pt}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb{E}}
\newcommand{\F}{\mathbb{F}}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\C}{\mathbb{C}}
\newcommand{\eps}{\varepsilon}
\newcommand{\1}{\mathbf{1}}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\bra}[1]{\langle#1|}

\newcommand{\ketbra}[2]{|#1\rangle\langle#2|}

\newcommand{\op}{\mathrm{op}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\poly}{\operatorname{poly}}

\newcommand{\dist}{\operatorname{dist}}

\newcommand{\class}[1]{\mathsf{#1}}
\newcommand{\Pcls}{\class{P}}
\newcommand{\NP}{\class{NP}}
\newcommand{\coNP}{\class{coNP}}
\newcommand{\BPP}{\class{BPP}}
\newcommand{\BQP}{\class{BQP}}
\newcommand{\PP}{\class{PP}}
\newcommand{\GapP}{\class{GapP}}
\newcommand{\ParityP}{\oplus\class{P}}

\newcommand{\SZK}{\class{SZK}}
\newcommand{\QSZK}{\class{QSZK}}
\newcommand{\AM}{\class{AM}}
\newcommand{\coAM}{\class{coAM}}

\newcommand{\QCMA}{\class{QCMA}}
\newcommand{\QMA}{\class{QMA}}
\newcommand{\PSPACE}{\class{PSPACE}}
\newcommand{\EXP}{\class{EXP}}
\newcommand{\NEXP}{\class{NEXP}}

\newcommand{\BP}{\class{BP}}
\newcommand{\DQP}{\class{DQP}}
\newcommand{\DQPcom}{\class{DQP}_{\mathrm{com}}}
\newcommand{\DQPdep}{\class{DQP}_{\mathrm{dep}}}
\newcommand{\CDQP}{\class{CDQP}}
\newcommand{\PDQP}{\class{PDQP}}

\newcommand{\DQMA}{\class{DQMA}}
\newcommand{\PDQMA}{\class{PDQMA}}

\newcommand{\CNOT}{\mathrm{CNOT}}
\newcommand{\Toffoli}{\mathrm{Toffoli}}
\newcommand{\Gset}[1]{\mathcal{G}_{#1}}

\title{\vspace{-1.0em}The Computational Power of Quantum Hidden Variables}
\author{MohammadTaghi Hajiaghayi\thanks{University of Maryland, College Park. Email: \texttt{hajiaghayi@gmail.com}.}
\and Danny Mittal\thanks{University of Maryland, College Park. Email: \texttt{dannymittal@gmail.com}.}}
\date{}

\begin{document}
\pagenumbering{roman}
\maketitle

\begin{abstract}
\input{sections/abstract}
\end{abstract}

\thispagestyle{empty}
\newpage
\pagenumbering{arabic}

\input{sections/intro}
\input{sections/models}
\input{sections/fourier_np}
\input{sections/cdqp_pdqp}
\input{sections/gate_search_oracle}
\input{sections/robust_theories}
\input{sections/counting}
\input{sections/search_lower}
\input{sections/qcma}
\input{sections/random_oracle}
\input{sections/open}

\section*{Acknowledgments}
The proofs of the main results were obtained with the assistance of AI models, primarily
GPT-6.3 Astra, with paper drafting assisted by Gemini 4 Neon and GPT-6.3 Astra.

\bibliographystyle{plainnat}
\bibliography{refs}

\appendix
\input{sections/appendix}

\end{document}

%% file: sections/abstract.tex
Aaronson (Phys.\ Rev.\ A 2005) introduced $\DQP$ (Dynamical Quantum Polynomial-time) to capture
sampling a single trajectory of a hidden-variable theory under \emph{indifference} and
\emph{robustness}. He showed $\SZK \subseteq \DQP$, gave an $O(N^{1/3})$-query search algorithm,
and claimed an $\Omega(N^{1/3})$ step lower bound implying $\NP^O \not\subseteq \DQP^O$.
Aaronson, Bouland, Fitzsimons, and Lee (ITCS 2016) found a flaw in that lower bound, introduced
non-collapsing measurements ($\PDQP$) and gate-level indifference ($\CDQP$), proved
$\SZK \subseteq \PDQP \subseteq \BPP^{\PP}$ and $\Omega(N^{1/4})$ search lower bounds for both
models, and left open the search complexity of $\DQP$, the relation among $\PDQP$, $\CDQP$, and
$\DQP$, and any upper bound on $\DQP$ below $\EXP$; the latter two questions were also highlighted
by Aaronson, Grewal, Iyer, Marshall, and Ramachandran (FSTTCS 2025). Meanwhile, Miloschewsky and
Podder (CCC 2025) tightened $\PDQP$ search to $\widetilde{\Theta}(N^{1/3})$, and Bouland, Chen,
Holden, Thaler, and Vasudevan (FOCS 2017, SICOMP 2020) showed that any containment of $\PDQP$ or
$\DQP$ in $\PP$ must be non-relativizing.

We resolve these questions, showing that the power of quantum hidden variables depends on the
granularity of indifference and the quantifier order in the definition of $\DQP$.

First, whole-circuit $\DQP$ is exponentially stronger for unstructured search than previously
believed and contains $\NP$. On an $N = 2^n$-item database with no classical reads, one controlled
phase query recovers a unique mark \emph{with certainty}, two queries solve zero-or-one search,
and $O(\log N)$ queries ($O(n^2\log n\log\log n)$ time, $O(n)$ qubits) decide arbitrary
nonemptiness. Under common thresholds, one-query zero-or-one search requires $\Omega(N)$
transitions (matching an $O(N)$-transition upper bound), and arbitrary nonemptiness requires
$\Omega(\log N)$ queries for polynomial-length histories. Consequently,
$\BP\cdot\Pcls_{\parallel}^{\NP} \subseteq \DQP$ (in particular, the classes $\NP$, $\coNP$,
$\AM$, and $\coAM$ all lie in $\DQP$) and $\NP^O \subseteq \DQP^O$ for every oracle $O$.

Second, restricting indifference to individual gates sharply changes the model. In gate-level
$\CDQP$ with controlled phase queries, unstructured search has optimal tradeoff
$Q^2 T = \Theta(N)$ and total cost $Q + T = \Theta(N^{1/3})$, tightening the $\Omega(N^{1/4})$
bound of Aaronson et al.\ (ITCS 2016). Via a single-rule compiler and hidden-label mixing, we
prove $\PDQP^O \subseteq \CDQP^O \subseteq \DQP^O$ for every oracle $O$, characterize $\PDQP$ and
$\CDQP$ in a common \emph{coordinate circuit-Dieks} model ($O(\log n)$ versus unrestricted
temporarily protected bits per circuit), and build one oracle $O$ witnessing
$\PDQP^O \subsetneq \CDQP^O \subsetneq \DQP^O$ and the sharpness of this logarithmic threshold
against $\PDQP^O$.

Third, we distinguish Aaronson's two eventual-threshold conventions: a common threshold ($\DQPcom$)
versus a theory-dependent threshold ($\DQPdep$). Under $\DQPcom$, robustness is redundant and
$\DQPcom \subseteq \BPP^{\PP} \subseteq \PP^{\PP}$. Under $\DQPdep$, robustness yields
$\QCMA \subseteq \DQPdep$, while unconditionally
$\DQPdep \subseteq \BPP^{\Sigma_2^{\Pcls,\PP}} \subseteq \Pcls^{\PP^{\PP}}$ (or $\BPP^{\PP}$ for
single-list controllers with stable ordinary support components at inverse-polynomial precision).
Finally, for a random oracle $O$, a single indifferent robust theory witnesses
$\PP^O, \ParityP^O, \Sigma_2^{\Pcls,O} \not\subseteq \DQPdep^O$ and, for every polynomially
bounded, unary polynomial-time computable budget $q$, the sharp threshold
$\Pcls^{O,\NP^O[q(n)]} \subseteq \DQPdep^O \iff q(n) = O(\log n)$.

%% file: sections/intro.tex
\section{Introduction}\label{sec:intro}

Suppose that, in addition to observing the outcome of a quantum computation at the end, we could
observe the entire trajectory of a hidden variable associated with the computation as it evolves
without collapse. Standard quantum mechanics determines the marginal Born distribution of a
computational-basis measurement at every instant, but says nothing about how outcomes at
different times are correlated. A \emph{hidden-variable theory} supplies those correlations: in
dimension $D$, it maps each pre-step density matrix $\rho$ and unitary evolution $U$ to a
column-stochastic transition matrix $S(\rho, U)$ carrying the incoming Born distribution
$p = \diag(\rho)$ to the outgoing Born distribution $q = \diag(U\rho U^*)$.

Aaronson~\cite{Aaronson05} asked which computational problems become tractable if a polynomial-time
algorithm can sample one Markov history of such hidden basis labels along a prearranged list of
polynomial-size quantum circuits. Because an unrestricted theory could simply draw independent
samples at every step (or, at the other extreme, encode arbitrary uncomputable transitions),
Aaronson imposed two physical axioms on every admissible theory: \emph{indifference}, requiring
that whenever $U$ is block diagonal with respect to a partition of the computational basis, $S$
assigns zero transition probability across different blocks; and \emph{polynomial robustness},
requiring the joint transition matrix $J(\rho,U) = S(\rho,U)D_p$ (where $D_p$ is the diagonal
matrix with entries $p$) to vary continuously in $(\rho,U)$ with an inverse-polynomial modulus in
the Hilbert-space dimension $D$. The resulting complexity class $\DQP$ (Dynamical Quantum
Polynomial-time) consists of all languages decided with error at most $1/3$ by a single
deterministic polynomial-time controller that works against \emph{every} indifferent robust
hidden-variable theory.

Aaronson~\cite{Aaronson05} proved that $\BQP \cup \SZK \subseteq \DQP$ (including problems such as
Graph Isomorphism and Approximate Shortest Vector), gave an $O(N^{1/3})$-query algorithm for
unstructured search on $N$ items (improving on Grover's $\Theta(\sqrt{N})$ bound~\cite{Grover96,BennettBBV97}),
and claimed a matching $\Omega(N^{1/3})$ lower bound on computation steps, which would imply
$\NP^O \not\subseteq \DQP^O$ relative to an oracle. For a decade, $\DQP$ was accordingly viewed
as sitting ``just above $\BQP$'' and strictly below $\NP$ in the black-box setting.

In 2016, Aaronson, Bouland, Fitzsimons, and Lee~\cite{AaronsonBFL16} uncovered an error in
Aaronson's lower-bound proof, which inferred closeness of entire transition histories from
closeness of single-time marginals. In $\DQP$, indifference is applied to the \emph{whole unitary}
$U_t$ of each submitted circuit, and cancellations among elementary gates can create block
structure in $U_t$ that is invisible gate by gate. To recover a clean model below $\NP$ relative
to an oracle, they introduced two alternatives: $\PDQP$ (Product Dynamical Quantum
Polynomial-time), where ordinary collapsing measurements are supplemented by non-adaptive
\emph{non-collapsing} samples drawn independently from the post-measurement pure states, and
$\CDQP$ (Circuit-indifferent $\DQP$), where indifference is required only for partitions
preserved by \emph{every elementary gate} of a circuit individually, with no robustness axiom.
They proved $\SZK \subseteq \PDQP \subseteq \BPP^{\PP}$ and established $\Omega(N^{1/4})$ search
lower bounds for both $\PDQP$ and $\CDQP$ (so $\NP^O \not\subseteq \PDQP^O$ and
$\NP^O \not\subseteq \CDQP^O$). Subsequently, Bouland, Chen, Holden, Thaler, and
Vasudevan~\cite{BoulandCHTV19} constructed an oracle with $\SZK^O \not\subseteq \PP^O$ (showing
that any proof of $\PDQP \subseteq \PP$ or $\DQP \subseteq \PP$ must be non-relativizing),
Miloschewsky and Podder~\cite{MiloschewskyP25} tightened unstructured search in $\PDQP$ to
$\widetilde{\Theta}(N^{1/3})$ (in combined queries and non-collapsing samples),
Aaronson~\cite{Aaronson18} showed $\PDQP/\mathsf{qpoly} = \mathsf{ALL}$,
Bassirian and Marwaha~\cite{BassirianM24} studied superposition detection and proved
$\PDQMA = \NEXP$, and Aaronson, Grewal, Iyer, Marshall, and Ramachandran~\cite{AaronsonGIMR25}
established $\PDQMA = \DQMA = \NEXP$.

Yet the original questions about $\DQP$ itself remained wide open~\cite{AaronsonBFL16,AaronsonGIMR25}:
\begin{itemize}
  \item What is the true query complexity of unstructured search in whole-circuit $\DQP$, and can
  $\NP^O$ be separated from $\DQP^O$?
  \item How are $\PDQP$, $\CDQP$, and $\DQP$ related? In particular, does $\PDQP \subseteq \DQP$,
  and is $\CDQP$ strictly stronger than $\PDQP$ relative to an oracle?
  \item Can the trivial $\EXP$ upper bound on $\DQP$~\cite{Aaronson05} be improved to $\PSPACE$
  or to the counting hierarchy, matching $\PDQP \subseteq \BPP^{\PP}$?
  \item What is the exact search complexity of gate-level $\CDQP$?
\end{itemize}

\subsection{Our results}\label{sec:our-results}

We answer all four questions. Aaronson's whole-circuit $\DQP$ model contains $\NP$---in fact, it
contains $\BP\cdot\Pcls_{\parallel}^{\NP}$, the bounded-error randomized closure of polynomial time
with non-adaptive (parallel) $\NP$ queries---and solves unstructured search with exponentially
fewer queries than $\BQP$, $\PDQP$, or $\CDQP$. At the same time, whole-circuit $\DQP$ still lies
inside the counting hierarchy and obeys sharp random-oracle limitations on adaptive $\NP$ queries.
Comparing $\DQP$ with $\CDQP$ and $\PDQP$ isolates the exact sources of this power: whole-unitary
indifference versus gate-level indifference, together with how polynomial robustness interacts with
the quantifier order in the definition of $\DQP$.

\paragraph{Two quantifier conventions for $\DQP$.}
Before stating our theorems, we make explicit a subtle ambiguity in the original literature. Write
$\mathcal H$ for the family of all indifferent, polynomially robust hidden-variable theories, and
$p_{A,\mathcal T}(x)$ for the probability that a deterministic polynomial-time controller $A$
decides $x$ correctly under theory $\mathcal T$.
\begin{itemize}
  \item In \emph{common-threshold $\DQP$}, written $\DQPcom$, one length threshold $n_0$ works
  simultaneously for all theories:
  $\exists A\,\exists n_0\,\forall \mathcal T\in\mathcal H\,\forall n\ge n_0\,\forall x\in\{0,1\}^n,\;
  p_{A,\mathcal T}(x) \ge 2/3$. This is the literal quantifier order in
  \cite[Section~VI]{Aaronson05}.
  \item In \emph{theory-dependent $\DQP$}, written $\DQPdep$, the threshold may depend on the
  theory (in particular, on its continuity polynomial):
  $\exists A\,\forall \mathcal T\in\mathcal H\,\exists n_0(\mathcal T)\,\forall n\ge n_0(\mathcal T)\,
  \forall x\in\{0,1\}^n,\; p_{A,\mathcal T}(x) \ge 2/3$. This matches the remarks following
  Aaronson's definition (and his gate-set independence proof) as well as
  \cite[Appendix~A.1]{AaronsonBFL16}.
\end{itemize}
Clearly $\DQPcom \subseteq \DQPdep$. Keeping the two conventions distinct reveals a clean
structural split, summarized in Figure~\ref{fig:classes} and Table~\ref{tab:quantifiers}. We also
adopt \emph{ordinary} block-diagonal indifference (invariant basis subsets, as in
\cite[Section~III]{Aaronson05} and~\cite{AaronsonBFL16}) as our primary axiom, and note where our
constructed theories satisfy the stronger \emph{generalized} (bipartite) block-diagonal axiom of
the preprint \texttt{quant-ph/0408119}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  box/.style={draw,rounded corners=2pt,inner sep=4.5pt,font=\small,minimum height=0.72cm},
  inc/.style={-{Stealth[length=2.2mm]},thick}]
\node[box] (pdqp) at (0,0) {$\PDQP$};
\node[box] (cdqp) at (3.2,0) {$\CDQP$};
\node[box] (dqpcom) at (6.8,0) {$\DQPcom$};
\node[box] (dqpdep) at (10.6,0) {$\DQPdep$};

\node[box] (np) at (6.8,-1.6) {$\BP\cdot\Pcls_{\parallel}^{\NP}$};
\node[box] (qcma) at (10.6,-1.6) {$\QCMA$};

\node[box] (bpppp) at (6.8,1.6) {$\BPP^{\PP}$};
\node[box] (c3p) at (10.6,1.6) {$\BPP^{\Sigma_2^{\Pcls,\PP}}\subseteq\Pcls^{\PP^{\PP}}$};

\draw[inc] (pdqp) -- node[above,font=\scriptsize]{Thm.~\ref{thm:intro-models}} node[below,font=\scriptsize]{$\neq^O$} (cdqp);
\draw[inc] (cdqp) -- node[above,font=\scriptsize]{Prop.~\ref{prop:cdqp-in-dqp}} node[below,font=\scriptsize]{$\neq^O$} (dqpcom);
\draw[inc] (dqpcom) -- (dqpdep);

\draw[inc] (np) -- node[right,font=\scriptsize]{Thm.~\ref{thm:intro-np}} (dqpcom);
\draw[inc] (qcma) -- node[right,font=\scriptsize]{Thm.~\ref{thm:intro-robust}} (dqpdep);

\draw[inc] (dqpcom) -- node[right,font=\scriptsize]{Thm.~\ref{thm:intro-counting}} (bpppp);
\draw[inc] (dqpdep) -- node[right,font=\scriptsize]{Thm.~\ref{thm:intro-counting}} (c3p);
\draw[inc] (bpppp) -- (c3p);
\end{tikzpicture}
\caption{Containment relationships established in this paper. An arrow $A\to B$ denotes
$A \subseteq B$; arrows labeled $\neq^O$ are simultaneously separated relative to a single Boolean
oracle $O$ (Theorem~\ref{thm:intro-models}). Under a random oracle $O$, for every polynomially
bounded, unary polynomial-time computable budget $q$, $\Pcls^{O,\NP^O[q]}\subseteq\DQPdep^O$
holds if and only if $q = O(\log n)$, and $\PP^O, \ParityP^O, \Sigma_2^{\Pcls,O} \not\subseteq \DQPdep^O$
(Theorem~\ref{thm:intro-random}).}
\label{fig:classes}
\end{figure}

Our first theorem refutes the conjectured oracle separation $\NP^O \not\subseteq \DQP^O$ and places
not only $\NP$ but also $\BP\cdot\Pcls_{\parallel}^{\NP}$ inside $\DQPcom$.

\begin{theorem}[$\NP$ and parallel $\NP$ in whole-circuit $\DQP$; Section~\ref{sec:fourier-np}]\label{thm:intro-np}
Under both threshold conventions (and under every indifferent theory, without requiring robustness),
\[
  \BP\cdot\Pcls_{\parallel}^{\NP} \subseteq \DQPcom,
  \qquad\text{and in particular}\qquad
  \NP \cup \coNP \cup \AM \cup \coAM \subseteq \DQPcom.
\]
Moreover, for every Boolean oracle $O$,
\[
  \NP^O \subseteq \DQPcom^O
  \qquad\text{and}\qquad
  \Pcls^{O,\NP^O[O(\log n)]} \subseteq \DQPcom^O.
\]
\end{theorem}

Our second theorem determines the unstructured search complexity of whole-circuit $\DQP$ and
contrasts it directly with gate-level $\CDQP$, where imposing indifference gate by gate restores
a cube-root barrier. Table~\ref{tab:search} summarizes the resulting separation across models.

\begin{theorem}[Optimal search in whole-circuit $\DQP$ versus gate-level $\CDQP$; Sections~\ref{sec:fourier-np}, \ref{sec:gate-search}, \ref{sec:search-lower}, and Appendix~\ref{app:arith}]\label{thm:intro-search}
Let $N = 2^n$ ($n\ge 1$) and consider a Boolean database $f\colon \{0,1\}^n \to \{0,1\}$ accessed
solely via $Q$ controlled phase queries inside a single history of $T$ observed circuits, with no
classical database reads.
\begin{enumerate}
  \item \emph{Whole-circuit $\DQP$:} Under every indifferent theory (without robustness):
  \begin{itemize}
    \item If $f$ has a unique marked address, $Q = 1$ query and $T = 2$ circuits recover it with
    probability $1$ (in $O(n\log n\log\log n)$ total time and $O(n)$ qubits).
    \item If $f$ has zero or one marked address, $Q = 2$ queries recover the mark when present and
    report absence with probability at least $3/4$ (in $O(n\log n\log\log n)$ total time and
    $O(n)$ qubits). In contrast, with $Q = 1$ query, even deciding empty versus singleton
    databases requires $T = \Omega(N)$ transitions under common thresholds, matching an
    $O(N)$-transition upper bound.
    \item For polynomially many observed transitions, deciding arbitrary nonemptiness with error
    at most $1/3$ has optimal internal-query complexity $\Theta(\log N)$: for every fixed integer
    $a \ge 1$ under common thresholds, histories with $T \le n^a$ require $Q = \Omega_a(n)$
    internal queries, whereas $Q = O(n)$ queries and $T = O(n)$ observed circuits suffice (in
    $O(n^2\log n\log\log n)$ total time and $O(n)$ qubits).
  \end{itemize}
  \item \emph{Gate-level $\CDQP$:} Distinguishing empty from singleton databases with error at
  most $1/3$ requires $Q^2 T = \Omega(N)$ and $Q + T = \Omega(N^{1/3})$ (even with arbitrary
  oracle-independent gates; the $Q + T = \Omega(N^{1/3})$ bound also extends to designated
  elementary XOR queries, Appendix~\ref{app:xor}). Conversely, for every integer
  $1 \le q \le \lceil\sqrt N\rceil$, a fixed $\CDQP$ circuit list over $\Gset{1} = \{H,T,X,\CNOT\}$
  using $Q = O(q)$ queries and $T = O(N/q^2)$ observed circuits solves arbitrary-set search with
  error at most $1/3$; in particular, the optimal query-transition tradeoff is $Q^2 T = \Theta(N)$
  (for $Q \le \sqrt{N}$) and the optimal total cost is $Q + T = \Theta(N^{1/3})$.
\end{enumerate}
\end{theorem}

\begin{table}[t]
\centering
\small
\setlength{\tabcolsep}{4.5pt}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}l l l l@{}}
\toprule
Model (resource metric) & Unique search & Zero-or-one search & Arbitrary nonemptiness \\
\midrule
$\BQP$ (queries)~\cite{Grover96,BennettBBV97,BoyerBHT98} & $\Theta(\sqrt N)$ & $\Theta(\sqrt N)$ & $\Theta(\sqrt N)$ \\
$\PDQP$ (queries $+$ samples)~\cite{AaronsonBFL16,MiloschewskyP25} & $\widetilde\Theta(N^{1/3})$ & $\widetilde\Theta(N^{1/3})$ & $\widetilde\Theta(N^{1/3})$ \\
$\CDQP$ (phase queries $Q$, steps $T$) & $Q^2 T = \Theta(N)$ & $Q^2 T = \Theta(N)$ & $Q + T = \Theta(N^{1/3})$ \\
$\DQP$ (phase queries $Q$, steps $T$) & \textbf{$Q=1$, exact} & \textbf{$Q=2$} ($Q=1 \Rightarrow T=\Omega(N)$) & \textbf{$Q=\Theta(\log N)$} (poly $T$) \\
\bottomrule
\end{tabular}
\caption{Optimal unstructured search bounds on $N = 2^n$ items with no classical reads (Theorem~\ref{thm:intro-search} for $\CDQP$ and $\DQP$). In $\CDQP$, $Q^2 T = \Theta(N)$ denotes the optimal query-transition tradeoff for $1\le Q\le\sqrt{N}$; unique-search lower bounds follow from zero-or-one decision by adding one final verification query. In whole-circuit $\DQP$, lower bounds hold under common thresholds, and $Q=1$ is matched by an $O(N)$-transition algorithm.}
\label{tab:search}
\end{table}

Our third theorem determines the exact structural and relativized relationship among $\PDQP$,
$\CDQP$, and $\DQP$, answering the first open question of~\cite{AaronsonGIMR25} ($\PDQP \subseteq \DQP$)
and showing that both inclusions in $\PDQP \subseteq \CDQP \subseteq \DQPcom$ are strict relative
to a single Boolean oracle.

\begin{theorem}[Model hierarchy and coordinate characterization; Sections~\ref{sec:cdqp-pdqp} and~\ref{sec:gate-search}]\label{thm:intro-models}
For every Boolean oracle $O$,
\[
  \PDQP^O \subseteq \CDQP^O \subseteq \DQPcom^O \subseteq \DQPdep^O.
\]
More precisely, fixed-gate $\CDQP$ is characterized by a single explicit transition rule (the gate
rule), and for every integer $s \ge 1$ given in unary $1^s$, every $\PDQP^O$ query compiles in
deterministic polynomial time (with no additional oracle queries) into a single $\CDQP^O$ history
over $\Gset{1}$ whose selected boundary data are within $2^{-s}$ in total variation of the
$\PDQP^O$ output under every circuit-indifferent theory.

Moreover, both $\PDQP^O$ and $\CDQP^O$ are characterized by \emph{coordinate circuit-Dieks
histories} over the gate set $\Gset{2} = \{H,T,X,\CNOT,\Toffoli\}$ (Definition~\ref{def:coord-dieks}):
unrestricted temporary protection of coordinates gives $\CDQP^O$, whereas $O(\log n)$ temporarily
protected qubits per circuit gives $\PDQP^O$.
Finally, there exists a single Boolean oracle $O$ such that
\[
  \PDQP^O \subsetneq \CDQP^O \subsetneq \DQPcom^O,
\]
and simultaneously, for every polynomially bounded nonnegative integer budget $b(n)$ computable in
polynomial time on unary input $1^n$ with $b(n)/\log_2(n+2)$ unbounded, a three-circuit coordinate
circuit-Dieks history with at most $b(n)$ temporarily protected bits decides a unary language
outside $\PDQP^O$.
\end{theorem}

Our fourth theorem improves the classical upper bound on whole-circuit $\DQP$ from $\EXP$ into
the counting hierarchy under both quantifier conventions.

\begin{theorem}[Counting-hierarchy upper bounds; Section~\ref{sec:counting}]\label{thm:intro-counting}
For common-threshold $\DQP$,
\[
  \DQPcom \subseteq \BPP^{\PP} \subseteq \PP^{\PP}.
\]
For theory-dependent $\DQP$,
\[
  \DQPdep \subseteq \BPP^{\Sigma_2^{\Pcls,\PP}} \subseteq \Pcls^{\PP^{\PP}}.
\]
Moreover, for a standard single-list controller under $\DQPdep$, if every submitted whole unitary
$U$ of dimension $D$ has ordinary support components stable under deleting entries smaller than
$D^{-a}$ for a fixed $a \ge 1$, or alternatively has at most $p(n)$ distinct entry moduli for a
fixed polynomial $p$, then the language lies in $\BPP^{\PP}$. Both general upper bounds extend to
polynomial-time quantum controllers making polynomially many adaptive classical history requests.
\end{theorem}

Our fifth theorem explains why the quantifier order interacts directly with the robustness axiom.
Recall that $\QCMA$ is the class of languages verifiable by a polynomial-time quantum verifier with
a classical witness.

\begin{theorem}[The role of robustness and $\QCMA$; Sections~\ref{sec:robust} and~\ref{sec:qcma}]\label{thm:intro-robust}
Under the common-threshold convention, dropping the polynomial robustness axiom leaves $\DQPcom^O$
unchanged for every Boolean oracle $O$ (Proposition~\ref{prop:robust-redundant}). Under the
theory-dependent convention, however, robustness can be exploited algorithmically to yield
\[
  \QCMA \subseteq \DQPdep,
\]
and for total languages $\Pcls^{\BQP,\,\QCMA[O(\log n)]} \subseteq \DQPdep$ (even with one final
parallel batch of polynomially many $\QCMA$ queries followed by adaptive $\BQP$ queries).
\end{theorem}

\begin{table}[t]
\centering
\small
\setlength{\tabcolsep}{4.5pt}
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}l c c@{}}
\toprule
Statement & $\DQPcom$ & $\DQPdep$ \\
\midrule
$\PDQP \subseteq \CDQP \subseteq \cdot$ and $\BP\cdot\Pcls_{\parallel}^{\NP} \subseteq \cdot$ & Proved (Thms.~\ref{thm:intro-np}, \ref{thm:intro-models}) & Proved \\
Robustness is computationally redundant & Proved (Prop.~\ref{prop:robust-redundant}) & Open \\
$\QCMA \subseteq \cdot$ & Open & Proved (Thm.~\ref{thm:intro-robust}) \\
$\cdot \subseteq \BPP^{\PP}$ & Proved (Thm.~\ref{thm:intro-counting}) & Open (uncond.: $\BPP^{\Sigma_2^{\Pcls,\PP}}$) \\
$Q=1$ zero-or-one search requires $T = \Omega(N)$ & Proved (Thm.~\ref{thm:intro-search}) & Open \\
Arbitrary nonemptiness $Q = \Omega(\log N)$ (poly $T$) & Proved (Thm.~\ref{thm:intro-search}) & Open \\
Random-oracle frontier (computable $q$, $\PP$, $\ParityP$, $\Sigma_2^{\Pcls}$) & Proved (Thm.~\ref{thm:intro-random}) & Proved (Thm.~\ref{thm:intro-random}) \\
\bottomrule
\end{tabular}
\caption{Status of our main structural and black-box results under common thresholds ($\DQPcom$)
versus theory-dependent thresholds ($\DQPdep$).}
\label{tab:quantifiers}
\end{table}

Finally, our sixth theorem shows that the inclusions in Theorem~\ref{thm:intro-np} sit right at
the relativizing boundary of whole-circuit $\DQP$, even under $\DQPdep$: one single robust theory
witnesses a sharp logarithmic threshold for adaptive $\NP$ queries and rules out relativizing
inclusions of $\PP$, $\ParityP$, and $\Sigma_2^{\Pcls}$.

\begin{theorem}[The random-oracle frontier; Section~\ref{sec:random-oracle}]\label{thm:intro-random}
Let $O$ be a uniformly random Boolean oracle. With probability $1$, a single indifferent robust
hidden-variable theory $\mathcal T_O \in \mathcal H$ simultaneously witnesses that
\[
  \PP^O \not\subseteq \DQPdep^O, \qquad
  \ParityP^O \not\subseteq \DQPdep^O, \qquad
  \Sigma_2^{\Pcls,O} \not\subseteq \DQPdep^O,
\]
and, simultaneously for every polynomially bounded nonnegative integer query budget $q(n)$
computable in polynomial time on unary input $1^n$,
\[
  \Pcls^{O,\NP^O[q(n)]} \subseteq \DQPdep^O
  \quad\Longleftrightarrow\quad
  q(n) = O(\log(n+2)).
\]
\end{theorem}

\subsection{Overview of techniques}\label{sec:tech-overview}

\paragraph{How one query reveals a marked item.}
The core construction behind Theorems~\ref{thm:intro-np} and~\ref{thm:intro-search} is a
two-circuit experiment whose marginal Born distributions reveal nothing about the marked address,
yet whose joint transition under every indifferent theory reveals it with certainty. Embed $n$-bit
addresses into a binary finite field $F$ of order $q = 2^m$ and let $\ell\colon F\to\F_2$ be the
first coordinate. On data pairs $(a,b)\in F^2$, the first circuit prepares the uniform state
$\ket{\psi_0}$ on $\ell(b) = 0$. Using one controlled phase query in the Fourier basis of $F^2$,
the second circuit implements the reflection
\[
  U_f = Z\bigl(I - 2P_f\bigr)Z,
\]
where $Z\ket{a,b} = (-1)^{\ell(b)}\ket{a,b}$ and $P_f$ projects onto the origin $(0,0)$ together
with every Fourier line $\{(u, u x) : u \ne 0\}$ whose slope $x$ encodes a marked address. For
\emph{every} database $f$, $P_f$ fixes the uniform state $\ket{\omega}$ and annihilates
$Z\ket{\omega}$, so $U_f$ sends $\ket{\psi_0} = (\ket{\omega}+Z\ket{\omega})/\sqrt 2$ to the
uniform state $\ket{\psi_1} = (\ket{\omega}-Z\ket{\omega})/\sqrt 2$ on $\ell(b) = 1$.

When $f$ has a unique marked address $x$, the negated Fourier modes $\{(u,ux) : u\in F\}$ span
precisely the functions constant on the $q$ parallel lines $a + x b = t$ ($t\in F$). Therefore
$U_f$ is block diagonal on the fibers of $(a,b)\mapsto a + xb$. If $(a,b)$ and $(a',b')$ are the
hidden labels immediately before and after $U_f$, Born marginal transport forces $\ell(b)=0$ and
$\ell(b')=1$ (hence $b + b' \ne 0$), while whole-circuit indifference forces $a + x b = a' + x b'$,
giving exact recovery:
\[
  x = \frac{a + a'}{b + b'}.
\]
To handle the empty database without classical verification, we shift the address subspace by
disjoint coset tags $d_1, d_2 \in F$. On $f\equiv 0$, the query is the identity on the entire
Hilbert space, so the surrounding reversible logic and its inverse cancel even on dirty workspace
and both circuits share the \emph{exact same} full unitary; indifference and the Markov property
then force the two decoded ratios to be i.i.d.\ draws from one common law, bounding false
acceptance on disjoint cosets by $p_1 p_2 \le 1/4$. Combining this primitive with coherent
pairwise-independent isolation~\cite{ValiantV86,Aaronson05} yields $O(n)$-query arbitrary
nonemptiness, $\BP\cdot\Pcls_{\parallel}^{\NP} \subseteq \DQPcom$ (by keeping public coins read-only
throughout the history), and $\Pcls^{O,\NP^O[O(\log n)]} \subseteq \DQPcom^O$ (unrolling the
adaptive decision tree as in~\cite{BussH91}). Implementing the arithmetic over a cyclotomic binary
field tower~\cite{Schonhage77,HarveyH19} using a transpose-phase recursion
(cf.~\cite{KahanamokuMeyerY24}) keeps qubit width $O(n)$ and total time
$O(n^2\log n\log\log n)$ (Appendix~\ref{app:arith}).

\paragraph{Why gate-level indifference changes the answer.}
Why does the Fourier-line reflection fail in $\CDQP$? A circuit can synthesize a whole unitary
with tiny invariant blocks even though its elementary gates connect the entire basis: already
$H\cdot H = I$ has singleton whole-unitary blocks while each $H$ mixes pairs. In $U_f$, the
Fourier transforms connect all data pairs $(a,b)$ at fixed spectator wires, destroying the slope
partition.

To analyze $\CDQP$ cleanly, we show first that fixed-gate $\CDQP$ is completely characterized by
one explicit \emph{gate rule} $\mathcal R$ (follow classical permutations deterministically, stay
put on diagonal gates, and redraw Hadamard targets from their conditional post-gate Born law).
To compile any $\mathcal R$-history against \emph{every} circuit-indifferent theory, we force
classical permutations via four source-preserving XOR steps, and we force a Hadamard target to
forget its incoming bit by appending $r$ cycles of four single-qubit phase-Hadamard pairs
($\theta \in \{0,\pi/2,\pi/4,-\pi/4\}$): on every pure fiber, at least one angle shifts the
absolute value of the computational-basis Bloch bias by at least $1/20$, forcing every valid
$2\times 2$ stochastic kernel to contract total variation by $39/40$. Under $\mathcal R$, we then
build an identity-mixing gadget: we spread any pure state to a flat Born law via $2k$-wise
independent random signs (conditioned on a high-probability good linear map) and $H^{\otimes m}$,
and then apply random XOR-pair Hadamards to contract density variance geometrically. This gadget
refreshes the hidden label to an independent Born draw (up to arbitrarily small inverse-exponential
total variation error) and compiles any $\PDQP$ query into $\CDQP$
(and hence into $\DQPcom$) with no extra queries.

For the $\CDQP$ search lower bound, we use the circuit Dieks theory~\cite{Dieks94,Aaronson05,AaronsonBFL16}
and track the \emph{affinity} (fidelity) of prefix histories rather than total variation. Because
all prefixes ending in a component $B$ share the same conditional extension, Cauchy--Schwarz
collapses the affinity drop at boundary $t$ to at most $\frac12\|\ket{\psi_t} - \ket{\phi_t}\|_2^2$,
giving $Q^2 T = \Omega(N)$ directly from the standard hybrid sum. For the matching upper bound on
arbitrary marked sets, we combine a single coherent randomized-iteration Grover
preparation~\cite{Grover96,BoyerBHT98} with a direct \emph{verified-outcome amplification} gadget
that compares the prepared state against a uniform reference branch using $4$-wise independent
signs and flag Hadamards, using $O(q)$ queries and $O(N/q^2)$ transitions.

\paragraph{Coordinate histories and linked collisions.}
In the coordinate circuit-Dieks model (where each circuit $C_t$ protects a wire set $S_t$), any
wire in $P_t = \bigcap_{j\ge t} S_j$ stays protected forever and can be measured ordinarily before
$C_t$. The remaining \emph{temporarily protected} wires $R_t = S_t \setminus P_t$ are handled by
running the Markov chain \emph{backwards} in $\PDQP$: collect $B_t$ non-collapsing samples before
$C_t$ and, working backwards from the final sample $Z_T$, accept the first sample in packet $t$
matching $Z_t$ on $R_t$. Conservation of mass on $R_t$ bounds the overrun error by
$\sum_t 2^{|R_t|}/(B_t + 1)$, placing $O(\log n)$ temporary bits in $\PDQP$. Conversely, a
three-circuit coordinate history with $O(m)$ temporary bits solves the \emph{linked-collision}
problem ($F(x)=F(y)$ and $G(y)=G(z)$) by protecting $F$ then $G$ across two identity steps. Using
an adaptation of Zhandry's range-polynomial collision technique~\cite{Zhandry15}, third-order
row-difference expansions, and an endpoint-replacement identity that removes all $\log N$
fiber-multiplicity factors, we bound $\PDQP$'s distinguishing advantage by $O(M^{18}/\sqrt N)$ in
its resource clock $M$ alone, allowing one diagonalization to witness
$\PDQP^O \subsetneq \CDQP^O \subsetneq \DQPcom^O$ and the sharpness of every superlogarithmic
temporary-protection budget simultaneously.

\paragraph{Robust theories, finite prescriptions, and counting simulations.}
Our counting upper bounds and whole-circuit search and random-oracle lower bounds all require
constructing theories that are both indifferent and polynomially robust. Our shared toolkit (Section~\ref{sec:robust}) builds
such theories from two ingredients: a $2$-Lipschitz component match $vu^{\mathsf T}/\max(A,B)$
whose residual map is $\ell_1$-nonexpansive by the Crandall--Tartar lemma~\cite{CrandallT80}, and
a randomized dyadic threshold repair at $t_k = z\alpha 2^{-k}$ ($z\sim\mathrm{Unif}[1,2)$) whose
graph-discrepancy costs telescope over disjoint intervals to a polynomial Lipschitz bound.

This toolkit immediately implies our \emph{finite-prescription lemma}: in any fixed dimension,
finitely many prescribed indifferent joints can be realized exactly by a polynomially robust
theory (with constants depending on the finite list). Under $\DQPcom$, this yields both robustness
redundancy (Proposition~\ref{prop:robust-redundant}) and our $\BPP^{\PP}$ simulation: at each
length $n$, there exists a positive cutoff $\alpha$ below the smallest nonzero unitary entry so
that a local ball match on the exact nonzero support graph $G_+(U)$ has unmatched mass
$O(\ln(2D)/R)$ (the simulator never needs to compute $\alpha$, because it samples directly on
$G_+(U)$). To sample the \emph{reverse} step of the ball match without nesting $\PP$ oracles, we
introduce a modular reverse sampler: pick a random small prime $p$ to delete only a tiny fraction
of $\GapP$ edges (where $\GapP$ denotes differences of $\#\Pcls$ functions), estimate reciprocal
vertex degrees by pairwise-independent hashing modulo $p$ encoded as a constant-depth arithmetic
formula, and apply Beigel--Tarui $p$-adic modulus lifting~\cite{BeigelT94} so that exact prefix
weights emerge from a single $\PP$ oracle. Under $\DQPdep$, we replace $\alpha$ by the
dimension-uniform cutoff $D^{-8}$, freeze a finite initial segment of ball radii by compactness,
and implement reverse ball sampling via Stockmeyer's approximate counting~\cite{Stockmeyer85} with
a single shared random tape in $\BPP^{\Sigma_2^{\Pcls,\PP}}$, collapsing to $\Pcls^{\PP^{\PP}}$
via relativized Toda~\cite{Toda91}.

\paragraph{$\QCMA$ via robustness, optimal search lower bounds, and random oracles.}
Under $\DQPdep$, robustness can be turned into an algorithmic resource: space-efficient amplitude
amplification (in the spirit of~\cite{FeffermanKLMN16}) drives verifier error to $2^{-8\cdot 2^k}$
in amplification depth $k$---hence below every inverse polynomial in Hilbert-space dimension $D$
at depth $k = O(\log n)$, adding only $O(\log n)$ workspace qubits beyond the base verifier---while
acceptance-band isolation~\cite{AharonovBBS22} isolates a unique strong witness without ambiguous
competitors, and a conjugated-swap embedding converts clean-subspace closeness into whole-unitary
closeness so robustness transfers the exact Fourier-line guarantees to $\QCMA$.

For the $\Omega_a(\log N)$ internal-query lower bound on arbitrary nonemptiness (Section~\ref{sec:search-lower}),
we combine the Boolean-cube support-growth lemma and score-chain analysis of Claude~\cite{Claude26}
(proved inline and extended to adaptive deletions) with a coordinate-pruning lemma that prevents
distinct empty unitaries from colliding on sparse random databases, and then apply Kantorovich
duality and a Bernstein-type trigonometric derivative bound (proved elementarily via Cauchy's
estimate) to couple empty and marked histories.
Finally, for the simultaneous random-oracle frontier (Section~\ref{sec:random-oracle}), we replace
finite prescriptions by a dimension-uniform clustered extension (using operator-norm clusters at
a random threshold) and analyze sparse-change chains via approximate sign commutation and a short
message-prediction argument over classical post-reads, instantiating one unified framework on
parity, strict majority, missing-row arrays, and recursive occupancy trees.

\paragraph{Organization.}
Section~\ref{sec:models} fixes notation, gate sets, oracle conventions, and the two quantifier
definitions of $\DQP$. Section~\ref{sec:fourier-np} develops the Fourier-line search algorithms
and proves Theorem~\ref{thm:intro-np}. Section~\ref{sec:cdqp-pdqp} proves the single-rule
compiler, $\PDQP \subseteq \CDQP \subseteq \DQPcom$, and the coordinate characterization.
Section~\ref{sec:gate-search} proves optimal gate-level $\CDQP$ search and the simultaneous
oracle hierarchy (Theorem~\ref{thm:intro-models}). Section~\ref{sec:robust} builds the shared
robust-theory toolkit and proves common-threshold robustness redundancy. Sections~\ref{sec:counting},
\ref{sec:search-lower}, \ref{sec:qcma}, and~\ref{sec:random-oracle} prove
Theorems~\ref{thm:intro-counting}, \ref{thm:intro-search} (lower bounds), \ref{thm:intro-robust},
and~\ref{thm:intro-random}, respectively. Section~\ref{sec:open} collects open problems,
Appendix~\ref{app:arith} gives the $O(n^2\log n\log\log n)$-time, $O(n)$-qubit search
implementation, and Appendix~\ref{app:xor} gives the elementary XOR extension for $\CDQP$.

%% file: sections/models.tex
\section{Models, Gate Sets, and Quantifiers}\label{sec:models}

This section specifies the hidden-variable and non-collapsing measurement models, our gate-set
and oracle conventions, and the two quantifier readings of $\DQP$. For a positive integer $N$, we
write $[N] = \{1,\dots,N\}$, $x_+ = \max(x,0)$ for real $x$, and $\1[\mathcal E]\in\{0,1\}$ for the
indicator of an event or predicate $\mathcal E$. All history and measurement distributions are over finite sets (later constructions also average
over continuous auxiliary threshold parameters). For
probability distributions $\mu,\nu$ on a finite set $\Omega$, we write
\[
  \TV(\mu,\nu) = \frac12\sum_{\omega\in\Omega} |\mu(\omega)-\nu(\omega)|
\]
for their total variation distance and $A(\mu,\nu) = \sum_{\omega\in\Omega} \sqrt{\mu(\omega)\nu(\omega)}$
for their affinity (fidelity). By Cauchy--Schwarz applied to
$|\mu(\omega)-\nu(\omega)| = |\sqrt{\mu(\omega)}-\sqrt{\nu(\omega)}|(\sqrt{\mu(\omega)}+\sqrt{\nu(\omega)})$,
these quantities satisfy
\begin{equation}\label{eq:tv-affinity}
  \TV(\mu,\nu)^2 \le 1 - A(\mu,\nu)^2 \le 2\bigl(1 - A(\mu,\nu)\bigr).
\end{equation}
We write $h(\mu,\nu) = \bigl(\sum_\omega (\sqrt{\mu(\omega)}-\sqrt{\nu(\omega)})^2\bigr)^{1/2} = \sqrt{2(1-A(\mu,\nu))}$
for the Hellinger distance, and use the same entrywise formula $h(a,b) = \|\sqrt a-\sqrt b\|_2$
for general nonnegative arrays $a,b$ of equal shape. Throughout, logarithms are base $2$ unless
written $\ln$. For a vector $v$, $\|v\|_2$ denotes its Euclidean norm and $D_v$ denotes the
diagonal matrix with diagonal entries $v$; for a square matrix $M$, $\diag(M)$ denotes the vector
of its diagonal entries. For any matrix $M$, $\|M\|_\op$ denotes the spectral (operator) norm,
$\|M\|_F = \bigl(\sum_{j,i}|M_{ji}|^2\bigr)^{1/2}$ denotes the Frobenius norm,
$\|M\|_{\max} = \max_{j,i} |M_{ji}|$ denotes the maximum entry norm, and $\|M\|_1 = \sum_{j,i} |M_{ji}|$
denotes the entrywise $\ell_1$ norm.

\subsection{Gate sets and quantum circuits}\label{sec:gates}

A quantum register of $w$ qubits has Hilbert space $\C^D$ with $D = 2^w$ and computational basis
$\{\ket{z} : z\in\{0,1\}^w\}$. All circuits start in the all-zero state $\ket{0^w}$. We fix two
standard universal gate sets:
\[
  \Gset{1} = \{H,\, T,\, X,\, \CNOT\}, \qquad
  \Gset{2} = \Gset{1} \cup \{\Toffoli\},
\]
where $H = \frac{1}{\sqrt 2}\bigl(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\bigr)$,
$T = \diag(1,e^{i\pi/4})$, and $X = \bigl(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\bigr)$.
Notice that $Z = T^4 = \diag(1,-1)$ and $S = T^2 = \diag(1,i)$ are constant-size circuits over $\Gset{1}$.
We use $\Gset{2}$ as the default gate set for $\PDQP$ and $\DQP$, and $\Gset{1}$ as the elementary
non-oracle gate set for $\CDQP$ (where decomposing a three-qubit gate changes its gate-level block
structure). Every circuit in $\Gset{1}$ is also a circuit in $\Gset{2}$ with no approximation.

\paragraph{Oracle conventions.}
We distinguish two settings:
\begin{enumerate}
  \item \emph{Relativized complexity classes.} Given a Boolean oracle $O\colon \{0,1\}^* \to \{0,1\}$,
  a classical controller may query $O$ directly before submitting its quantum experiment and after
  receiving the reply. Inside a quantum circuit, oracle access is given by Boolean phase gates
  and controlled Boolean phase gates acting on an address register of length $m$ and a control bit $c$ by
  \[
    \ket{c,y} \longmapsto (-1)^{c\cdot O(y)} \ket{c,y},
  \]
  where the query length $m$ is charged to the circuit size. An ordinary XOR query
  $\ket{y,b} \mapsto \ket{y,b\oplus O(y)}$ is obtained by conjugating the target bit $b$ by $H$
  around a controlled phase query using $b$ as the control; a controlled XOR query
  $\ket{c,y,b} \mapsto \ket{c,y,b\oplus cO(y)}$ is similarly obtained by conjugating $b$ by $H$,
  computing $a = c\wedge b$ into a clean ancilla, querying $(-1)^{a O(y)}$, and uncomputing $a$.
  \item \emph{Black-box search.} Given a Boolean database $f\colon \{0,1\}^n \to \{0,1\}$ on $N=2^n$
  addresses, the controller makes \emph{no} classical queries to $f$. Every database access occurs
  inside the submitted quantum circuits via controlled phase gates
  $\ket{c,y}\mapsto (-1)^{c f(y)}\ket{c,y}$, each counting as one \emph{internal query}.
  The control bit is essential: an uncontrolled phase oracle on a single bit flips only an
  unobservable global phase when $f$ is complemented. In Section~\ref{sec:gate-search} and
  Appendix~\ref{app:xor}, we also state explicitly what changes in $\CDQP$ when elementary XOR
  query gates are permitted directly.
\end{enumerate}

\subsection{Whole-circuit hidden-variable histories (\texorpdfstring{$\DQP$}{DQP})}\label{sec:def-dqp}

Following Aaronson~\cite{Aaronson05}, a \emph{hidden-variable theory} $\mathcal T$ assigns to every
Hilbert-space dimension $D\ge 1$, every $D\times D$ density matrix $\rho$, and every $D\times D$
unitary matrix $U$ a $D\times D$ column-stochastic transition matrix $S = S_{\mathcal T}(\rho, U)$
satisfying the following axioms. Write $p = \diag(\rho)$ and $q = \diag(U\rho U^*)$ for the incoming
and outgoing Born probability vectors, and write $J = J_{\mathcal T}(\rho,U) = S D_p$ for the
corresponding \emph{joint matrix}, whose $(j,i)$ entry is $S_{ji}p_i$.
\begin{enumerate}
  \item \emph{Born marginal transport:} $S p = q$. Equivalently, the column sums of $J$ equal $p$
  and the row sums of $J$ equal $q$.
  \item \emph{Indifference:} Whenever the basis $\{1,\dots,D\}$ is partitioned into subsets
  $B_1,\dots,B_k$ that are each invariant under $U$ (meaning $U_{ji}=0$ whenever $i$ and $j$ lie
  in different parts $B_a\ne B_b$), the transition matrix $S$ respects the same partition:
  $S_{ji}=0$ whenever $i$ and $j$ lie in different parts.
  \item \emph{Polynomial robustness:} For every positive polynomial $r$, there exists a positive
  polynomial $s$ such that for every dimension $D\ge 1$ and all pairs $(\rho,U)$ and $(\rho',U')$,
  if $\|\rho-\rho'\|_{\max} \le 1/s(D)$ and $\|U-U'\|_{\max} \le 1/s(D)$, then
  \[
    \|J_{\mathcal T}(\rho,U) - J_{\mathcal T}(\rho',U')\|_{\max} \le \frac{1}{r(D)}.
  \]
\end{enumerate}
We denote by $\mathcal H$ the family of all theories satisfying axioms (1)--(3).

\begin{remark}[Ordinary versus generalized indifference]\label{rem:gen-indiff}
Axiom (2) uses \emph{ordinary block-diagonal} partitions (each block uses the same subset of row and
column indices), matching the published version of Aaronson~\cite[Section~III]{Aaronson05} and
Aaronson, Bouland, Fitzsimons, and Lee~\cite[Appendix~A]{AaronsonBFL16}. The arXiv preprint of
Aaronson (\texttt{quant-ph/0408119}, Section~2) instead states a stronger axiom, \emph{generalized}
(or \emph{bipartite}) indifference: if $U$ maps column blocks $I_1,\dots,I_k$ into row blocks
$J_1,\dots,J_k$ (so $U_{ji}=0$ whenever $i\in I_a$, $j\in J_b$ with $a\ne b$), then $S_{ji}=0$ for
the same pairs. Every theory satisfying generalized indifference satisfies ordinary indifference.
We adopt ordinary indifference throughout as our primary definition. Whenever we construct an
adverse or simulating theory (in Theorems~\ref{thm:intro-search}, \ref{thm:intro-counting}, and
\ref{thm:intro-random}), we note explicitly whether the constructed theory satisfies generalized
indifference as well; in fact, our counting simulation for $\DQPcom$ and our search and
random-oracle lower bounds all satisfy the stronger generalized axiom.

We also note a minor convention regarding zero-mass columns ($p_i = 0$):
Aaronson~\cite[Section~II]{Aaronson05} fixes $S(\rho,U)$ on $p_i = 0$ by taking the limit as
$\rho$ is perturbed toward the maximally mixed state, whereas our definition allows any
indifferent stochastic completion on zero-mass columns. Because basis states with $p_i = 0$ are
reached with probability $0$, this choice has no effect on any history distribution or on the
joint matrix $J(\rho,U)$.
\end{remark}

\paragraph{History sampling.}
In a \emph{whole-circuit history query}, a classical controller specifies a qubit count $w$ and a
sequence of $T$ unitary circuits $(C_1,\dots,C_T)$ on $w$ qubits, with whole-circuit unitaries
$U_1,\dots,U_T$. The quantum state evolves without collapse: $\ket{\psi_0} = \ket{0^w}$ and
$\ket{\psi_t} = U_t\ket{\psi_{t-1}}$ for $t=1,\dots,T$, with density matrices
$\rho_t = \ketbra{\psi_t}{\psi_t}$. Under a theory $\mathcal T$, the hidden-variable oracle
$\mathcal O(\mathcal T)$ returns a sequence of basis labels $(v_0,v_1,\dots,v_T) \in (\{0,1\}^w)^{T+1}$
forming a Markov chain with initial state $v_0 = 0^w$ and transition law
\[
  \Pr[v_t = j \mid v_0,\dots,v_{t-1}] = \bigl(S_{\mathcal T}(\rho_{t-1}, U_t)\bigr)_{j,\,v_{t-1}}.
\]
Induction using the marginal transport axiom shows that at every boundary $t$, the marginal
distribution of $v_t$ is the Born distribution $p_t = \diag(\rho_t)$, and the joint law of
$(v_{t-1},v_t)$ is $J_{\mathcal T}(\rho_{t-1},U_t)$.

\paragraph{Two quantifier conventions.}
A \emph{polynomial-time $\DQP$ controller} is a deterministic polynomial-time Turing machine $A$
that on input $x\in\{0,1\}^n$ constructs a single polynomial-length list $(C_1,\dots,C_T)$ of
polynomial-size circuits over $\Gset{2}$ on $w = \poly(n)$ qubits, submits it once to
$\mathcal O(\mathcal T)$, and outputs a decision bit in polynomial time given the returned history
$(v_0,\dots,v_T)$. Write $p_{A,\mathcal T}(x) = \Pr[A^{\mathcal O(\mathcal T)}(x) = L(x)]$.

\begin{definition}[Common-threshold and theory-dependent $\DQP$]\label{def:dqp-quantifiers}
A language $L\subseteq\{0,1\}^*$ belongs to \emph{common-threshold $\DQP$}, written $\DQPcom$, if
there exist a polynomial-time $\DQP$ controller $A$ and an integer $n_0$ such that
\[
  \forall \mathcal T \in \mathcal H,\quad \forall n \ge n_0,\quad \forall x \in \{0,1\}^n,
  \qquad p_{A,\mathcal T}(x) \ge \frac23.
\]
It belongs to \emph{theory-dependent $\DQP$}, written $\DQPdep$, if there exists a polynomial-time
$\DQP$ controller $A$ such that
\[
  \forall \mathcal T \in \mathcal H,\quad \exists n_0(\mathcal T),\quad \forall n \ge n_0(\mathcal T),
  \quad \forall x \in \{0,1\}^n, \qquad p_{A,\mathcal T}(x) \ge \frac23.
\]
\end{definition}

Clearly $\DQPcom \subseteq \DQPdep$. In the literature, Aaronson's formal definition in
\cite[Section~VI]{Aaronson05} places the length threshold before the quantifier over theories
($\DQPcom$), whereas his subsequent remarks on robustness and gate-set independence, as well as the
formalization in \cite[Appendix~A.1]{AaronsonBFL16}, allow the threshold to depend on the theory
($\DQPdep$). We keep the subscript explicit whenever the two classes differ in what is proved.

\subsection{Gate-level histories (\texorpdfstring{$\CDQP$}{CDQP}) and non-collapsing measurements (\texorpdfstring{$\PDQP$}{PDQP})}\label{sec:def-cdqp-pdqp}

To avoid whole-unitary cancellations, Aaronson, Bouland, Fitzsimons, and Lee~\cite[Appendix~B]{AaronsonBFL16}
introduced \emph{circuit-indifferent} hidden-variable histories.

\begin{definition}[$\CDQP$]\label{def:cdqp}
A \emph{circuit-indifferent theory} $\mathcal T$ assigns to every density matrix $\rho$ and every
explicit gate sequence $C = (g_1,\dots,g_m)$ on $w$ qubits a column-stochastic matrix
$S_{\mathcal T}(\rho,C)$ satisfying Born marginal transport ($S p = q$ for $U_C = g_m\cdots g_1$)
and \emph{circuit indifference}: for every partition $B_1,\dots,B_k$ of $\{0,1\}^w$ such that
\emph{every elementary gate $g_r$ individually} preserves the partition, $S_{\mathcal T}(\rho,C)$
preserves the partition. No robustness axiom is imposed.

A language $L$ belongs to $\CDQP$ if there exist a deterministic polynomial-time controller $A$
(submitting a single polynomial list of polynomial-size circuits over $\Gset{1}$) and an integer
$n_0$ such that for every circuit-indifferent theory $\mathcal T$ and every $x$ of length at least
$n_0$, $A$ decides $L(x)$ with probability at least $2/3$ from the Markov history produced by
$\mathcal T$. (Whereas~\cite[Appendix~B]{AaronsonBFL16} allows arbitrary one- and two-qubit gates,
we work with the fixed finite gate set $\Gset{1}$ for our compiler and upper bounds; our $\CDQP$
search lower bound in Theorem~\ref{thm:cdqp-search} holds even for arbitrary oracle-independent
gates.)
\end{definition}

The second alternative model of~\cite{AaronsonBFL16} replaces hidden-variable histories with
independent non-collapsing samples.

\begin{definition}[$\PDQP$]\label{def:pdqp}
In a $\PDQP$ query on $w$ qubits, a deterministic polynomial-time controller submits a single
prearranged polynomial list $(C_1,M_1,\dots,C_T,M_T)$, where each $C_t$ is a polynomial-size
unitary circuit over $\Gset{2}$ and each $M_t \subseteq \{1,\dots,w\}$ is a (possibly empty) subset
of qubits to be measured ordinarily in the computational basis after $C_t$. Starting from
$\ket{\psi_0} = \ket{0^w}$, at step $t$ the circuit $C_t$ is applied to $\ket{\psi_{t-1}}$, the
subset $M_t$ is measured ordinarily with outcome $m_t$, and the post-measurement pure state is
$\ket{\psi_t}$. Conditional on the ordinary measurement trajectory $(m_1,\dots,m_T)$, the oracle
returns $(m_1,\dots,m_T)$ together with independent full computational basis samples
$(v_0,v_1,\dots,v_T)$ drawn from the Born distributions of $\ket{\psi_0},\ket{\psi_1},\dots,\ket{\psi_T}$.
These non-collapsing samples do not disturb the quantum state and do not influence subsequent
circuits. A language $L$ belongs to $\PDQP$ if a deterministic polynomial-time controller making
one $\PDQP$ query decides $L(x)$ with probability at least $2/3$ on all sufficiently long inputs.
\end{definition}

\subsection{Elementary history properties and the immediate inclusion}\label{sec:elem-history}

We record four elementary properties used throughout the paper. All four rely only on Born marginal
transport, indifference, and the Markov property, without robustness.

\begin{lemma}[Basic history facts]\label{lem:basic-history}
Let $(C_1,\dots,C_T)$ be a list of circuits on $w$ qubits with whole unitaries $U_1,\dots,U_T$ and
pre-states $\rho_{t-1} = \ketbra{\psi_{t-1}}{\psi_{t-1}}$, and let $(v_0,\dots,v_T)$ be the
resulting history under any indifferent theory $\mathcal T$ (whole-circuit or circuit-indifferent).
\begin{enumerate}
  \item \emph{Block preservation.} Suppose $f\colon \{0,1\}^w \to \Sigma$ is a function whose fibers
  are invariant under $U_t$ (respectively, under every elementary gate of $C_t$). Then
  $f(v_{t-1}) = f(v_t)$ with probability $1$. In particular, if a subset of wires $S$ is untouched
  (or used only as computational-basis controls), its label is preserved across step $t$.
  \item \emph{Conditional transport within protected blocks.} In the setting of (1), for every
  $a\in\Sigma$ with $\Pr[f(v_{t-1})=a]>0$, the conditional incoming and outgoing Born distributions
  on the fiber $f^{-1}(a)$ have equal total mass, and the transition kernel of step $t$ maps the
  conditional incoming Born law to the conditional outgoing Born law.
  \item \emph{Deterministic resets and independence.} If $\ket{\psi_t} = \ket{0^w}$, then $v_t = 0^w$
  with probability $1$. By the Markov property, the suffix $(v_{t+1},\dots,v_T)$ is independent of
  the prefix $(v_0,\dots,v_{t-1})$.
  \item \emph{Identical whole unitaries (whole-circuit $\DQP$ only).} If $\mathcal T$ is a
  whole-circuit theory and two steps $t,t'$ satisfy both $\rho_{t-1} = \rho_{t'-1}$ and
  $U_t = U_{t'}$ as full $D\times D$ matrices (including on orthogonal complements of the reachable
  state), then the pairs $(v_{t-1},v_t)$ and $(v_{t'-1},v_{t'})$ have identical joint distributions.
\end{enumerate}
\end{lemma}

\begin{proof}
Items (1) and (2) follow immediately from indifference applied to the partition into fibers of $f$
and Born marginal transport: summing $S_{ji}p_i$ over $i\in f^{-1}(a)$ gives $q_j$ for every
$j\in f^{-1}(a)$, and summing over $j\in f^{-1}(a)$ equates the two fiber masses. Item (3) follows
because $p_t = \diag(\rho_t)$ puts mass $1$ on $0^w$, and conditioning a Markov chain on a
deterministic state decouples past and future. Item (4) follows because the joint matrix
$J_{\mathcal T}(\rho_{t-1},U_t) = S_{\mathcal T}(\rho_{t-1},U_t) D_{\diag(\rho_{t-1})}$ is a
function of the pair $(\rho_{t-1},U_t)$ alone.
\end{proof}

Finally, the inclusion $\CDQP \subseteq \DQPcom$ is immediate from the definitions, as noted in
\cite[Appendix~B]{AaronsonBFL16}.

\begin{proposition}\label{prop:cdqp-in-dqp}
For every Boolean oracle $O$, $\CDQP^O \subseteq \DQPcom^O \subseteq \DQPdep^O$.
\end{proposition}

\begin{proof}
Let $C = (g_1,\dots,g_m)$ be a circuit over $\Gset{1}$ (with controlled phase queries to $O$)
implementing whole unitary $U_C = g_m\cdots g_1$. Every basis partition preserved by every
elementary gate $g_r$ is preserved by their product $U_C$; that is, the finest $U_C$-invariant
partition refines the finest common gate-preserved partition. Consequently, for every indifferent
robust whole-circuit theory $\mathcal T \in \mathcal H$, defining
$S_{\mathcal T'}(\rho, C) = S_{\mathcal T}(\rho, U_C)$ yields a valid circuit-indifferent theory
$\mathcal T'$. Since $\Gset{1}\subseteq\Gset{2}$, any $\CDQP^O$ controller succeeding with
probability at least $2/3$ on inputs of length at least $n_0$ against all circuit-indifferent
theories also succeeds on the same inputs against every $\mathcal T\in\mathcal H$, establishing
membership in $\DQPcom^O$.
\end{proof}

%% file: sections/fourier_np.tex
\section{Fourier Search, Isolation, and \texorpdfstring{$\NP$}{NP} Computations}\label{sec:fourier-np}

This section shows how whole-circuit indifference turns a single quantum query into exact recovery
of a unique marked item, and builds from that primitive to zero-or-one search, logarithmic-query
arbitrary nonemptiness, and the inclusions $\NP^O \subseteq \DQPcom^O$,
$\BP\cdot\Pcls_{\parallel}^{\NP} \subseteq \DQPcom$, and
$\Pcls^{O,\NP^O[O(\log n)]} \subseteq \DQPcom^O$. Every algorithm in this section uses only
ordinary indifference, Born marginal transport, and the Markov property; none requires robustness.

\subsection{One-query exact singleton recovery}\label{sec:one-query}

Let $f\colon \{0,1\}^n \to \{0,1\}$ be a Boolean database on $N = 2^n$ addresses. Fix a finite field
$F$ of order $q = 2^m$ with $m \ge n$, represented in binary coordinates over $\F_2$, and embed
$\{0,1\}^n$ into $F$ as the $n$-dimensional $\F_2$-subspace $E$ obtained by padding with $m-n$
zero bits; write $\iota\colon \{0,1\}^n \to E$ for this embedding. Fix a tag $d \in F$, so that
each address $y\in\{0,1\}^n$ corresponds to the \emph{slope} $d + \iota(y) \in F$. Let
$\ell\colon F \to \F_2$ be projection onto the first binary coordinate, and write
$\chi(z) = (-1)^{\ell(z)}$ for the resulting additive character of $F$.

Our data register holds a pair $(a,b) \in F^2$. Define two uniform superposition states on the
halves where $\ell(b)=0$ and $\ell(b)=1$:
\[
  \ket{\psi_0} = \frac{\sqrt 2}{q}\sum_{\substack{a,b\in F \\ \ell(b)=0}} \ket{a,b},
  \qquad
  \ket{\psi_1} = \frac{\sqrt 2}{q}\sum_{\substack{a,b\in F \\ \ell(b)=1}} \ket{a,b}.
\]
Note that $\ket{\psi_0}$ is prepared from $\ket{0^{2m}}$ by applying Hadamard gates to all $2m-1$
qubits other than the first bit of $b$. Write $\ket{\omega} = q^{-1}\sum_{a,b\in F}\ket{a,b}$ for
the uniform state on $F^2$ and $Z\ket{a,b} = \chi(b)\ket{a,b}$ for the phase gate on the first bit
of $b$. Then
\[
  \ket{\psi_0} = \frac{\ket{\omega} + Z\ket{\omega}}{\sqrt 2},
  \qquad
  \ket{\psi_1} = \frac{\ket{\omega} - Z\ket{\omega}}{\sqrt 2}.
\]

To encode a marked address into the invariant blocks of a whole-circuit unitary, we pass to the
Fourier basis
\[
  \ket{\widehat{u,v}} = \frac{1}{q}\sum_{a,b\in F} \chi(ua + vb)\ket{a,b},
  \qquad (u,v)\in F^2.
\]
For every nonzero $u\in F$, multiplication by $u$ permutes $F$, so $\sum_{a\in F}\chi(ua) = 0$;
hence $\{\ket{\widehat{u,v}}\}$ is an orthonormal basis of $\C^{F^2}$, with
$\ket{\widehat{0,0}} = \ket{\omega}$ and $\ket{\widehat{0,e}} = Z\ket{\omega}$, where $e\in F$ is
the unique nonzero element with $\ell(eb)=\ell(b)$ for all $b\in F$ (which exists because the
bilinear pairing $(u,a)\mapsto \ell(ua)$ is nondegenerate).

Given the database $f$ and tag $d$, define the \emph{Fourier-line reflection} $U_{f,d}$ on $\C^{F^2}$
as follows: apply $Z$, transform from the computational basis to the Fourier basis
$\ket{\widehat{u,v}}$, apply the diagonal sign matrix that negates
\begin{itemize}
  \item the origin $(u,v) = (0,0)$, and
  \item every $(u,v)$ with $u\ne 0$, $v/u + d \in E$, and $f(\iota^{-1}(v/u + d)) = 1$,
\end{itemize}
transform back to the computational basis, and apply $Z$ again. Write $P_{f,d}$ for the orthogonal
projector onto the span of the negated Fourier basis vectors, so that
\[
  U_{f,d} = Z\bigl(I - 2P_{f,d}\bigr)Z.
\]

\begin{lemma}[Fourier-line reflection properties]\label{lem:fourier-line}
For every database $f\colon \{0,1\}^n \to \{0,1\}$ and every tag $d\in F$:
\begin{enumerate}
  \item $U_{f,d}\ket{\psi_0} = \ket{\psi_1}$ for \emph{every} database $f$.
  \item If $f$ is empty ($f\equiv 0$), then $P_{f,d} = \ketbra{\omega}{\omega}$, so $U_{f,d}$ is
  independent of the tag $d$.
  \item If $f$ has a unique marked address $y^*\in\{0,1\}^n$, set $x^* = d + \iota(y^*)$. Then
  $U_{f,d}$ is block diagonal with respect to the $q$ fibers of the linear map
  $(a,b) \mapsto a + x^* b$.
\end{enumerate}
\end{lemma}

\begin{proof}
For any $f$, the origin $(0,0)$ is negated, so $P_{f,d}\ket{\omega} = \ket{\omega}$. Meanwhile,
the vector $Z\ket{\omega}$ lies in the span of $\{\ket{\widehat{0,v}} : v\ne 0\}$, none of which
are negated because only $(0,0)$ and frequencies with $u\ne 0$ are negated. Hence
$P_{f,d}Z\ket{\omega} = 0$, which gives
\[
  U_{f,d}\ket{\psi_0}
  = Z(I - 2P_{f,d})\frac{Z\ket{\omega} + \ket{\omega}}{\sqrt 2}
  = Z\frac{Z\ket{\omega} - \ket{\omega}}{\sqrt 2}
  = \frac{\ket{\omega} - Z\ket{\omega}}{\sqrt 2}
  = \ket{\psi_1}.
\]
Item (2) is immediate from the definition of $P_{f,d}$. For item (3), when $y^*$ is the unique mark,
the negated frequencies are precisely the line $\{(u, u x^*) : u\in F\}$. For each $u\in F$ and
each $(a,b)\in F^2$, the phase $\chi(ua + u x^* b) = \chi(u(a + x^* b))$ depends on $(a,b)$ only
through $t = a + x^* b$. Thus the $q$ orthonormal vectors $\ket{\widehat{u, u x^*}}$ lie in the
$q$-dimensional subspace of functions constant on the fibers
$\{(t + x^* b, b) : b\in F\}$ ($t\in F$), and by dimension they span it. Therefore
$P_{f,d} = \sum_{t\in F}\ketbra{v_t}{v_t}$, where $\ket{v_t} = q^{-1/2}\sum_{b\in F}\ket{t+x^*b,b}$
is supported on the single fiber $a + x^*b = t$. Both $P_{f,d}$ and the diagonal gate $Z$ preserve
every fiber, so $U_{f,d} = Z(I - 2P_{f,d})Z$ is block diagonal on these $q$ fibers.
\end{proof}

Before turning Lemma~\ref{lem:fourier-line} into a uniform circuit, we record how to construct the
field $F$ and implement $U_{f,d}$ cleanly using $\Gset{2}$ and one controlled phase query.

\begin{lemma}[Uniform implementation of $U_{f,d}$]\label{lem:fourier-impl}
Given $m\ge n$ rounded up to a power of two (or, more generally, to $2\cdot 3^j$ as in
Appendix~\ref{app:arith}), a classical polynomial-time algorithm constructs a binary field $F$ of
order $q=2^m$ and, for any tag $d\in F$, a circuit $C_{f,d}$ over $\Gset{2}$ using a single
controlled phase query to $f$ and polynomial-size workspace $W$ (common across tags $d$) such that:
\begin{enumerate}
  \item On the clean-workspace subspace $\C^{F^2}\otimes \ket{0^W}$, $C_{f,d}$ acts as
  $U_{f,d}\otimes \ketbra{0^W}{0^W}$. Consequently, both $\C^{F^2}\otimes\ket{0^W}$ and its
  orthogonal complement are invariant under the full unitary of $C_{f,d}$.
  \item When $f\equiv 0$, the \emph{full} unitary matrix of $C_{f,d}$ (including its action on
  nonzero workspace states) is identical for all tags $d\in F$.
\end{enumerate}
Moreover, the circuit size, generation time, and classical decoding time are polynomial in $m$.
\end{lemma}

\begin{proof}
To construct $F$ of degree $m = 2^r$, start with $\F_2$ and double the degree $r$ times. Over a
field $K$ of order $2^s$, the $\F_2$-linear map $z \mapsto z^2 + z$ has kernel $\{0,1\}$, so
Gaussian elimination over $\F_2$ finds a basis element $w\in K$ outside its image; adjoining a
root of $X^2 + X + w$ (which is irreducible because it has no root in $K$) doubles the degree.
Maintaining multiplication tables on the resulting $\F_2$-basis takes $\poly(m)$ time, and field
multiplication, addition, and inversion (via $\F_2$-linear solving) are computed by polynomial-size
Boolean circuits.

Because the pairing $(u,a)\mapsto \ell(ua)$ is symmetric and nondegenerate, the matrix
$M \in \F_2^{m\times m}$ defined by $\ell(ua) = u^{\mathsf T} M a$ is symmetric and invertible.
Applying $M$ reversibly via CNOT gates and swaps (each swap being three CNOTs) followed by
$H^{\otimes m}$ maps $\ket{u}$ to $q^{-1/2}\sum_{a\in F}\chi(ua)\ket{a}$. Doing this on both
registers implements the Fourier transform $\ket{u,v}\mapsto \ket{\widehat{u,v}}$ with no ancillas.

Between the two $Z$ gates and Fourier transforms, we apply the diagonal phase as follows. First, a
fixed clean reversible circuit negates the origin $(u,v) = (0,0)$ using a balanced binary tree of
Toffoli gates, a $Z = T^4$ gate, and reversal. Second, extending field inversion to all of $F$ by
setting $0^{-1} := 0$, a clean reversible circuit $V_d$ computes into workspace $W$ a validity bit
$c = \1[u\ne 0 \text{ and } v u^{-1} + d \in E]$ and an $n$-bit address register $a_{\mathrm{addr}}$
holding $\iota^{-1}(v u^{-1} + d)$ when $c=1$ and $0^n$ otherwise; we apply the single controlled
phase query $(-1)^{c f(a_{\mathrm{addr}})}$, and then apply $V_d^*$.
Padding $W$ to a common width across all tags $d$, every basis state with $W=0$ returns to $W=0$
with the exact required sign, establishing (1) because unitarity forces invariance of the
orthogonal complement.

When $f\equiv 0$, the controlled phase query is the identity matrix on the \emph{entire} Hilbert
space (including dirty workspace). Therefore $V_d^* \cdot I \cdot V_d = I$ on every basis state,
and the only remaining gates are the tag-independent $Z$ gates, Fourier transforms, and origin
negation. This establishes (2).
\end{proof}

We now obtain exact one-query singleton recovery and optimal two-query zero-or-one recovery.

\begin{theorem}[Exact singleton recovery and two-query zero-or-one recovery]\label{thm:one-two-query}
Let $N = 2^n$ and $f\colon \{0,1\}^n \to \{0,1\}$. In whole-circuit $\DQP$, with no classical
database queries and under every indifferent theory (without robustness):
\begin{enumerate}
  \item If $f$ has exactly one marked address $y^*$, a single history with \emph{one} controlled
  phase query and two submitted circuits recovers $y^*$ with probability $1$.
  \item If $f$ has zero or one marked address, then for every integer $r\ge 2$ supplied in unary,
  a single history with $r$ controlled phase queries and $3r-1$ circuits always returns the marked
  address when one exists and reports absence on $f\equiv 0$ with probability at least $1 - r^{-r}$.
  In particular, two queries suffice for success probability at least $3/4$.
\end{enumerate}
Total circuit generation, gate, and classical decoding time are polynomial in $n$ (and $r$).
\end{theorem}

\begin{proof}
For (1), choose $m\ge n$ a power of two and tag $d=0$. The first circuit prepares
$\ket{\psi_0}\otimes\ket{0^W}$, and the second applies $C_{f,0}$ from Lemma~\ref{lem:fourier-impl}.
Let $(v_0,v_1,v_2)$ be the observed history, and write $(a,b)$ and $(a',b')$ for the data-register
components of $v_1$ and $v_2$. By Born marginal transport and Lemma~\ref{lem:fourier-line}(1),
the workspace components of $v_1$ and $v_2$ are $0^W$, and $\ell(b)=0$ while $\ell(b')=1$. In
particular, $\ell(b+b') = 1$, so $b+b' \ne 0$. By Lemmas~\ref{lem:fourier-line}(3) and
\ref{lem:fourier-impl}(1), the partition of the full basis into the $q$ clean-workspace fibers of
$a + \iota(y^*)b$ together with the single dirty-workspace complement is invariant under the whole
unitary of $C_{f,0}$. Indifference (Lemma~\ref{lem:basic-history}(1)) therefore forces
$a + \iota(y^*)b = a' + \iota(y^*)b'$, whence
\begin{equation}\label{eq:slope-decode}
  \iota(y^*) = \frac{a + a'}{b + b'}.
\end{equation}
The classical controller computes $z = (a+a')/(b+b')$ and returns $\iota^{-1}(z)$, which equals
$y^*$ with certainty.

For (2), choose $m \ge n + \lceil\log_2 r\rceil$ a power of two, and pick $r$ tags
$d_1,\dots,d_r\in F$ lying in pairwise disjoint cosets $d_i + E$ (for instance, placing the binary
encoding of $i-1$ in the $m-n$ padding bits). Each trial $i\in\{1,\dots,r\}$ consists of three
circuits: prepare $\ket{\psi_0}\otimes\ket{0^W}$, apply $C_{f,d_i}$, and reset
$\ket{\psi_1}\otimes\ket{0^W}$ back to $\ket{0^{2m}}\otimes\ket{0^W}$ by applying $X$ to the first
bit of $b$ followed by the inverse of the preparation Hadamards (omitting the final reset after
trial $r$). Since every trial starts in $\ket{0^{2m}}\otimes\ket{0^W}$ and every nonfinal trial ends in
$\ket{0^{2m}}\otimes\ket{0^W}$ for both empty and singleton inputs, Lemma~\ref{lem:basic-history}(3)
ensures that the decoded ratios
$z_i = (a_i + a'_i)/(b_i + b'_i)$ are independent across $i=1,\dots,r$.

The controller outputs $y$ if every $z_i$ lies in $d_i + E$ and all recovered addresses
$\iota^{-1}(z_i + d_i)$ equal $y$; otherwise it reports absence. When $y^*$ is the unique mark,
the argument of (1) gives $z_i = d_i + \iota(y^*)$ with certainty for every $i$, so $y^*$ is always
returned. When $f\equiv 0$, Lemma~\ref{lem:fourier-impl}(2) ensures that the pre-state
$\ketbra{\psi_0}{\psi_0}\otimes\ketbra{0^W}{0^W}$ and the \emph{full} unitary of $C_{f,d_i}$ are
identical for all $i=1,\dots,r$. By Lemma~\ref{lem:basic-history}(4), the ratios $z_1,\dots,z_r$
share a single common distribution $\mu$ on $F$. Setting $p_i = \mu(d_i + E)$, disjointness of the
cosets gives $\sum_{i=1}^r p_i \le 1$. By independence and the AM--GM inequality, the probability of
false acceptance is at most
\[
  \prod_{i=1}^r p_i \le \left(\frac{1}{r}\sum_{i=1}^r p_i\right)^r \le r^{-r}.
\]
Setting $r=2$ gives error at most $1/4$.
\end{proof}

\subsection{Isolation, arbitrary nonemptiness, and \texorpdfstring{$\NP$}{NP} inclusions}\label{sec:isolation-np}

To lift Theorem~\ref{thm:one-two-query} from unique marks to arbitrary nonempty sets and $\NP$
predicates, we combine the Fourier-line reflection with coherent pairwise-independent isolation,
following Valiant--Vazirani~\cite{ValiantV86} and Aaronson~\cite{Aaronson05}.

\begin{lemma}[Pairwise-independent isolation]\label{lem:isolation}
Let $M \subseteq \{0,1\}^n$ be nonempty and let $k = \lceil\log_2(2|M|)\rceil \in \{1,\dots,n+1\}$.
Draw a uniformly random affine map $h(y) = Ay + c$ over $\F_2$, where $A\in\F_2^{k\times n}$ and
$c\in\F_2^k$. Then
\[
  \Pr_{A,c}\bigl[\,|M \cap h^{-1}(0^k)| = 1\,\bigr] \ge \frac{1}{8}.
\]
More generally, if $F$ is a finite field of order $q = 2^m$ with $m \ge \max(n,k)$ (for example,
it suffices to take $m \ge n+1$) and $\alpha,\beta \in F$ are uniform and independent, then the map $h_{\alpha,\beta}(y)$
taking the first $k$ binary coordinates of $\alpha\iota(y)+\beta$ satisfies the same bound
$\Pr[\,|M\cap h_{\alpha,\beta}^{-1}(0^k)|=1\,]\ge 1/8$.
\end{lemma}

\begin{proof}
Under either family, for every $y\in M$ we have $\Pr[h(y)=0^k] = 2^{-k}$, and for distinct
$y,y'\in M$ the images $h(y), h(y')$ are independent and uniform in $\F_2^k$ (for $\alpha\iota(y)+\beta$,
the map $(\alpha,\beta)\mapsto (\alpha\iota(y)+\beta,\alpha\iota(y')+\beta)$ is a bijection on
$F^2$). For each $y\in M$, the probability that $y$ is the sole survivor is at least
$2^{-k} - (|M|-1)2^{-2k}$ by a union bound over $y'\in M\setminus\{y\}$. Summing over the disjoint
events for $y\in M$ gives at least $|M|2^{-k}\bigl(1 - |M|2^{-k}\bigr)$. Since
$1/4 < |M|2^{-k} \le 1/2$ and $u(1-u)$ is minimized on $[1/4,1/2]$ at $u=1/4$, the probability is
at least $\frac{3}{16} > \frac{1}{8}$.
\end{proof}

We now insert a coherent hash seed into the Fourier-line trial. Fix a scale $k\in\{1,\dots,n+1\}$
and a tag $d\in F$. Add a seed register $S$ holding the bits of $(A,c)$ (or $(\alpha,\beta)$).
In the preparation circuit, apply Hadamards to $S$ alongside preparing $\ket{\psi_0}\otimes\ket{0^W}$.
In the reflection circuit $C_{f,d,k}$, keep $S$ read-only as a computational-basis control and
negate the origin $(u,v) = (0,0)$ together with every $(u,v)$ satisfying $u\ne 0$, $v/u + d \in E$,
$h_S(\iota^{-1}(v/u+d)) = 0^k$, and $f(\iota^{-1}(v/u+d)) = 1$. Since $C_{f,d,k}$ maps
$\ket{\psi_0}$ to $\ket{\psi_1}$ on \emph{every} seed $s$ regardless of the number of retained
marks (Lemma~\ref{lem:fourier-line}(1)), the post-reflection state is
$(\text{uniform on } S)\otimes\ket{\psi_1}\otimes\ket{0^W}$, and a fixed reset circuit restores
all qubits to $\ket{0}$.

By construction, the entire unitary of $C_{f,d,k}$ is block diagonal in the seed $s$ (with the dirty
workspace as one additional block), and inside every seed block $s$ for which
$f_s(y) = f(y)\cdot \1[h_s(y)=0^k]$ has a unique mark $y^*$, it refines further into the $q$
fibers of $a + (d+\iota(y^*))b$. By Born marginal transport, the observed seed label $s$ is
uniformly random, and whenever $s$ isolates a unique mark $y^*$, indifference forces
$z = (a+a')/(b+b') = d + \iota(y^*)$ with certainty.

\begin{theorem}[Logarithmic-query nonemptiness without classical verification]\label{thm:log-nonempty}
Let $N = 2^n$ and $f\colon \{0,1\}^n \to \{0,1\}$ be an arbitrary Boolean database. A single
whole-circuit $\DQP$ history with no classical queries, $O(n)$ controlled phase queries, and
polynomial total time decides whether $f$ is nonempty with probability at least $3/4$ under every
indifferent theory (without robustness).
\end{theorem}

\begin{proof}
We use $R_0 = 192(n+1)$ total trials, organized as $96$ pairs of trials for each scale
$k\in\{1,\dots,n+1\}$. Choose $m \ge n + \lceil\log_2 R_0\rceil$ a power of two and assign each
trial $i\in\{1,\dots,R_0\}$ a distinct coset tag $d_i$ modulo $E$. Every trial uses the same seed
register width (padding $k$ up to $n+1$ and testing only the first $k$ output bits of $h_S$) and
common workspace padding, so that when $f\equiv 0$ all $R_0$ reflection circuits have the
\emph{exact same} full unitary and pre-state. After each trial, reset all registers to $\ket{0}$
so that all $R_0$ decoded ratios $z_i = (a_i+a'_i)/(b_i+b'_i)$ are mutually independent.

The controller accepts if there exists a pair $(i,i')$ such that both $z_i \in d_i + E$ and
$z_{i'} \in d_{i'} + E$; otherwise it rejects. Notice that no classical verification of the decoded
addresses is performed.

If $f\equiv 0$, Lemma~\ref{lem:basic-history}(4) implies that $z_1,\dots,z_{R_0}$ share a single
common distribution $\mu$ on $F$. Setting $p_i = \mu(d_i + E)$, disjointness of the cosets gives
$\sum_{i=1}^{R_0} p_i \le 1$. By independence and a union bound over the $96(n+1)$ disjoint pairs
$(i,i')$, the false-acceptance probability is at most
\[
  \sum_{(i,i')} p_i p_{i'}
  \le \frac{1}{4}\sum_{(i,i')} (p_i + p_{i'})^2
  \le \frac{1}{4}\left(\sum_{i=1}^{R_0} p_i\right)^2
  \le \frac{1}{4}.
\]
If $f$ is nonempty, set $k^* = \lceil\log_2(2|f^{-1}(1)|)\rceil \in \{1,\dots,n+1\}$. For each of
the $96$ pairs at scale $k^*$, both independent hash seeds isolate a unique mark with probability
at least $(1/8)^2 = 1/64$ by Lemma~\ref{lem:isolation}. Whenever both seeds isolate, indifference
forces $z_i \in d_i + E$ and $z_{i'} \in d_{i'} + E$, so the controller accepts. The failure
probability on nonempty $f$ is therefore at most $(1 - 1/64)^{96} \le e^{-3/2} < 1/4$.
\end{proof}

In Appendix~\ref{app:arith}, we show that replacing the power-of-two field tower with a cyclotomic
binary field tower $K_t = \F_2[X]/(X^{2t}+X^t+1)$ and a transpose-phase multiplication recursion
implements Theorem~\ref{thm:one-two-query} in $O(n\log n\log\log n)$ total time and
Theorem~\ref{thm:log-nonempty} in $O(n^2\log n\log\log n)$ total time, using $O(n)$ qubits.

We now deduce the complexity-class inclusions in whole-circuit $\DQP$. Recall that
$\Pcls_{\parallel}^{\NP}$ is the class of languages decided by a deterministic polynomial-time
machine making one nonadaptive (parallel) batch of polynomially many $\NP$ queries, and
$\BP\cdot\Pcls_{\parallel}^{\NP}$ is the class of languages $L$ for which there exist a polynomial
$p$ and a language $A \in \Pcls_{\parallel}^{\NP}$ such that
$\Pr_{r\in\{0,1\}^{p(|x|)}}[(x,r)\in A \iff x\in L] \ge 2/3$.

\begin{theorem}[$\NP$, $\BP\cdot\Pcls_{\parallel}^{\NP}$, and logarithmic adaptive $\NP$ in $\DQPcom$]\label{thm:np-in-dqp}
The following inclusions hold (under every indifferent theory, without robustness):
\begin{enumerate}
  \item For every Boolean oracle $O$, $\NP^O \subseteq \DQPcom^O$ and
  $\Pcls^{O,\NP^O[O(\log n)]} \subseteq \DQPcom^O$.
  \item Unrelativized (and relative to every Boolean oracle $O$),
  \[
    \BP\cdot\Pcls_{\parallel}^{\NP} \subseteq \DQPcom,
    \qquad\text{and in particular}\qquad
    \NP \cup \coNP \cup \AM \cup \coAM \subseteq \DQPcom.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
We first prove $\BP\cdot\Pcls_{\parallel}^{\NP} \subseteq \DQPcom$; the relativized
$\NP^O$ and $\Pcls^{O,\NP^O[O(\log n)]}$ inclusions follow by the same mechanism.

Let $L\in\BP\cdot\Pcls_{\parallel}^{\NP}$. By standard majority amplification of the public random
string $r$, we may assume that on input $x\in\{0,1\}^n$ and a uniformly random string
$r\in\{0,1\}^{p(n)}$, a deterministic polynomial-time machine generates $M = \poly(n)$ instances
$q_1(x,r),\dots,q_M(x,r)$ of an $\NP$ predicate $V(q,y)$ with witness length $w = \poly(n)$,
obtains their answers $b_1,\dots,b_M \in \{0,1\}$, and evaluates a polynomial-time predicate
$D(x,r,b_1,\dots,b_M)$ that equals $L(x)$ with probability at least $5/6$ over $r$.

Our $\DQP$ controller constructs a single history as follows.
\begin{enumerate}
  \item \emph{Public randomness.} Prepare a uniform superposition over $r\in\{0,1\}^{p(n)}$ using
  Hadamard gates in the first circuit. Keep the register holding $r$ untouched (read-only) for the
  remainder of the entire history. By Born marginal transport and Lemma~\ref{lem:basic-history}(1),
  the observed label $r$ is uniformly random in $\{0,1\}^{p(n)}$ and stays constant at every
  subsequent boundary.
  \item \emph{Parallel witness recovery.} If $M = 0$, no $\NP$ queries are needed and this step is
  omitted. Otherwise, for each $j\in\{1,\dots,M\}$, each scale
  $k\in\{1,\dots,w+1\}$, and each repetition $t\in\{1,\dots,R\}$ with
  $R = \lceil 8\ln(6M)\rceil$, run one isolated Fourier-line trial (as in
  Theorem~\ref{thm:one-two-query}(1) and Lemma~\ref{lem:isolation}, with tag $d=0$) for the
  Boolean database $f_{j,r}(y) = V(q_j(x,r), y)$, resetting all registers \emph{except} $r$ back
  to $\ket{0}$ after each trial. Computing $q_j(x,r)$ and $V(q_j(x,r),y)$ reversibly with clean
  workspace and uncomputing after applying the phase keeps $r$ and the hash seed $S$ strictly
  read-only.
  \item \emph{Classical decoding and verification.} From the returned history, the controller reads
  the fixed label $r$ and computes $q_1(x,r),\dots,q_M(x,r)$. For each $j\in\{1,\dots,M\}$, it
  computes the ratio $z_{j,k,t} = (a+a')/(b+b')$ from every trial $(k,t)$ for question $j$; if
  $z_{j,k,t}\in E$, it sets $y_{j,k,t} = \iota^{-1}(z_{j,k,t})$ and checks classically whether
  $V(q_j(x,r), y_{j,k,t}) = 1$ (discarding ratios outside $E$).
  Set $\hat b_j = 1$ if any candidate passes verification, and $\hat b_j = 0$ otherwise. Output
  $D(x,r,\hat b_1,\dots,\hat b_M)$.
\end{enumerate}

To analyze correctness, condition on the initial label $r$. Every subsequent circuit is block
diagonal in $r$, so by Lemma~\ref{lem:basic-history}(2)--(3) the trials within the fixed block $r$
have their exact conditional Born marginals, and resetting all non-$r$ registers to $\ket{0}$ makes
the trials mutually independent given $r$. Classical verification guarantees that $\hat b_j = 0$
whenever $q_j(x,r)$ is a no-instance. If $q_j(x,r)$ is a yes-instance, then at the scale
$k^* = \lceil\log_2(2|f_{j,r}^{-1}(1)|)\rceil$, each of the $R$ trials isolates a unique witness
with probability at least $1/8$ (Lemma~\ref{lem:isolation}), in which case indifference forces
exact recovery of that witness and hence $\hat b_j = 1$. Thus
$\Pr[\hat b_j = 0 \mid r] \le (7/8)^R \le e^{-R/8} \le 1/(6M)$. By a union bound over
$j=1,\dots,M$, all answers $(\hat b_1,\dots,\hat b_M)$ are correct with probability at least
$5/6$ given $r$. Together with the $1/6$ error of the public-coin predicate $D$, the controller
decides $L(x)$ with probability at least $2/3$. Since $\AM = \BP\cdot\NP$ and
$\Pcls_{\parallel}^{\NP}$ is closed under complement, $\NP\cup\coNP\cup\AM\cup\coAM \subseteq \DQPcom$.

For the relativized statements with a Boolean oracle $O$, the reversible circuit implementing the
query generator $q_j(x,r)$ and the $\NP^O$ verifier simulates each classical oracle read using a
controlled phase query conjugated by Hadamards on the answer bit (looping over the polynomially
many possible query lengths with inactive queries disabled so the circuit is uniform), and the
classical controller computes $q_j(x,r)$ and verifies each decoded witness using its own classical
access to $O$. This gives
$\NP^O \subseteq \DQPcom^O$ (and $\BP\cdot\Pcls_{\parallel}^{\NP^O} \subseteq \DQPcom^O$).
Finally, any deterministic polynomial-time machine making $q(n) = O(\log n)$ adaptive queries to
an $\NP^O$ oracle can be unrolled into a full binary tree of at most $2^{q(n)} = \poly(n)$
nonadaptive $\NP^O$ queries (performing the deterministic $O$-reads along each path classically in
advance, as in Buss and Hay~\cite{BussH91}); running the parallel witness-recovery procedure above
without public coins on all $\poly(n)$ tree queries and following the verified answers down the
tree yields $\Pcls^{O,\NP^O[O(\log n)]} \subseteq \DQPcom^O$.
\end{proof}

%% file: sections/cdqp_pdqp.tex
\section{Circuit Indifference and Non-Collapsing Measurements}\label{sec:cdqp-pdqp}

This section relates gate-level hidden-variable histories ($\CDQP$) to non-collapsing measurements
($\PDQP$). We establish three structural results in one unified development:
\begin{enumerate}
  \item A single explicit transition rule---the \emph{gate rule}---characterizes fixed-gate $\CDQP$:
  every algorithm that works under this one rule can be compiled into an algorithm that works under
  \emph{every} circuit-indifferent theory, with no extra oracle queries.
  \item Every $\PDQP$ experiment can be simulated under the gate rule via hidden-label mixing,
  establishing $\PDQP^O \subseteq \CDQP^O$ (and hence $\PDQP^O \subseteq \DQPcom^O$ by
  Proposition~\ref{prop:cdqp-in-dqp}, answering an open question of~\cite{AaronsonGIMR25}).
  \item Both $\PDQP$ and $\CDQP$ admit a single common description in terms of \emph{coordinate
  circuit-Dieks histories}: unrestricted temporary protection of coordinates yields $\CDQP$,
  whereas restricting temporary protection to $O(\log n)$ qubits per circuit yields $\PDQP$.
\end{enumerate}

\subsection{A single transition rule characterizes fixed-gate \texorpdfstring{$\CDQP$}{CDQP}}\label{sec:gate-rule}

Fix the gate set $\Gset{2}$ (with controlled Boolean phase queries to an oracle $O$). Define the
\emph{gate rule} $\mathcal R$ on a circuit $C = (g_1,\dots,g_m)$ by composing single-gate Markov
transitions along the actual intermediate quantum states $\rho^{(0)},\dots,\rho^{(m)}$:
\begin{itemize}
  \item at each diagonal gate ($T$ or a controlled phase query), leave the computational basis
  label unchanged;
  \item at each classical basis permutation gate ($X$, $\CNOT$, or $\Toffoli$), apply that
  permutation deterministically to the label;
  \item at each Hadamard gate $H$ acting on target qubit $i$, leave all other bits unchanged and
  draw bit $i$ independently from its conditional \emph{post-gate} Born distribution given the
  other bits (using the identity on zero-probability fibers).
\end{itemize}
Each elementary gate kernel preserves Born marginals (at $H$, the marginal on the non-target bits
is unchanged) and respects every basis partition preserved by that gate (any partition preserved by
$H$ keeps the two basis states differing only at bit $i$ in the same part). Composing these kernels
along $C$ therefore defines a valid circuit-indifferent theory $\mathcal R$.

The next theorem shows that designing for $\mathcal R$ is without loss of generality, and that the
compiled circuits need only $\Gset{1} = \{H,T,X,\CNOT\}$ plus the original oracle queries.

\begin{theorem}[Single-rule compiler for $\CDQP$]\label{thm:gate-compiler}
There is a deterministic polynomial-time compiler that, given a circuit list $(C_1,\dots,C_T)$
over $\Gset{2}$ (with controlled Boolean phase queries to an oracle $O$) on $w$ qubits and a unary
precision parameter $1^s$ ($s\ge 1$), produces a circuit list $(C'_1,\dots,C'_{T'})$ over
$\Gset{1}$ (using the exact same number of oracle queries) together with designated boundary
indices such that, for \emph{every} circuit-indifferent theory $\mathcal T$, the distribution of
the selected boundary labels under $\mathcal T$ is within total variation distance $2^{-s}$ of the
full history of $(C_1,\dots,C_T)$ under the gate rule $\mathcal R$.
\end{theorem}

\begin{proof}
We compile $(C_1,\dots,C_T)$ gate by gate, placing a circuit boundary after each elementary step
described below and recording the original circuit boundaries. Every diagonal gate already has
singleton invariant blocks, so indifference forces the label to stay fixed.

\paragraph{Forcing classical permutations.}
A single permutation gate such as $X$ or $\CNOT$ need not force the hidden label to follow its
permutation under an arbitrary circuit-indifferent theory (for example, on a uniform superposition,
the identity matrix also transports the Born law inside the gate's blocks). To force an arbitrary
efficiently invertible classical permutation $F$ on a register $A$ (leaving all spectator qubits
untouched), adjoin a blank register $B$ of the same width as $A$ and submit four separate circuits:
\begin{equation}\label{eq:forced-perm}
  B \gets B \oplus F(A), \qquad
  A \gets A \oplus F^{-1}(B), \qquad
  A \gets A \oplus B, \qquad
  B \gets B \oplus A.
\end{equation}
In the first circuit, $A$ is never modified, so indifference preserves the label of $A$; because
the post-circuit quantum state is supported on pairs $(a, F(a))$, Born marginal transport forces
the label of $B$ to become $F(a)$. In the second circuit, $B$ is preserved and the post-circuit
state is supported on $(0, F(a))$, forcing $A$ to become $0$. The third and fourth circuits
similarly copy $B$ back into $A$ and clear $B$, leaving $(F(a),0)$ on both the quantum state and
the hidden label with probability $1$.

For $X$ and $\CNOT$, each step in~\eqref{eq:forced-perm} uses only $X$ and $\CNOT$ gates that
never modify the protected source register. For $\Toffoli$ (or any multi-controlled classical gate
needed later), we keep the source controls strictly untouched over $\Gset{1}$ by copying the
control bits into fresh scratch qubits via $\CNOT$, executing the exact $\Gset{1}$ decomposition
of $\Toffoli$ on the copies and the destination, and uncomputing the copies. Recall that $\Toffoli$
is $H$ on the target conjugated around the three-qubit controlled sign $(-1)^{abc}$, which is
implemented using $T$ and $T^{-1}$ on parities computed into clean scratch by $\CNOT$ via
\[
  4abc = a + b + c - (a\oplus b) - (a\oplus c) - (b\oplus c) + (a\oplus b\oplus c),
\]
followed by uncomputing the parities. Every elementary gate preserves the original source wires,
and each completed circuit returns all scratch qubits to $\ket{0}$.

\paragraph{Forcing conditional resampling at a Hadamard gate.}
To simulate a Hadamard gate $H$ on qubit $i$, first submit $H$ on qubit $i$ as one circuit, and
then append $r$ identical \emph{forgetting cycles}, each consisting of four pairs of circuits on
qubit $i$: for each angle $\theta \in \{0, \pi/2, \pi/4, -\pi/4\}$, submit the single-qubit
unitary $H\diag(1,e^{-i\theta})$ as one circuit (using powers of $T$ and $H$) followed by its
inverse as the next circuit. Each pair leaves the quantum state unchanged, and every gate
preserves all qubits other than $i$.

Fix any positive-probability value of the non-target qubits; conditional on those bits, the global
pure state restricts to a normalized single-qubit state $\alpha\ket{0} + \beta\ket{1}$ immediately
after the original $H$. Write its Bloch coordinates as
\[
  x = 2\Re(\bar\alpha\beta), \qquad
  y = 2\Im(\bar\alpha\beta), \qquad
  z = |\alpha|^2 - |\beta|^2,
\]
so that $x^2 + y^2 + z^2 = 1$. Applying $H\diag(1,e^{-i\theta})$ rotates the computational-basis
bias $z$ to $x$, $y$, $(x+y)/\sqrt 2$, and $(x-y)/\sqrt 2$ for $\theta = 0,\pi/2,\pi/4,-\pi/4$,
respectively. We claim that at least one of these four intermediate biases $b_\theta$ satisfies
$\bigl||b_\theta| - |z|\bigr| \ge 1/20$. Indeed, if all four lay within $1/20$ of $|z|$, then
$x^2+y^2+z^2=1$ would imply $|z| > 1/2$ (otherwise $x^2+y^2+z^2 \le 2(0.55)^2 + 0.25 < 1$),
and then
\[
  \max\left(\frac{|x+y|}{\sqrt 2}, \frac{|x-y|}{\sqrt 2}\right)
  = \frac{|x|+|y|}{\sqrt 2}
  > \sqrt 2\left(|z| - \frac{1}{20}\right)
  > |z| + \frac{1}{20},
\]
a contradiction.

Now consider any $2\times 2$ column-stochastic matrix $K$ with first-row entries $(u,v)$. For any
two probability distributions $\mu,\nu$ on $\{0,1\}$, one checks directly that
$\TV(K\mu, K\nu) = |u-v|\,\TV(\mu,\nu)$. Moreover, if an input distribution on $\{0,1\}$ has bias
$z = \mu(0) - \mu(1)$, then the output bias is $b_\theta = (u-v)z + (u+v-1)$. Since
$u,v \in [0,1]$, we have $|u+v-1| \le 1 - |u-v|$ (because
$|u+v-1| + |u-v| = \max\{|2u-1|, |2v-1|\} \le 1$). Hence whenever $|u-v| > 1 - 1/40$, we obtain
\[
  \bigl||b_\theta| - |z|\bigr|
  \le \bigl(1 - |u-v|\bigr)|z| + |u+v-1|
  < \frac{1}{40} + \frac{1}{40} = \frac{1}{20}.
\]
Contrapositively, for the angle $\theta$ achieving $\bigl||b_\theta| - |z|\bigr| \ge 1/20$, the
forward transition matrix on this fiber contracts binary total variation by a factor of at most
$39/40$, while every other step in the cycle is a stochastic map and hence nonexpansive.

Since each cycle restores the single-qubit state, the post-Hadamard conditional Born law $\pi$ on
bit $i$ is a fixed point of the cycle's Markov kernel. Comparing the actual incoming distribution
(a point mass on the incoming label) with $\pi$ shows that after $r$ cycles, the distribution of
bit $i$ conditional on any past history ending at that fiber is within $(39/40)^r$ in total
variation of $\pi$. Notice that this bound holds simultaneously across all fibers, even though
different fibers attain the bias separation at different angles $\theta$.

Let $h$ be the total number of Hadamard gates in $(C_1,\dots,C_T)$, and choose
$r = 40\bigl(s + \lceil\log_2(h+1)\rceil + 1\bigr)$, so $(39/40)^r \le 2^{-s}/(h+1)$. Coupling the
compiled history under $\mathcal T$ with the exact $\mathcal R$ history gate by gate (matching
distributions maximally at each simulated Hadamard) yields total variation error at most
$h\cdot 2^{-s}/(h+1) < 2^{-s}$ by a union bound.
\end{proof}

\subsection{Hidden-label mixing and \texorpdfstring{$\PDQP \subseteq \CDQP \subseteq \DQPcom$}{PDQP <= CDQP <= DQP}}\label{sec:mixing}

Under the gate rule $\mathcal R$, we now build an \emph{identity-mixing} gadget that leaves the
quantum state of an $m$-qubit register untouched while refreshing its hidden label to an
independent draw from its current Born distribution.

\begin{lemma}[Hidden-label mixing under the gate rule]\label{lem:mixing}
Let a quantum system be in a global pure state on a protected control register $W_{\mathrm{ctrl}}$
and an $m$-qubit data register ($m\ge 1$, $D=2^m$). For any unary parameter $1^b$ ($b\ge 1$), there
is a uniform polynomial-size circuit sequence over $\Gset{2}$ (in $m+b$) that uses fresh read-only
seed registers $S$, leaves $W_{\mathrm{ctrl}}$ untouched, acts as the identity on the data register
(leaving $S$ in an unentangled uniform superposition at the end), and satisfies the following under
the gate rule $\mathcal R$. Conditional on any fixed positive-probability value of
$W_{\mathrm{ctrl}}$ (with conditional data Born law $\pi$), the joint law of the incoming data
label, the seed $S$, and the outgoing data label is within total variation distance $2^{-b}$ of
replacing the outgoing data label by an independent draw from $\pi$.
\end{lemma}

\begin{proof}
We measure how far a conditional distribution is from the target Born law $\pi$ by its
\emph{density variance}: for a probability distribution $\nu$ absolutely continuous with respect to
$\pi$ with density $f(i) = \nu(i)/\pi(i)$, write
$\Var_\pi(f) = \sum_i \pi(i)(f(i)-1)^2$. By Cauchy--Schwarz,
\begin{equation}\label{eq:tv-var}
  \TV(\nu,\pi) = \frac12\sum_i \pi(i)|f(i)-1| \le \frac12\sqrt{\Var_\pi(f)}.
\end{equation}
Any stochastic transition $M$ transporting a reference law $p$ to $q$ maps a density $f$ relative
to $p$ to the density $g(y) = \E[f(X)\mid Y=y]$ relative to $q$ under the reference coupling
$(X,Y)$, and therefore never increases variance: $\Var_q(g) \le \Var_p(f)$.

\paragraph{Step 1: Exact pair resampling via random XOR masks.}
Given a nonzero mask $v\in\{0,1\}^m$, let $j^*$ be the index of its first set bit, and let
$\sigma_v$ be the invertible $\F_2$-linear permutation that swaps coordinate $j^*$ with coordinate
$1$ and then, for every $j > j^*$ with $v_j = 1$, applies $\CNOT$ from coordinate $1$ to coordinate
$j$. (Since the swap moves the set bit from $j^*$ to $1$ and moves bit $1$ to $j^*$, the remaining
set positions of the swapped mask are precisely the indices $j > j^*$ with $v_j = 1$.) Thus
$\sigma_v(v) = e_1$, so $\sigma_v$ maps each pair $\{i,i\oplus v\}$ to a pair differing only in
coordinate $1$. Applying $\sigma_v$, two Hadamards on coordinate $1$, and $\sigma_v^{-1}$ is the
quantum identity, and under $\mathcal R$ the second Hadamard redraws within each pair
$\{i,i\oplus v\}$ from its conditional Born law. To handle $v=0^m$ uniformly with a fresh uniform
mask register $v$ (prepared by Hadamards and kept read-only), swap coordinate $1$ into an ancilla
qubit controlled on $v\ne 0^m$, apply two unconditional Hadamards on the ancilla, and undo the
controlled swap and $\sigma_v$.

Suppose the current Born law $p$ on $\{0,1\}^m$ is \emph{flat}, meaning $\max_i p(i) \le K/D$ for
a parameter $K \ge 1$. Under a fixed nonzero mask $v$, redrawing inside each pair replaces $f$ by
its $p$-weighted pair average, decreasing $\Var_p(f)$ by
\[
  \sum_{\substack{i < j \\ i\oplus j = v}} \frac{p(i)p(j)}{p(i)+p(j)}\bigl(f(i)-f(j)\bigr)^2,
\]
with the convention $p(i)p(j)/(p(i)+p(j)) := 0$ whenever $p(i) = p(j) = 0$.
Averaging over a uniform mask $v\in\{0,1\}^m$ visits every unordered pair $\{i,j\}$ with
probability $1/D$. Since $p(i)+p(j) \le 2K/D$, the expected variance drop is at least
\[
  \frac{1}{D}\sum_{i<j}\frac{p(i)p(j)}{p(i)+p(j)}(f(i)-f(j))^2
  \ge \frac{1}{2K}\sum_{i<j} p(i)p(j)(f(i)-f(j))^2
  = \frac{1}{2K}\Var_p(f).
\]
Thus each independent uniform XOR-matching round contracts expected density variance by a factor
of at most $1 - 1/(2K) \le e^{-1/(2K)}$.

\paragraph{Step 2: Spreading arbitrary pure states to flat Born laws.}
An arbitrary pure state $\ket{\psi}$ on $m$ qubits need not be flat. To flatten it, choose an
integer $k\ge 1$ and prepare $t = 2km + k$ independent uniform $\F_2$-linear maps
$A_1,\dots,A_t \colon \F_2^m \to \F_2^{\lceil\log_2(8k^2)\rceil}$ together with $t$ independent
uniform sign tables $\tau_1,\dots,\tau_t \colon \F_2^{\lceil\log_2(8k^2)\rceil} \to \{\pm 1\}$,
stored in fresh read-only seed registers prepared by Hadamards. Define the random sign function
$\sigma(x) = \prod_{r=1}^t \tau_r(A_r x)$ and apply the diagonal sign gate
$\ket{x}\mapsto \sigma(x)\ket{x}$ followed by $H^{\otimes m}$.

For any fixed ordered list of $2k$ strings in $\{0,1\}^m$, a single random linear map $A_r$ maps
all distinct strings in the list to distinct outputs with probability at least
$1 - \binom{2k}{2}/(8k^2) \ge 1/2$. Hence the probability that \emph{no} map $A_r$ separates a
given list is at most $2^{-t}$, and by a union bound over all $D^{2k}$ lists, every list of $2k$
strings is separated by some $A_r$ except with probability at most $D^{2k} 2^{-t} = 2^{-k}$.
Conditioned on such good linear maps, the signs $\{\sigma(x)\}$ are $2k$-wise independent (for
any $2k$-tuple, condition on all tables other than a separating one).

Write $\ket{\psi} = \sum_x c_x\ket{x}$ with $\sum_x |c_x|^2 = 1$. After applying the random signs
and $H^{\otimes m}$, each output coordinate $y$ has probability $p(y) = D^{-1}\bigl|\sum_x (-1)^{x\cdot y} c_x\sigma(x)\bigr|^2$.
Conditioned on good linear maps, expanding the $2k$-th moment of
$Z_y = \sum_x (-1)^{x\cdot y} c_x\sigma(x)$ kills every term in which some index appears with odd
multiplicity; every surviving tuple can be covered by a pairing of its $2k$ positions, and there
are at most $(2k-1)!! \le (2k)^k$ pairings, each contributing at most $\bigl(\sum_x |c_x|^2\bigr)^k = 1$.
Hence $\E[|Z_y|^{2k}] \le (2k)^k$. Setting $K = 8k$, Markov's inequality and a union bound over all
$D$ coordinates give
\[
  \Pr\bigl[\max_y p(y) > K/D\bigr]
  \le 2^{-k} + D\cdot \frac{(2k)^k}{(8k)^k}
  = 2^{-k} + D 4^{-k}.
\]

\paragraph{Step 3: Combining spreading and matching.}
Our mixing gadget generates the spreading seed, applies the spreading transform (random signs
followed by $H^{\otimes m}$), performs $L$ independent uniform XOR-matching rounds (generating each
fresh mask by Hadamards immediately before its round and keeping it read-only), and finally applies
the inverse spreading transform ($H^{\otimes m}$ followed by the same random signs). Under
$\mathcal R$, generating a fresh read-only seed register draws independent uniform bits given the
entire past.

Given an initial data label $i$ of positive probability $\pi(i)$, its initial density relative to
$\pi$ is the point mass $\1_i/\pi(i)$, which has variance $1/\pi(i) - 1$. Averaged over $i\sim\pi$,
the initial variance is $|\supp(\pi)| - 1 \le D$. On any good spreading seed (where $\max_y p(y)\le K/D$),
neither the spreading transform nor its inverse increases variance, and the $L$ matching rounds
contract the expected variance to at most $D e^{-L/(2K)}$. Applying~\eqref{eq:tv-var} and
Cauchy--Schwarz over the initial label and seeds, and bounding bad spreading seeds by $1$, the
total variation error from an independent outgoing draw is at most
\[
  2^{-k} + D 4^{-k} + \frac12\sqrt{D e^{-L/(2K)}}.
\]
Choosing $k = m + b + 4$ and $L = 2K(m + 2b + 4)$ makes this error strictly less than $2^{-b}$,
with polynomial circuit size in $m + b$.
\end{proof}

Combining Theorem~\ref{thm:gate-compiler} and Lemma~\ref{lem:mixing} immediately yields the
simulation of $\PDQP$ in $\CDQP$, and hence in $\DQPcom$.

\begin{theorem}[$\PDQP \subseteq \CDQP \subseteq \DQPcom$]\label{thm:pdqp-in-cdqp}
For every Boolean oracle $O$, there is a deterministic polynomial-time compiler that, given a
$\PDQP^O$ query $(C_1,M_1,\dots,C_J,M_J)$ and unary precision $1^s$, produces a single $\CDQP^O$
query over $\Gset{1}$ (using the exact same number of oracle queries) whose selected boundary bits
have total variation distance at most $2^{-s}$ from the joint distribution of all ordinary
measurement outcomes and all non-collapsing samples, under \emph{every} circuit-indifferent theory.
In particular,
\[
  \PDQP^O \subseteq \CDQP^O \subseteq \DQPcom^O.
\]
\end{theorem}

\begin{proof}
We first simulate the $\PDQP^O$ query under the gate rule $\mathcal R$ to total variation error
$2^{-s-1}$. Pad an empty data register with a single zero qubit, and assume $J\ge 1$. For each
stage $j=1,\dots,J$:
\begin{enumerate}
  \item Run $C_j$ on the data register, then copy the bits of $M_j$ into a fresh permanent
  classical record register $R_j$ via CNOTs (leaving $R_j$ untouched thereafter). Read the data
  register at this boundary as the $j$-th non-collapsing sample.
  \item Apply the identity-mixing gadget of Lemma~\ref{lem:mixing} to the data register with
  precision parameter $b = s + 1 + \lceil\log_2 J\rceil$, keeping all earlier record and seed
  registers untouched.
\end{enumerate}
By deferred measurement, expanding the global pure state in the basis of the permanent record
registers $(R_1,\dots,R_j)$ produces each ordinary trajectory with its exact probability and the
corresponding post-measurement pure state on the data register, while all seed registers factor out
at the ends of the mixing gadgets. Consider replacing the $J$ mixing gadgets in chronological order
by ideal steps that draw fresh uniform seeds and an independent sample from the current conditional
Born law of the data register. Under this idealization, stage $j$ starts from a fresh Born label
conditional on the record so far, so Born transport within the fixed record block produces the
exact joint distribution of the next ordinary outcome $m_j$ and an independent sample from the
post-measurement state $\ket{\psi_j}$. Because the incoming marginal at each gadget is always the
true Born law, replacing each gadget incurs total variation error at most $2^{-b}$ by
Lemma~\ref{lem:mixing}, and subsequent Markov kernels are nonexpansive in total variation. The
total error over all $J$ stages is at most $J 2^{-b} \le 2^{-s-1}$.

Compiling the resulting $\mathcal R$-history via Theorem~\ref{thm:gate-compiler} at precision
$s+1$ produces a $\CDQP^O$ query over $\Gset{1}$ with total error at most $2^{-s}$ under every
circuit-indifferent theory, adding no oracle queries. To obtain the complexity-class containment
$\PDQP^O \subseteq \CDQP^O$ (which does not need to preserve the query count of a single run), we
run $201$ independent copies of the $\PDQP^O$ query in parallel on disjoint registers and take the
majority vote: by Chebyshev's inequality, the ideal error is at most
$(201\cdot\frac14)/(201\cdot\frac16)^2 = 9/201 < 1/16$. Compiling this amplified query with
$s=4$ gives total error at most $9/201 + 2^{-4} < 1/8 < 1/3$.
The inclusion $\CDQP^O \subseteq \DQPcom^O$ is Proposition~\ref{prop:cdqp-in-dqp}.
\end{proof}

\subsection{Coordinate circuit-Dieks histories: a unified view of \texorpdfstring{$\PDQP$}{PDQP} and \texorpdfstring{$\CDQP$}{CDQP}}\label{sec:coord-dieks}

Why can $\CDQP$ decide languages outside $\PDQP$, even though both admit the same gate-level
indifference framework? We now characterize both classes inside one common single-rule model---the
\emph{coordinate circuit-Dieks rule}---where the distinction reduces to a single parameter: how many
protected qubits a circuit holds temporarily and later releases.

Recall from~\cite[Appendix~B]{AaronsonBFL16} (adapting Aaronson's reformulation~\cite{Aaronson05}
of Dieks~\cite{Dieks94}) the \emph{circuit Dieks theory}: for a circuit $C$, partition the computational basis into the connected components
of the undirected graph joining basis states $i,j$ whenever some elementary gate of $C$ has a
nonzero $(j,i)$ entry. These components are the finest partition preserved by every gate of $C$.
Given incoming label $i$ in component $B$, the circuit Dieks rule draws the outgoing label from
the post-circuit Born law conditioned on $B$ (staying at $i$ if $B$ has mass $0$).

\begin{definition}[Coordinate circuit-Dieks histories and temporary protection]\label{def:coord-dieks}
A \emph{coordinate circuit list} is a list of circuits $(C_1,\dots,C_T)$ on $w$ qubits together
with subsets of wires $S_1,\dots,S_T \subseteq \{1,\dots,w\}$ such that, for each $t$, the
connected components of the individual-gate support graph of $C_t$ are precisely the fibers of
restriction to $S_t$ (each gate of $C_t$ preserves the bits in $S_t$, and the remaining wires are
connected, which can always be enforced by appending $H,H$ to every wire outside $S_t$).
Under the \emph{coordinate circuit-Dieks rule}, starting from $Z_0 = 0^w$, step $t$ draws $Z_t$
from the post-circuit Born distribution $p_t$ conditioned on $Z_t|_{S_t} = Z_{t-1}|_{S_t}$,
independently of $Z_0,\dots,Z_{t-2}$ given $Z_{t-1}$.

For each $t\in\{1,\dots,T\}$, define the \emph{permanently protected} wires and \emph{temporarily
protected} wires at step $t$ by
\[
  P_t = \bigcap_{j=t}^{T} S_j, \qquad R_t = S_t \setminus P_t.
\]
Thus $P_1 \subseteq P_2 \subseteq \dots \subseteq P_T$, while $R_t$ consists of the wires
protected during circuit $t$ that will be released (unprotected) in some later circuit $j > t$.
\end{definition}

\begin{theorem}[Coordinate characterization of $\PDQP$ and $\CDQP$]\label{thm:coord-char}
For every Boolean oracle $O$, with uniform polynomial-time controllers over $\Gset{2}$ (with
controlled phase queries):
\begin{enumerate}
  \item A language belongs to $\CDQP^O$ if and only if it is decided with error at most $1/3$ by
  a coordinate circuit-Dieks history (with unrestricted temporary protection $R_t$).
  \item A language belongs to $\PDQP^O$ if and only if it is decided with error at most $1/3$ by
  a coordinate circuit-Dieks history with $|R_t| = O(\log n)$ for every $t\in\{1,\dots,T\}$ (and
  in fact $R_t = \emptyset$ already suffices for $\PDQP^O$).
\end{enumerate}
More quantitatively, for any coordinate circuit list $(C_1,\dots,C_T)$ with temporary sets
$R_1,\dots,R_T$ and any positive integers $B_1,\dots,B_T$, there is a single $\PDQP^O$ query (using
no extra oracle queries) of size polynomial in the circuit list, $w$, and $\sum_{t=1}^T B_t$ that
simulates the coordinate circuit-Dieks history $(Z_0,\dots,Z_T)$ to total variation error at most
\begin{equation}\label{eq:backwards-tv}
  \sum_{t=1}^{T} \frac{2^{|R_t|}}{B_t + 1}.
\end{equation}
\end{theorem}

\begin{proof}
We establish the two parts in turn.

\paragraph{Proof of (1).}
First, suppose $L\in\CDQP^O$. Then the controller succeeds under the gate rule $\mathcal R$. We
split every circuit into one circuit per elementary gate, keeping the original boundary indices.
A diagonal gate protects all wires ($S_t = \{1,\dots,w\}$); a Hadamard on qubit $i$ protects all
wires except $i$; and a classical permutation gate $F$ on register $A$ is replaced by the four
circuits of~\eqref{eq:forced-perm} using a fresh zero register $B$ (protecting $A$, $B$, $B$, and
$A$, respectively, alongside all spectators, and padding unprotected wires with $H,H$ as needed).
Born support forces the permutation deterministically and restores the transformed register to $A$,
so the coordinate circuit-Dieks history reproduces the gate rule $\mathcal R$ identically.

Conversely, suppose a language is decided by a coordinate circuit-Dieks history $(C_1,\dots,C_T)$
with protected sets $(S_1,\dots,S_T)$. By Theorem~\ref{thm:gate-compiler}, it suffices to simulate
this history to exponentially small total variation error under the gate rule $\mathcal R$ (after
constant parallel amplification of the coordinate history to leave error slack). We run each
circuit $C_t$ under $\mathcal R$: since every gate of $C_t$ preserves $S_t$, $\mathcal R$
preserves the label on $S_t$ and transports the Born marginal inside each fiber of $S_t$. At the
end of $C_t$, if $\{1,\dots,w\}\setminus S_t$ is nonempty, we apply the identity-mixing gadget of
Lemma~\ref{lem:mixing} to the complement wires $\{1,\dots,w\}\setminus S_t$, keeping $S_t$ (and
all previous seed registers) untouched (if $S_t = \{1,\dots,w\}$, no mixing is needed). Replacing
the mixing gadgets from last to first by exact conditional redraws incurs total variation error at
most $T\cdot 2^{-b}$, reproducing the coordinate circuit-Dieks law to arbitrary inverse-exponential
precision.

\paragraph{Proof of (2): running a history backwards in $\PDQP$.}
In one direction, any $\PDQP^O$ query $(C_1,M_1,\dots,C_T,M_T)$ is realized directly as a
coordinate circuit-Dieks history with $R_t = \emptyset$: after each $C_t$, copy the ordinarily
measured bits $M_t$ into a fresh record register $K_t$ by CNOTs, set $S_t = K_1\cup\dots\cup K_{t-1}$
(leaving all other wires unprotected and padded with $H,H$), and set $S_1 = \emptyset$. Because
the sets $S_t$ are nested ($S_1 \subseteq S_2 \subseteq \dots \subseteq S_T$), we have
$P_t = S_t$ and $R_t = \emptyset$. Orthogonality of the permanent record states implies that
conditional on the record so far, step $t$ draws the next ordinary outcome $m_t$ with its exact
probability and samples the post-measurement state independently of earlier samples, reproducing
the $\PDQP^O$ joint distribution exactly.

In the reverse direction, let $(C_1,\dots,C_T)$ be a coordinate circuit list with protected sets
$S_t$, permanent sets $P_t = \bigcap_{j\ge t} S_j$, and temporary sets $R_t = S_t \setminus P_t$.
At step $t$, the joint probability of $(Z_{t-1},Z_t) = (x,y)$ inside a fiber of $S_t$ of mass
$d > 0$ is $p_{t-1}(x)p_t(y)/d$ whenever $x|_{S_t} = y|_{S_t}$. By the Markov property, the
\emph{time-reversed} chain is also Markov: conditional on the entire suffix $(Z_t,\dots,Z_T)$ with
$Z_t = y$, the preceding label $Z_{t-1}$ is distributed according to $p_{t-1}$ conditioned on
$Z_{t-1}|_{S_t} = y|_{S_t}$.

We simulate this time-reversed Markov chain in a single $\PDQP^O$ query without sample feedback.
Before executing $C_t$, our $\PDQP^O$ query performs an ordinary computational-basis measurement
of the newly permanent wires $P_t \setminus P_{t-1}$ (starting from $P_0 = \emptyset$) and takes
$B_t$ non-collapsing samples of the full state using identity steps, and then executes $C_t$; after
$C_T$, it takes one final non-collapsing sample $Z_T$. Because every wire in $P_t$ is preserved by
all circuits $C_t,\dots,C_T$, the measurement projectors on $P_1,\dots,P_T$ commute with all
subsequent circuits. Consequently, the joint distribution of the ordinary record $a$ (the values of
all bits in $P_T$) and the final sample $Z_T$ is identical to the unmeasured distribution $p_T$
(with $a = Z_T|_{P_T}$), and conditional on $a$, the packet of $B_t$ samples collected before $C_t$
consists of $B_t$ independent draws from $p_{t-1}$ conditioned on agreement with $a$ on $P_t$.

Given the $\PDQP^O$ reply, the classical decoder reconstructs $(Z_T, Z_{T-1}, \dots, Z_1)$
backwards: starting from $Z_T$, at step $t$ it scans the $B_t$ samples in packet $t$ and sets
$Z_{t-1}$ to the \emph{first} sample whose restriction to $R_t$ agrees with $Z_t|_{R_t}$ (outputting
a failure symbol if no sample in packet $t$ matches). Notice that every sample in packet $t$
already agrees with $a|_{P_t} = Z_t|_{P_t}$, so matching on $R_t$ is equivalent to matching on
$S_t = P_t \cup R_t$.

To bound the failure probability, couple this finite-packet decoder with an ideal decoder that has
unlimited independent draws in each packet. Because the ideal decoder draws from $p_{t-1}$
conditioned on $P_t$ until hitting $Z_t|_{R_t}$, it implements the exact time-reversed transition
kernel, and its output distribution is precisely the coordinate circuit-Dieks history. Conditional
on the entire permanent record $a$ and on $(Z_t,\dots,Z_T)$, packet $t$ is independent of
$(Z_t,\dots,Z_T)$ given $a|_{P_t}$, so the conditional probability that the ideal decoder overruns
packet $t$ equals $(1 - d_r)^{B_t}$, where $r = Z_t|_{R_t}$ and
$d_r = \Pr_{p_{t-1}}[R_t = r \mid P_t = a|_{P_t}]$. Averaging over the ideal reversed chain
$(Z_1,\dots,Z_T)$---whose marginal at step $t$ is $p_t$, so the marginal law of $Z_t|_{R_t}$ given
$Z_t|_{P_t} = a|_{P_t}$ is the \emph{same} law $(d_r)$ because $C_t$ preserves
$S_t = P_t\cup R_t$---the overall probability of overrunning packet $t$ is
\[
  \E_{a|_{P_t}}\!\left[\sum_{r\in\{0,1\}^{|R_t|}} d_r (1 - d_r)^{B_t}\right]
  \le \sum_{r\in\{0,1\}^{|R_t|}} \frac{1}{B_t + 1}
  = \frac{2^{|R_t|}}{B_t + 1},
\]
using the elementary inequality $u(1-u)^B \le \frac{1}{B+1}$ for all $u\in[0,1]$ (including $u=0$,
and verified on $(0,1]$ by maximizing at $u = 1/(B+1)$, where $(1 - 1/(B+1))^B \le 1$). Summing
over $t=1,\dots,T$ establishes~\eqref{eq:backwards-tv}. When $|R_t| = O(\log n)$, setting
$B_t = 16 T \cdot 2^{|R_t|} = \poly(n)$ makes the simulation error at most $1/16$, which yields a
bounded-error $\PDQP^O$ algorithm after constant parallel amplification.
\end{proof}

%% file: sections/gate_search_oracle.tex
\section{Gate-Level Search and the Oracle Hierarchy}\label{sec:gate-search}

Section~\ref{sec:fourier-np} showed that whole-circuit indifference solves unstructured search in
$O(\log N)$ internal queries, and Section~\ref{sec:cdqp-pdqp} established the inclusion chain
$\PDQP^O \subseteq \CDQP^O \subseteq \DQPcom^O$ along with the coordinate circuit-Dieks
characterization of $\PDQP$ and $\CDQP$. Here we establish the complementary lower bounds and
separations for gate-level indifference:
\begin{enumerate}
  \item Unstructured search in gate-level $\CDQP$ has optimal tradeoff $Q^2 T = \Theta(N)$ (for
  $1 \le Q \le \lceil\sqrt N\rceil$) and optimal total cost $Q + T = \Theta(N^{1/3})$, improving
  the $\Omega(N^{1/4})$ bound of~\cite{AaronsonBFL16} to tight (Theorem~\ref{thm:cdqp-search}).
  \item A single Boolean oracle $O$ witnesses both strict inclusions
  $\PDQP^O \subsetneq \CDQP^O \subsetneq \DQPcom^O$ and simultaneously shows that the
  $O(\log n)$ temporary-protection threshold of Theorem~\ref{thm:coord-char} is sharp against
  $\PDQP^O$ (Theorem~\ref{thm:oracle-hierarchy}).
\end{enumerate}

\subsection{Tight \texorpdfstring{$\Theta(N^{1/3})$}{Theta(N\textasciicircum(1/3))} unstructured search in gate-level \texorpdfstring{$\CDQP$}{CDQP}}\label{sec:cdqp-search}

We first record the affinity-drop inequality for the circuit Dieks theory, which charges squared
quantum state distance once per observed circuit boundary rather than linear total variation
distance as in~\cite[Appendix~B]{AaronsonBFL16}.

\begin{lemma}[Affinity drop under the circuit Dieks theory]\label{lem:affinity-drop}
Consider two executions of a circuit list $(C_1,\dots,C_T)$ on different oracles whose elementary
gates have the same individual-gate support graphs at every circuit $C_t$ (as holds for all
diagonal phase queries). Let $\ket{\psi_t}, \ket{\phi_t}$ be the pure states after circuit $C_t$,
and let $P_t, P'_t$ be the laws of the prefix history $(v_0,\dots,v_t)$ under the circuit Dieks
theory (Section~\ref{sec:coord-dieks}). Then the prefix affinity $A_t = A(P_t, P'_t)$ satisfies
\[
  A_{t-1} - A_t \le \frac12 \|\ket{\psi_t} - \ket{\phi_t}\|_2^2
  \qquad\text{for every } t \in \{1,\dots,T\},
\]
and consequently
\[
  \TV(P_T, P'_T)^2 \le 2(1 - A_T) \le \sum_{t=1}^{T} \|\ket{\psi_t} - \ket{\phi_t}\|_2^2.
\]
\end{lemma}

\begin{proof}
At step $t$, let $\mathcal B$ be the common partition into connected components of the
individual-gate support graph of $C_t$. For each $B \in \mathcal B$, write $p_t, p'_t$ for the
post-circuit Born laws of $\ket{\psi_t}, \ket{\phi_t}$, write $m_B = \sum_{j\in B} p_t(j)$ and
$m'_B = \sum_{j\in B} p'_t(j)$ for the component masses (which equal the incoming component masses
by block unitarity), and write $\alpha_B = \sum_{j\in B} \sqrt{(p_t(j)/m_B)(p'_t(j)/m'_B)}$ for
the affinity of the conditional outgoing laws in $B$ (taking $\alpha_B = 1$ if $m_B = 0$ or
$m'_B = 0$).

Every prefix $h$ of length $t-1$ ending in component $B$ extends to time $t$ via the same
conditional outgoing distributions on $B$, multiplying its affinity contribution
$\sqrt{P_{t-1}(h) P'_{t-1}(h)}$ by $\alpha_B$. By Cauchy--Schwarz over all prefixes $h$ ending in
$B$,
\[
  \sum_{h:\,\mathrm{last}(h)\in B} \sqrt{P_{t-1}(h) P'_{t-1}(h)}
  \le \left(\sum_{h:\,\mathrm{last}(h)\in B} P_{t-1}(h)\right)^{1/2}
      \left(\sum_{h:\,\mathrm{last}(h)\in B} P'_{t-1}(h)\right)^{1/2}
  = \sqrt{m_B m'_B}.
\]
Multiplying by $1 - \alpha_B \ge 0$ and summing over $B \in \mathcal B$ gives
\begin{align*}
  A_{t-1} - A_t
  &\le \sum_{B\in\mathcal B} \sqrt{m_B m'_B}\,(1 - \alpha_B)
   = \sum_{B\in\mathcal B} \sqrt{m_B m'_B} - \sum_j \sqrt{p_t(j) p'_t(j)} \\
  &\le 1 - \sum_j \sqrt{p_t(j) p'_t(j)}
   = \frac12\sum_j \bigl(\sqrt{p_t(j)} - \sqrt{p'_t(j)}\bigr)^2
   \le \frac12 \|\ket{\psi_t} - \ket{\phi_t}\|_2^2,
\end{align*}
using Cauchy--Schwarz ($\sum_B \sqrt{m_B m'_B} \le 1$) and
$\bigl||\psi_t(j)| - |\phi_t(j)|\bigr| \le |\psi_t(j) - \phi_t(j)|$. Summing from $t=1$ to $T$
(with $A_0 = 1$) and applying~\eqref{eq:tv-affinity} completes the proof.
\end{proof}

To obtain a matching $Q+T = O(N^{1/3})$ upper bound in $\CDQP$ without increasing the number of
observed circuits $T$ via the general compiler of Theorem~\ref{thm:gate-compiler}, we use a direct
\emph{verified-outcome amplification} gadget that works under every circuit-indifferent theory.

\begin{lemma}[Amplifying a verified outcome in $\CDQP$]\label{lem:cdqp-amp}
Suppose a unitary circuit $U_{\mathrm{prep}}$ over $\Gset{1}$ (using $q$ controlled phase queries
to $f$) prepares from $\ket{0^w}$ a state whose computational-basis measurement yields a clean
success flag such that \emph{every} basis outcome with success flag $1$ carries a classically
verifiable valid witness (in particular, on $f\equiv 0$ the flag is $0$ with probability $1$), and
such that the flag equals $1$ with probability $p$. Then for any known lower bound
$p_0 \in (0,1]$, there is a single $\CDQP$ circuit list over $\Gset{1}$ using $O(q)$ total queries
and $O(1/p_0)$ observed transitions that, under \emph{every} circuit-indifferent theory, outputs a
valid witness with probability at least $2/3$ whenever $p \ge p_0$ and never outputs a false
witness when $p = 0$.
\end{lemma}

\begin{proof}
We construct one trial block using a single controlled execution of $U_{\mathrm{prep}}$ and
$O(1/p_0)$ observed circuits, and then repeat the entire block a constant number of times on fresh
protected registers.

\paragraph{Preparation with a uniform reference branch.}
In the first circuit, prepare a fair branch qubit $B$ in $\frac{\ket{0}+\ket{1}}{\sqrt 2}$. On
$B = 0$, prepare the uniform superposition over the full work space of dimension $D = 2^m$
(including the original verification flag, all preparation workspace, and eight fresh ancilla bits).
On $B = 1$, run $U_{\mathrm{prep}}$ and apply Hadamards to the eight fresh ancilla bits. Set a new
success flag $F$ to $1$ if and only if $B = 1$, the original verification flag is $1$, and all
eight ancilla bits are $0$; then toggle $B$ controlled on $F$ (implemented over $\Gset{1}$ via
clean scratch). Keep $B$ untouched in all subsequent circuits, discarding any run whose observed
label has $B = 1$. Suppressing clean scratch, the unnormalized quantum state in the active block
$B = 0$ is
\[
  \frac{1}{\sqrt 2}\left(\frac{1}{\sqrt D}\sum_{z\in\{0,1\}^m}\ket{z,0}
                       + \sum_{z\in\{0,1\}^m} v_z \ket{z,1}\right),
\]
where the last bit is $F$, every $z$ with $v_z \ne 0$ carries a valid witness, and
$\beta = \|v\|_2^2 = p / 256$. (The eight extra zero-tested ancillas ensure $\beta \le 1/256$.)
The initial label lies in the active block $(B=0, F=0)$ with probability $1/2$.

\paragraph{One amplification trial.}
Starting from the active state above, each trial runs seven observed circuits (all preserving $B$
and all earlier registers):
\begin{enumerate}
  \item Prepare fresh uniform seed bits (by Hadamards on new zero qubits, kept read-only
  thereafter) specifying a uniformly random degree-$\le 3$ polynomial $g\colon \F_2^m \to \F_2$,
  which gives $4$-wise independent signs $\sigma(z) = (-1)^{g(z)}$.
  \item Controlled on $F = 1$ (keeping $F$ and all seed bits strictly untouched at every
  elementary gate via the source-copy construction of Theorem~\ref{thm:gate-compiler}), apply the
  diagonal sign $\sigma(z)$ followed by $H^{\otimes m}$ to the work register, transforming $(v_z)$
  into amplitudes $(w_z)$ with $\|w\|_2^2 = \beta$.
  \item Apply $H^{\otimes m}$ to the work register in one circuit and undo $H^{\otimes m}$ in the
  next circuit (preserving $F$ and the seed). Inside $F = 0$, the first circuit forces the work
  label to $0^m$, so the second circuit redraws $z \in \{0,1\}^m$ uniformly at random, independent
  of the past given $(B=0, F=0)$ and the seed.
  \item Apply $H$ to the flag qubit $F$ in one circuit and undo $H$ in the next circuit
  (preserving $z$ and the seed).
  \item Controlled on $F = 1$ (again preserving $F$ and the seed gate by gate), undo $H^{\otimes m}$
  and the diagonal sign $\sigma(z)$, and record the resulting label $(B, z, F)$.
\end{enumerate}
The entire trial is the quantum identity on the active state (with fresh unentangled seed qubits),
so it can be repeated sequentially with fresh seeds; although the incoming active hidden labels
need not be independent across trials, the lower bound established below holds uniformly
conditional on every preceding failure history. Whenever a trial ends with $(B=0, F=1)$, Born
support guarantees that $z$ contains a valid witness.

To lower-bound the probability of reaching $F = 1$ in a single trial given any past history ending
at $(B=0, F=0)$, fix the seed and the refreshed uniform label $z$, and put $u = D|w_z|^2$. On the
two-state fiber $\{0,1\}$ of $F$ at fixed $z$, the conditional probabilities of $F = 0$ and
$F = 1$ are $1/(1+u)$ and $u/(1+u)$. After the first $H$ on $F$, the two intermediate
probabilities are $\frac12 \pm \frac{\Re(w_z \sqrt D)}{1+u}$, each at least
$\frac12 - \frac{\sqrt u}{1+u}$. Whenever $u \le 1/16$, each intermediate probability is at least
$1/4$, while incoming $F = 1$ has mass $u/(1+u) \le 1/16$; therefore, under \emph{every} valid
stochastic transport of the first $H$, incoming $F = 0$ supplies at least half of each
intermediate probability (since $1/16 \le \frac12\cdot\frac14$). Likewise, on the
second $H$, the two intermediate outcomes send total mass $u/(1+u)$ to $F = 1$, so by the Markov
property the transition probability from $F = 0$ to $F = 1$ is at least $\frac12 \cdot \frac{u}{1+u} \ge u/4$
whenever $u \le 1/16$.

Averaging over the $4$-wise independent signs $\sigma$, for every $z\in\{0,1\}^m$ we have
$\E[u] = \beta$ and $\E[u^2] \le 3\beta^2$ (expanding $|w_z|^4$ leaves only paired indices, and
the three pairings each contribute at most $\|v\|_2^4 = \beta^2$). Hence
\[
  \E\bigl[u \cdot \1[u \le 1/16]\bigr]
  = \E[u] - \E\bigl[u \cdot \1[u > 1/16]\bigr]
  \ge \beta - 16\E[u^2]
  \ge \beta - 48\beta^2
  \ge \frac{\beta}{2},
\]
since $\beta \le 1/256$. Thus each trial reaches $(B=0, F=1)$ with probability at least
$\beta/8 = p/2048$, uniformly over every preceding failure history.

Running $\lceil 2048/p_0\rceil$ trials on one active block yields a valid witness with probability
at least $1 - e^{-1} > 1/2$ conditional on starting at $(B=0, F=0)$ (overall probability at least
$1/4$). Repeating this entire construction $5$ times on disjoint fresh registers (keeping all
earlier registers untouched) boosts the success probability to at least $1 - (3/4)^5 > 2/3$ using
$O(q)$ queries and $O(1/p_0)$ transitions.
\end{proof}

We now determine the exact unstructured search complexity of gate-level $\CDQP$.

\begin{theorem}[Optimal unstructured search in gate-level $\CDQP$]\label{thm:cdqp-search}
Let $N = 2^n$ ($n \ge 1$) and $f\colon \{0,1\}^n \to \{0,1\}$. In gate-level $\CDQP$ with internal
controlled phase queries $Q$ and $T$ observed circuits (no classical database reads):
\begin{enumerate}
  \item \emph{Lower bound:} Even deciding empty versus singleton databases with error at most
  $1/3$ (allowing arbitrary oracle-independent gates and unrestricted classical decoding) requires
  \[
    \sum_{t=1}^{T} q_t^2 \ge \frac{N}{36}, \qquad Q^2 T \ge \frac{N}{36}, \qquad Q + T = \Omega(N^{1/3}),
  \]
  where $q_t$ is the cumulative number of queries through circuit $t$ and $Q = q_T$. With up to
  $c$ additional classical database reads before or after the history,
  $c + 2Q\sqrt{N T} \ge N/3$, and this bound holds uniformly in any fixed independent background
  oracle.
  \item \emph{Matching upper bound:} For every integer $1 \le q \le \lceil\sqrt N\rceil$, a fixed
  $\CDQP$ circuit list over $\Gset{1}$ using $Q = O(q)$ controlled phase queries and
  $T = O(N/q^2)$ observed circuits finds a marked address with probability at least $2/3$ on every
  nonempty database $f$ (of arbitrary marked-set size) and never errs on $f\equiv 0$, under every
  circuit-indifferent theory. Setting $q = \lceil N^{1/3}\rceil$ achieves $Q + T = \Theta(N^{1/3})$.
\end{enumerate}
\end{theorem}

\begin{proof}
We prove the lower and upper bounds separately.

\paragraph{Proof of (1).}
Use the circuit Dieks theory, whose components depend only on the non-query gates and are unchanged
by diagonal phase queries (including any fixed background oracle). Freeze the circuit list on the
empty-database pre-history classical transcript (if classical reads are allowed), and let $u_x$ be
the probability that the empty run ever reads address $x$ classically ($\sum_{x=1}^N u_x \le c$).
Compare the empty run with singleton $x$. At the $j$-th query of the empty run, let $w_{j,x}$ be
the pre-query probability mass on enabling address $x$ ($\sum_{x=1}^N w_{j,x} \le 1$). Inserting
the marked query on the empty pre-state increases the Euclidean state distance by at most
$2\sqrt{w_{j,x}}$, so by the triangle inequality and Cauchy--Schwarz, at boundary $t$ we have
\[
  \sum_{x=1}^{N} \|\ket{\psi_t} - \ket{\psi_t^x}\|_2^2
  \le \sum_{x=1}^{N} \left(\sum_{j=1}^{q_t} 2\sqrt{w_{j,x}}\right)^2
  \le 4 q_t \sum_{j=1}^{q_t} \sum_{x=1}^{N} w_{j,x}
  \le 4 q_t^2.
\]
Writing $\delta_x = \TV(P_T^\emptyset, P_T^x)$, Lemma~\ref{lem:affinity-drop} yields
$\sum_{x=1}^N \delta_x^2 \le 4\sum_{t=1}^T q_t^2 \le 4 T Q^2$.

Without classical reads ($c = 0$), bounded error requires $\delta_x \ge 1/3$ for every $x$, so
$N/9 \le 4\sum_{t=1}^T q_t^2$, proving $\sum_t q_t^2 \ge N/36$, $Q^2 T \ge N/36$, and hence by
AM--GM applied to $Q/2, Q/2, T$,
\[
  Q + T = \frac{Q}{2} + \frac{Q}{2} + T \ge 3\left(\frac{Q^2 T}{4}\right)^{1/3} = \Omega(N^{1/3}).
\]
With up to $c$ classical reads, if pre-processing reads $x$ then $u_x = 1$; otherwise the
submitted lists coincide and coupling the histories with mismatch probability $\delta_x$ gives
$1/3 \le u_x + \delta_x$. Summing over $x$ and applying Cauchy--Schwarz yields
$N/3 \le c + \sum_x \delta_x \le c + 2Q\sqrt{N T}$.

\paragraph{Proof of (2).}
Given $1 \le q \le \lceil\sqrt N\rceil$, let $s$ be the largest power of two at most
$\min(q, \sqrt N)$, so $s \ge q/4$. We construct a single verified preparation circuit
$U_{\mathrm{prep}}$ over $\Gset{1}$ using $s$ controlled phase queries (following Grover~\cite{Grover96}
and Boyer--Brassard--H\o yer--Tapp~\cite{BoyerBHT98}): prepare a uniform address on $n$ qubits, a
fair branch qubit $b_{\mathrm{sel}}$, and a uniform iteration count $j \in \{0,\dots,s-1\}$. On
$b_{\mathrm{sel}} = 0$, leave the address untouched; on $b_{\mathrm{sel}} = 1$, execute $j$
Grover iterations (for $i = 1,\dots,s-1$, apply one controlled phase query and controlled
diffusion reflection whenever $b_{\mathrm{sel}} = 1$ and $j \ge i$). Finally, verify the resulting
address into a clean flag bit by applying $H$, one controlled phase query, and $H$ (using
$s$ queries in total). All gates are implemented over $\Gset{1}$ with clean scratch as in
Theorem~\ref{thm:gate-compiler}.

Let $M = |f^{-1}(1)|$ and define $\theta \in [0,\pi/2]$ by $\sin^2\theta = M/N$. On $M = 0$, the
verification flag is $0$ with certainty. For $M \ge 1$:
\begin{itemize}
  \item If $\theta \ge \pi/4$ ($M \ge N/2$), the $b_{\mathrm{sel}} = 0$ branch alone succeeds with
  probability at least $1/4$.
  \item If $0 < \theta < \pi/4$, the $b_{\mathrm{sel}} = 1$ branch succeeds with probability
  \[
    A_s = \frac{1}{s}\sum_{j=0}^{s-1} \sin^2\bigl((2j+1)\theta\bigr)
        = \frac12 - \frac{\sin(4s\theta)}{4s\sin(2\theta)}.
  \]
  If $s\sin(2\theta) \ge 1$, then $A_s \ge 1/4$. Otherwise, $\sin(2\theta) \ge 4\theta/\pi$ gives
  $2s\theta < \pi/2$, so $\sin((2j+1)\theta) \ge \frac{2}{\pi}(2j+1)\theta$ for every
  $0 \le j \le s-1$, whence
  \[
    A_s \ge \frac{4\theta^2}{\pi^2}\cdot \frac{1}{s}\sum_{j=0}^{s-1}(2j+1)^2
        = \frac{4\theta^2}{\pi^2}\cdot\frac{4s^2-1}{3}
        \ge \frac{4s^2}{\pi^2 N},
  \]
  since $\theta \ge \sin\theta = \sqrt{M/N} \ge 1/\sqrt{N}$.
\end{itemize}
In every nonempty case, $U_{\mathrm{prep}}$ succeeds with probability at least
$\frac12 \min(1/4, 4s^2/(\pi^2 N)) \ge s^2/(8N) =: p_0 = \Omega(q^2/N)$. Applying
Lemma~\ref{lem:cdqp-amp} to $U_{\mathrm{prep}}$ with this rational lower bound $p_0 = s^2/(8N)$
yields $Q = O(q)$ queries and $T = O(1/p_0) = O(N/q^2)$ transitions.
\end{proof}

\subsection{Linked collisions and a single oracle separating all three models}\label{sec:oracle-hierarchy}

We now prove that both inclusions in $\PDQP \subseteq \CDQP \subseteq \DQPcom$ are strict relative
to a single Boolean oracle $O$, and that the $O(\log n)$ temporary-protection boundary of
Theorem~\ref{thm:coord-char} is sharp against $\PDQP^O$ on the very same oracle.

\begin{theorem}[Strict oracle hierarchy and sharpness of temporary protection]\label{thm:oracle-hierarchy}
There exists a single Boolean oracle $O$ such that
\[
  \PDQP^O \subsetneq \CDQP^O \subsetneq \DQPcom^O.
\]
Moreover, on the same oracle $O$, for every polynomially bounded, polynomial-time computable
integer budget $b(n) \ge 0$ (on unary input $1^n$) with $b(n)/\log_2(n+2)$ unbounded, there is a
unary language $L_b \in \CDQP^O \setminus \PDQP^O$ decided by a three-circuit coordinate
circuit-Dieks history in which only the middle circuit has temporarily protected wires, numbering
at most $b(n)$ (and the last two circuits have identity unitaries).
\end{theorem}

The separation between $\CDQP$ and $\PDQP$ rests on the \emph{linked-collision} problem: given
three disjoint copies $X,Y,Z$ of $[N]$ ($N = 2^m$) and two independent uniform random functions
$F\colon X\cup Y \to [N]$ and $G\colon Y\cup Z \to [N]$, a \emph{linked triple} $(x,y,z)\in X\times Y\times Z$
satisfies
\[
  R(x,y,z) \iff F(x) = F(y) \;\text{ and }\; G(y) = G(z).
\]
A coordinate circuit-Dieks history finds a linked triple in three circuits by preparing a uniform
superposition over typed indices $(t, x) \in \{X, Y, Z, \text{dummy}\} \times [N]$ together with
padded $F$- and $G$-keys, protecting the $F$-key across circuit $2$ to step from $x\in X$ to
$y\in Y$, and then releasing the $F$-key while protecting the $G$-key across circuit $3$ to step
from $y\in Y$ to $z\in Z$. In contrast, we prove that $\PDQP$ cannot detect linked triples even
when its resources scale as a polynomial $M$ independent of $m = \log_2 N$ (which allows
$M = \poly(n) = N^{o(1)}$ along any subsequence where $b(n)/\log n \to \infty$).

\begin{lemma}[Clock-sensitive linked-collision lower bound for $\PDQP$]\label{lem:linked-collisions}
Let $N = 2^m \ge 2$, and let $F\colon X\cup Y\to[N]$ and $G\colon Y\cup Z\to[N]$ be independent
uniform random maps on disjoint copies $X,Y,Z$ of $[N]$. Let $H\colon X\times Y\times Z \to \{0,1\}$
be either the identically zero table ($H \equiv 0$) or the linked-triple indicator $H = \1_R$.
Consider any $\PDQP$ experiment with bit access to $(F,G,H)$ (and arbitrary fixed auxiliary oracle
data independent of $F,G$) making at most $q$ quantum queries, $P$ non-collapsing samples, and $c$
classical oracle reads before and after the history. Setting $M = q + P + c + 2$, let
$\Delta(F,G) = \bigl|\Pr[\text{accept}\mid F,G,H=\1_R] - \Pr[\text{accept}\mid F,G,H\equiv 0]\bigr|$
be the instance-dependent acceptance gap, and $\Delta = \E_{F,G}[\Delta(F,G)]$ its expectation.
Then
\[
  \Delta = O\!\left(\frac{M^{18}}{\sqrt N}\right),
\]
with an absolute implied constant independent of $m$, qubit width, and the auxiliary oracle.
\end{lemma}

\begin{proof}
Write $r = P + 2$, $h = q + c + 1$, and $g = c + 4$, so $r, h \le M$ and $g \le 2M$. All ordinary
measurement outcomes (including preliminary classical reads, folded into the initial ordinary
computation) are kept in orthogonal records; pad to $P$ draw slots and one final time $f$, using
at most $h$ table queries along any ordinary prefix. Steps~1--3 analyze the execution with the
identically zero table $H \equiv 0$; Step~4 transfers the bound to $H = \1_R$. Write $v_i$ for the
direct sum of unnormalized pure branch vectors $v_i(u)$ over ordinary records $u$ through slot $i$
under $H\equiv 0$, and set $B_i(u) = \|v_i(u)\|_2^2$. For every row $a \in X\cup Y\cup Z$ (storing
both $F(y)$ and $G(y)$ for $y\in Y$), introduce an independent spare row and write $\Delta_a$ for
replacing row $a$ by its spare minus the identity, with $\Delta^A = \prod_{a\in A}\Delta_a$ for
tuples of distinct rows. Write superscripts $v^{(A)}$ for replacing the rows in $A$ inside the
vector alone (keeping $R$ unchanged). Throughout, fractions with zero numerator and zero
denominator are understood as $0$.

\paragraph{Step 1: Range-polynomial collision bound and multi-row differences.}
First, we work in the stronger \emph{whole-row XOR oracle} model (where a single query returns an
entire row of $F$ or $G$ in one call; any bit query to $F$ or $G$ can be simulated using two
whole-row queries with clean uncomputation, at most doubling the query count while adding no
dependence on $m$). Any ordinary quantum algorithm making $a$ whole-row table queries outputs a
colliding pair in $F$ or $G$ with probability $O((a+1)^4/N)$. Indeed, adapting Zhandry's
range-polynomial technique~\cite{Zhandry15}, fix the other map and generate the tested map by
independent uniform draws from $[s]$ followed by a uniform injection into $[N]$ ($1\le s\le N$).
Because every entry of a whole-row query unitary is affine in row-value indicators, expanding
squared amplitudes in row-value indicators and appending the two collision constraints expresses
the collision probability as a polynomial $p(1/s)$ of degree at most $d = 2a + 2$ with $p(0) = 0$
(each consistent monomial fixing $A$ distinct rows to $B$ distinct values has expectation
$(s)_B / (s^A (N)_B)$ with $A > B$). For $k = \lceil 8d^2\rceil$: if $N \le k^2$, then
$1 \le k^2/N = O((a+1)^4/N)$ trivially; if $N > k^2$, the reciprocal grid
$\{0, 1/N, \dots, 1/k\}$ has mesh at most $1/k^2$ and values in $[0,1]$, so Markov's polynomial
inequality on $[0, 1/k]$ gives $\|p'\|_\infty \le 2 k d^2 \|p\|_\infty$, hence
$\|p\|_\infty \le 1 + (2d^2/k)\|p\|_\infty \le 2$ and $p(1/N) \le 4 k d^2 / N = O((a+1)^4/N)$.

We next establish multi-row difference bounds on $v_i$ for $\ell \in \{1,2,3\}$:
\begin{equation}\label{eq:l-row}
  \sum_{|A|=\ell} \|\Delta^A v_i\|_2^2 = O(h^{2\ell}) \quad\text{pointwise},
  \qquad
  \E\sum_{\substack{|A|=\ell \\ A\text{ has a collision}}} \|\Delta^A v_i\|_2^2 = O(h^{2\ell+4}/N),
\end{equation}
where the sums run over ordered $\ell$-tuples $A = (a_1,\dots,a_\ell)$ of distinct rows and the
collision is tested in the original maps $(F,G)$. To prove~\eqref{eq:l-row}, represent all
ordinary steps up to slot $i$ as isometries retaining measurement records. Each query gate is block
diagonal in its row address, so replacing the rows in $A$ replaces each query $Q$ by
$Q + \sum_{a\in A} \delta Q_a$, where $\delta Q_a$ acts only on row $a$. Expanding the circuit
product and applying inclusion--exclusion over subsets of $A$ cancels every word missing some row
of $A$. Grouping the surviving words by the ordered schedule $\sigma$ specifying the first query
time at which each row of $A$ changes and the order in which those $\ell$ rows first appear gives
at most $\ell! h^\ell$ schedules $\sigma$. Between two consecutive first-occurrence times in
$\sigma$, all rows already inserted use their spare values and all remaining rows use their
original values. For each fixed schedule $\sigma$, we construct an ordinary quantum instrument
producing unnormalized orthogonal outcome vectors $B_{\sigma,A}$ (indexed by ordered $\ell$-tuples
$A$ of distinct rows) such that $\Delta^A v_i = 2^\ell \sum_\sigma B_{\sigma,A}$: run the circuit
with the spare rows as fixed auxiliary data; at the $r$-th insertion query time of $\sigma$,
projectively measure only the row address (leaving bit position and control coherent), record that
row as $a_r$ (aborting on a repeat), and apply $\frac12(\text{spare query} - \text{original query})$
on row $a_r$ using a fair control ancilla and post-selecting on a Hadamard difference outcome; at
all later queries, substitute the spare row whenever the address matches any previously recorded
$a_1,\dots,a_r$. Because this is a valid quantum instrument, $\sum_{|A|=\ell} \|B_{\sigma,A}\|_2^2 \le 1$
pointwise for every $\sigma$. Appending $\ell \le 3$ whole-row reads of the recorded rows to check for a collision in $(F,G)$
uses $O(h)$ whole-row queries in total (independent of $m$), so the whole-row range-polynomial
collision bound gives $\E\sum_{|A|=\ell,\,\text{colliding}} \|B_{\sigma,A}\|_2^2 = O(h^4/N)$ for
every $\sigma$.
Applying Cauchy--Schwarz over the at most $\ell! h^\ell$ schedules $\sigma$ gives
$\|\Delta^A v_i\|_2^2 \le 4^\ell \ell! h^\ell \sum_\sigma \|B_{\sigma,A}\|_2^2$, proving~\eqref{eq:l-row}.

From~\eqref{eq:l-row} we deduce three linked-triple bounds (writing $\sum_R$ for summation over
triples $(x,y,z)$ with $R(x,y,z)$) without any fiber-multiplicity factor in $m$:
\begin{equation}\label{eq:triple-diffs}
  \begin{aligned}
    \E\sum_R \|\Delta_x\Delta_z v\|_2^2 &= O(h^{10}/N), \\
    \E\sum_R \|\Delta_y\Delta_x v\|_2^2 &= O(h^{10}/N) \quad\text{(and symmetrically for $z$)}, \\
    \E\sum_R \Bigl(\|\Delta_y v\|_2^2 + \sum_{a\in X\cup Z}\|\Delta_y\Delta_a v\|_2^2\Bigr) &= O(h^{10}).
  \end{aligned}
\end{equation}
For the first line, replace $y$ by its spare (paying $O(h^{10}/N)$ via the colliding $3$-row
bound); on the replaced vector, original $y$ is independent of the vector, so $R(x,y,z)$ has
probability $N^{-2}$ and summing freely over $x,y,z$ costs $O(h^4/N)$. For the second line,
replace $z$ by its spare (paying $O(h^{10}/N)$); then $G(z)$ is independent (factor $1/N$
canceling the sum over $z$) and the remaining $F$-colliding pair $(x,y)$ costs $O(h^8/N)$. For the
third line, terms with $a\in\{x,z\}$ are already bounded by the second line; for $V = \Delta_y v$
or $V = \Delta_y\Delta_a v$ with $a\notin\{x,z\}$, write
\[
  V = V^{(xz)} - \Delta_x V - (\Delta_z V)^{(x)}
\]
and apply the squared triangle inequality: $V^{(xz)}$ is independent of both endpoints (so $R$
gives $N^{-2}$, canceling both endpoint sums and costing $O(h^4)$); for $\Delta_x V$, keep only
the $F$-collision and sum freely over $z$ (factor $N$ canceling $1/N$ from the colliding $2$- or
$3$-row bound); for $(\Delta_z V)^{(x)}$, keep only the $G$-collision and sum over $x$ (each fixed
$x$ leaves an identically distributed table on the other rows, giving $N\cdot O(h^{10}/N)$).

\paragraph{Step 2: Common prefixes and normalized transcript vector.}
For each prefix $u$ at slot $i$ and $j \ge i$, define
\[
  A_{ij}^a(u) = \sum_{w \succeq u} \|\Delta_a v_j(w)\|_2^2, \qquad
  C_{ij}^a(u) = \min\bigl(B_i(u), A_{ij}^a(u)\bigr), \qquad
  D_i(u) = B_i(u) + \sum_{a\in X\cup Z}\sum_{j\ge i} A_{ij}^a(u).
\]
Set $L = \sqrt N$ and call $u$ \emph{regular} if $D_i(u) \le L B_i(u)/4$. Since
$\sum_u D_i(u) = O(r h^2)$ by~\eqref{eq:l-row}, the probability of encountering any irregular
prefix is $O(r^2 h^2/L)$. We claim that for all $j,k \ge i$,
\begin{equation}\label{eq:prefix-prod}
  \E\sum_R \sum_{u\text{ regular}} \frac{C_{ij}^x(u) C_{ik}^z(u)}{B_i(u)}
  = O\!\left(\frac{r h^{10}}{L}\right),
\end{equation}
where terms with $B_i(u) = 0$ are $0$. Denote replacement of $y$ in all vectors by primes. Where
$D'_i > L B_i$, bound the summand by $B_i \le 4(\sqrt{D'_i} - \sqrt{D_i})^2 / L$ (valid since
$\sqrt{D_i} \le \frac12\sqrt{L B_i} < \frac12\sqrt{D'_i}$); viewing $\sqrt{D_i}$ as the norm of
the concatenated vector $\bigl(v_i(u), (\Delta_a v_j(w))_{a\in X\cup Z,\,j\ge i,\,w\succeq u}\bigr)$,
the reverse triangle inequality and the third line of~\eqref{eq:triple-diffs} bound this sum by
$O(r h^{10}/L)$. Where $D'_i \le L B_i$, use
$C_{ij}^x \le \min(B_i, 2(A_{ij}^x)') + 2\sum_{w\succeq u}\|\Delta_y\Delta_x v_j(w)\|_2^2$ (and
symmetrically for $z$). Replacing the two capped factors successively pays $O(h^{10}/N)$ via the
second line of~\eqref{eq:triple-diffs} (as each cap is at most $B_i$), leaving at most
$4L (A_{ij}^x)'(A_{ik}^z)' / D'_i$ (which vanishes whenever $D'_i = 0$ since then both primed
numerators vanish). Now drop all restrictions except $R$: original $y$ is independent of the primed
data (probability $N^{-2}$), summing the numerator over $x,z$ gives at most $(D'_i)^2$, and
summing $D'_i$ over $u$ and $y$ gives $O(N r h^2)$, yielding $O(r h^2 L / N) = O(r h^2 / L)$ and
proving~\eqref{eq:prefix-prod}.

Represent the full $\PDQP$ transcript (with $H\equiv 0$) by the direct-sum vector over full
ordinary records $H_0$:
\[
  W(H_0) = \left(\bigotimes_{i < f} \frac{v_i(H_{0,\le i})}{\sqrt{B_i(H_{0,\le i})}}\right) \otimes v_f(H_0)
\]
(choosing any fixed unit vector on zero-norm prefixes). Measuring the tensor factors in the
computational basis realizes independent samples given $H_0$. Telescoping a one-row replacement
(changing the final factor last; each normalized factor changes by at most
$2\|\Delta_y v_i(u)\|_2/\sqrt{B_i(u)}$ even if the changed vector vanishes, and descendant masses
$\sum_{H_0\succeq u} B_f(H_0) = B_i(u)$ cancel the denominator) gives pointwise
\begin{equation}\label{eq:W-one-row}
  \sum_y \|\Delta_y W\|_2^2 = O(r^2 h^2).
\end{equation}

\paragraph{Step 3: Linked-triple search bound and adaptive classical decoding.}
Suppose the classical post-processor (using up to $c$ reads) outputs a triple, and let
$S = \E_{F,G}\bigl[\sum_R \|\Pi W\|_2^2\bigr]$ be the expected probability over $(F,G)$ that it
outputs a valid linked triple. For each triple $(x,y,z)$, let $\Pi$ project
onto transcripts on which the decoder (with original tables) outputs $(x,y,z)$. Discard irregular
records once by disjointness of the projections $\Pi$ (cost $O(r^2 h^2/L)$). On regular records
with $B_f(H_0) > 0$, put
$d_i^a = \|\Delta_a v_i(u)\|_2/\sqrt{B_i(u)}$ and $e_i = \|\Delta_x\Delta_z v_i(u)\|_2/\sqrt{B_i(u)}$
along the prefixes $u = H_{0,\le i}$ (including $i = f$).
\begin{itemize}
  \item \emph{Small-ratio records} (every $d_i^x, d_i^z \le 1/4$): Consider any normalized factor
  $i < f$. Divide the four underlying vectors ($v_i, v_i^{(x)}, v_i^{(z)}, v_i^{(xz)}$) by the
  same positive scalar $\sqrt{B_i}$, writing them as $v, v+a, v+b, v+a+b+c$ with $\|v\|_2 = 1$,
  $\|a\|_2 = d_i^x \le 1/4$, $\|b\|_2 = d_i^z \le 1/4$, and $\|c\|_2 = e_i$. First omit $c$: on
  the affine parallelogram $w(s,t) = v + sa + tb$ ($0\le s,t\le 1$), every vector has norm at
  least $1 - 1/4 - 1/4 = 1/2$. Differentiating the normalization map $\phi(w) = w\langle w,w\rangle^{-1/2}$
  over real coordinates gives
  \[
    D^2\phi(w)[a,b]
    = -\frac{\langle w,b\rangle a + \langle w,a\rangle b + \langle a,b\rangle w}{\|w\|_2^3}
      + \frac{3\langle w,a\rangle\langle w,b\rangle w}{\|w\|_2^5},
  \]
  whose norm is at most $6\|a\|_2\|b\|_2 / \|w\|_2^2 \le 24 d_i^x d_i^z$; integrating over
  $[0,1]^2$ bounds the mixed difference of $\phi$ on the parallelogram by $24 d_i^x d_i^z$.
  Restoring the fourth corner $v+a+b+c$ changes $\phi(v+a+b)$ to $\phi(v+a+b+c)$ by at most
  $2\|c\|_2 / \|v+a+b\|_2 \le 4 e_i$ (valid even if $v+a+b+c = 0$, since $\|\phi(w) - u\|_2 \le 2 \le 4\|c\|_2$
  when $\|c\|_2 \ge \|v+a+b\|_2 \ge 1/2$). Hence the mixed difference of each normalized factor has
  norm at most $24 d_i^x d_i^z + 4 e_i$, and its single differences have norm at most $2 d_i^x$ and
  $2 d_i^z$. For the final unnormalized factor $i = f$, dividing by $\sqrt{B_f}$ gives base norm
  $1$, single differences $d_f^x, d_f^z \le 1/4$, and mixed difference $e_f$.

  Now set $E = \max_{i,j}\bigl(e_i, d_i^x d_j^z\bigr)$. If $E > 1$, then the four corners of
  $\Delta_x\Delta_z W(H_0)$ have norms at most $\sqrt{B_f}(1 + (3/2 + e_f))$ each (since every
  normalized factor has norm $1$), so $\|\Delta_x\Delta_z W(H_0)\|_2 \le O(1)\sqrt{B_f}\,E$. If
  $E \le 1$, telescope $\Delta_x W(H_0)$ over the $r-1$ factors and then telescope $\Delta_z$ of
  each term, producing at most $r^2$ terms, each containing either one mixed factor difference or
  two single factor differences (possibly shifted by $x$ or $z$, bounded by the base single
  difference plus the mixed difference); all undifferenced factors have norm $1$ except the single
  final factor of scaled norm at most $3/2 + e_f \le 5/2$. Thus in both cases
  $\|\Delta_x\Delta_z W(H_0)\|_2 \le O(r^2)\sqrt{B_f(H_0)}\,E$. Squaring, bounding $E^2$ by the
  sum $\sum_i e_i^2 + \sum_{i,j} (d_i^x d_j^z)^2$, weighting by $B_f(H_0)$, and summing over
  descendants cancels denominators on $e_i^2$ (cost $O(h^{10}/N)$ by~\eqref{eq:triple-diffs}) and
  gives at most $C_{ii}^x C_{ij}^z / B_i$ for $i \le j$ (and symmetrically $C_{jj}^z C_{ji}^x / B_j$
  for $j < i$). Applying~\eqref{eq:prefix-prod} bounds $\E\sum_R \|\Pi\Delta_x\Delta_z W\|_2^2$ on
  small-ratio records by $O(r^7 h^{10}/L)$. Writing
  $W = \Delta_x\Delta_z W + W^{(x)} + W^{(z)} - W^{(xz)}$ transfers the projected mass to the
  three endpoint-replaced terms.
  \item \emph{Stopped records} (some ratio exceeds $1/4$): Stop at the first slot $i$ where
  $d_i^x > 1/4$ or $d_i^z > 1/4$ (breaking ties deterministically, say in favor of $x$). On the
  subtree of a prefix $u_i$ stopped for $x$, use $W = W^{(z)} - \Delta_z W$: the projected actual
  mass on included records in this subtree is at most twice the replaced projected mass plus twice
  $\min\bigl(B_i(u_i), \|\Delta_z W|_{u_i}\|_2^2\bigr)$. Telescoping as in~\eqref{eq:W-one-row}
  (earlier factors are common across descendants, and later factors sum over descendants to at
  most $4 A_{ij}^z(u_i)$ before capping) bounds this minimum by
  $O(r)\bigl(B_i(u_i)\sum_{j<i}(d_j^z)^2 + \sum_{j\ge i} C_{ij}^z(u_i)\bigr)$.
  Since stopping gives $d_i^x > 1/4$, we have $B_i(u_i) \le 16 A_{ii}^x(u_i)$ and hence
  $B_i(u_i) \le 16 C_{ii}^x(u_i)$. For $j \ge i$, multiplying $C_{ij}^z(u_i)$ by
  $16 C_{ii}^x(u_i)/B_i(u_i)$ allows direct application of~\eqref{eq:prefix-prod}. For $j < i$,
  fix the ancestor prefix $u_j$ at slot $j$; summing $B_i(u_i)$ over all stopped descendants
  $u_i \succeq u_j$ at slot $i$ gives
  \[
    \sum_{\substack{u_i \succeq u_j \\ u_i\text{ stopped for }x}} B_i(u_i)
    \le 16 \sum_{u_i \succeq u_j} \|\Delta_x v_i(u_i)\|_2^2
    = 16 A_{ji}^x(u_j),
  \]
  and also $\le B_j(u_j)$ by conservation of mass, hence at most $16 C_{ji}^x(u_j)$. Multiplying by
  $(d_j^z)^2 = C_{jj}^z(u_j)/B_j(u_j)$ (since $d_j^z \le 1/4 < 1$ prior to stopping) and applying
  \eqref{eq:prefix-prod} at slot $j$ bounds the earlier terms by $O(r^4 h^{10}/L)$. Stopping for
  $z$ is symmetric, and stopped subtrees are disjoint for each triple.
\end{itemize}
Combining both cases yields
\begin{equation}\label{eq:S-to-replaced}
  S \le O\!\left(\frac{r^7 h^{10}}{\sqrt N}\right)
      + O(1)\,\E\sum_R \sum_{A\in\{x,z,xz\}} \|\Pi W^{(A)}\|_2^2.
\end{equation}

We now bound each endpoint-replaced sum on the right-hand side of~\eqref{eq:S-to-replaced} by
$O(g^3 r^2 h^2 / N)$. Fix the replacement type (one of $\{x\}$, $\{z\}$, or $\{x,z\}$). By
exchangeability of base and spare rows at the designated endpoint(s) $A$, we may equivalently
generate the transcript vector $W$ on the base tables $(F,G)$ and run the classical decoder (and
test $R$) using independent fresh row values $(F_{\mathrm{fr}}, G_{\mathrm{fr}})$ at the
designated endpoint(s) $A$ and base values elsewhere. Provide whole rows to the decoder at each
probe (ignoring unused fields; probes to $H\equiv 0$ return $0$ without reading any map row) and
append reads of all three output rows, so the decoder makes at most $g = c + 4$ row visits and
necessarily visits every row in $A \cup \{y\}$ on any counted run.

Condition on the transcript coordinate $\tau$ and on $(F,G)$ and $(F_{\mathrm{fr}}, G_{\mathrm{fr}})$.
For any candidate triple $(x,y,z)$ on which the decoder outputs $(x,y,z)$ and visits $A \cup \{y\}$,
let $\pi$ record the order of first visits to the designated endpoint(s) in $A$ together with their
first-visit time slots (and, if $y$ is first visited before the last designated endpoint $a\in A$,
also the first-visit slot of $y$). There are $O(g^3)$ possible patterns $\pi$. For a
fixed transcript $\tau$, base tables $(F,G)$, fresh tables $(F_{\mathrm{fr}}, G_{\mathrm{fr}})$,
and pattern $\pi$, simulating the deterministic decoder forward---answering each new row from the
base table unless the current step is a guessed first-visit slot of a designated endpoint, in which
case we record that row identity and answer it (and all future visits to it) from the fresh
table---uniquely identifies the visited designated endpoint(s) without knowing them in advance
(and any undesignated endpoint is determined uniquely by the decoder's output). Let $a\in A$ be
the last-visited designated endpoint and $J\in\{F,G\}$ the map linking $a$ to $y$. We split into
two exhaustive cases according to $\pi$:
\begin{itemize}
  \item \emph{Case 1: $y$ is first visited before $a$.} Simulating through the moment just before
  answering the query at $a$'s first-visit slot determines both $y$ (together with $J(y)$) and the
  identity of $a$, using only base values and fresh values of earlier endpoints. The fresh value
  $J_{\mathrm{fr}}(a)$ is therefore independent and uniform in $[N]$ conditional on everything up
  to that step, so the required collision $J_{\mathrm{fr}}(a) = J(y)$ holds with probability $1/N$
  per pattern $\pi$. Summing over $O(g^3)$ patterns contributes $O(g^3 / N)$.
  \item \emph{Case 2: $a$ is first visited before $y$.} Fix a center $y\in Y$ and relax the
  counted event $\mathcal E_{\pi,y}$ to: the simulated first-visit pattern of $A$ matches $\pi$
  before the first visit to $y$, the decoder subsequently visits $y$, and $J_{\mathrm{fr}}(a) = J(y)$
  (dropping all later output requirements). Write $\Pi_{\pi,y}$ for the transcript projection onto
  $\mathcal E_{\pi,y}$ (using the original decoder tables) and compare $W$ with $W^{(y)}$
  (replacing $y$ by an independent spare in transcript preparation alone):
  \[
    \E\sum_{y\in Y} \|\Pi_{\pi,y} W\|_2^2
    \le 2\,\E\sum_{y\in Y} \|\Pi_{\pi,y} \Delta_y W\|_2^2
      + 2\,\E\sum_{y\in Y} \|\Pi_{\pi,y} W^{(y)}\|_2^2.
  \]
  For the first sum, fix the transcript coordinate $\tau$ and center $y$, and drop the requirement
  of later visiting $y$. The squared weight $|\Delta_y W(\tau)|^2$ uses no fresh endpoint data,
  and up to the first visit to $a$ the fresh value $J_{\mathrm{fr}}(a)$ is unused, so
  $J_{\mathrm{fr}}(a) = J(y)$ holds with conditional probability $1/N$ for each of the $O(g^2)$
  endpoint-slot patterns $\pi$. Summing over $\tau$ and $y$ via~\eqref{eq:W-one-row} bounds the
  first sum by $O(g^2 r^2 h^2 / N)$. For the second sum, because $W^{(y)}$ does not depend on the
  original row $y$, the value $J(y)$ is completely independent and uniform in $[N]$ until the
  decoder's first visit to $y$; hence $J_{\mathrm{fr}}(a) = J(y)$ holds with conditional
  probability $1/N$ times the probability of the visit-only event $\mathcal V_{\pi,y}$ (which stops
  just before answering the first query to $y$). Once $J_{\mathrm{fr}}(a) = J(y)$ is removed,
  $\mathcal V_{\pi,y}$ never reads the original value of $y$, so we may replace $y$ by its spare in
  the decoder as well: for each fixed $y$, the joint distribution of preparation and decoding up to
  the first visit to $y$ is identical to using one common base table $(F,G)$ for both (with fresh
  values at $A$). By linearity of expectation, summing $\Pr[\mathcal V_{\pi,y}]$ over all $y\in Y$
  equals the expected number of centers $y$ first visited after $\pi$ under a single common base
  table, which is bounded by the $O(g^3)$ choices of endpoint slots and the first-visit slot of $y$.
  Thus the second sum is $O(g^3 / N)$.
\end{itemize}
Substituting both bounds into~\eqref{eq:S-to-replaced} proves
\[
  S = O\!\left(\frac{r^7 h^{10}}{\sqrt N} + \frac{g^3 r^2 h^2}{N}\right).
\]

\paragraph{Step 4: From search to decision.}
Compare $H\equiv 0$ with $H = \1_R$. On the $H\equiv 0$ run, measuring any quantum query address
pointing into $H$ gives a candidate $F$-collision, so its expected enabled mass on $R$ is
$O(h^4/N)$ by Step~1. Telescoping at most $h$ queries and normalizing as in~\eqref{eq:W-one-row}
bounds the expected squared transcript difference between $H\equiv 0$ and $H = \1_R$ by
$O(r^2 h^6/N)$, hence expected total variation distance $O(r h^3/\sqrt N)$. On a shared
transcript, the two classical post-processors agree unless the $H\equiv 0$ post-processor probes a
valid linked triple in $H$; applying the search bound $S$ separately to each of the at most $c$
probe slots adds at most $c\cdot S$. Thus $\Delta = O(r h^3/\sqrt N + c S) = O(M^{18}/\sqrt N)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:oracle-hierarchy}]
Index set-theoretically the countable collection of all polynomially bounded, unary polynomial-time
computable integer budgets $b_1, b_2, \dots$ with $b_i(n)/\log_2(n+2)$ unbounded (no effective
test of unboundedness is required for an existential oracle). Set $C = 10000$. On prefix $1^n 0$
($n \ge 1$), reserve disjoint address blocks in $O$:
\begin{itemize}
  \item \emph{Search block} (tag $0$ followed by $n$ address bits): encodes a Boolean database of
  size $2^n$ promised to have zero or one mark.
  \item \emph{Linked-collision blocks} (tag $1$, followed by $1^i 0$ for budget $b_i$, with
  $m = \lfloor b_i(n)/C\rfloor - 1$): when $m \ge 1$, two type bits select a presence bit
  (\texttt{00}), maps $F$ (\texttt{01}) and $G$ (\texttt{10}) on $X\cup Y$ and $Y\cup Z$
  ($N = 2^m$), and table $H$ (\texttt{11}) on $X\times Y\times Z$.
\end{itemize}
Every valid address has length strictly greater than $n$ (and polynomial in $n$ for fixed $i$).

\paragraph{Three-circuit coordinate algorithm for each budget $b_i$.}
Given $1^n$, compute $m = \lfloor b_i(n)/C\rfloor - 1$; if $m < 1$ or the presence bit
(\texttt{00}) is $0$ (or if the input is not of the form $1^n$), reject immediately (using three
trivial identity circuits with empty protected sets). Otherwise, run $C$ parallel copies on
disjoint registers:
\begin{enumerate}
  \item \emph{Circuit $1$ ($S_1 = \emptyset$):} Prepare a uniform type in $\{X, Y, Z, \text{dummy}\}$
  and a uniform $m$-bit index, and reversibly compute two $(m+1)$-bit keys: key $1$ stores
  $(0, F(\cdot))$ on $X\cup Y$ and $(1, 0^m)$ otherwise; key $2$ stores $(0, G(\cdot))$ on
  $Y\cup Z$ and $(1, 0^m)$ otherwise (using controlled phase queries conjugated by Hadamards, with
  clean uncomputation and $H,H$ padding on all unprotected wires).
  \item \emph{Circuit $2$ ($S_2 = \text{all } C \text{ first keys}$):} Identity unitary on the data
  (with $H,H$ padding on all wires outside $S_2$).
  \item \emph{Circuit $3$ ($S_3 = \text{all } C \text{ second keys}$):} Identity unitary on the
  data (with $H,H$ padding on all wires outside $S_3$).
\end{enumerate}
The temporary protection sets are $R_1 = \emptyset$, $R_2 = S_2$ (size $C(m+1) \le b_i(n)$), and
$R_3 = \emptyset$. Call a center $y\in Y$ \emph{good} if its $F$-fiber is $\{x,y\}$ for some
$x\in X$ and its $G$-fiber is $\{y,z\}$ for some $z\in Z$. For uniform $F,G$ ($N \ge 2$), the
expected fraction of good centers is $(1-1/N)^{4N-4} \ge e^{-4} > 1/200$, so a fraction at least
$1/200$ occurs with constant probability at least $e^{-4} - 1/200 > 0$. On such a good instance
with $H = \1_R$, for each good center $y$, a single copy hits $x\in X$ at step $1$ with
probability $1/(4N)$, steps to $y$ at step $2$ with probability $1/2$, and steps to $z$ at step $3$
with probability $1/2$; these disjoint events over the at least $N/200$ good centers sum to
probability at least $\frac{1}{200}\cdot\frac{1}{4}\cdot\frac{1}{2}\cdot\frac{1}{2} = 1/3200$.
Checking $H(x,y,z)$ classically on correctly typed triples accepts with probability at least
$1 - (1 - 1/3200)^{10000} > 1 - e^{-3.125} > 2/3$ when $H = \1_R$, and $0$ when $H \equiv 0$. By
Theorem~\ref{thm:coord-char}(1), every such unary language $L_{b_i}$ belongs to $\CDQP^O$.

\paragraph{Simultaneous diagonalization.}
Enumerate all requirements---every pair $(i, A_{\PDQP})$ with a clocked deterministic $\PDQP$
controller $A_{\PDQP}$ and every clocked deterministic $\CDQP$ controller $A_{\CDQP}$---so that
each requirement appears infinitely often, maintaining a cutoff $K$ up to which all oracle bits
are frozen. At each stage, pick a fresh $n > K$:
\begin{itemize}
  \item \emph{Linked-collision stage for $(i, A_{\PDQP})$:} Choose $n > K$ along a subsequence
  where $b_i(n)/\log_2(n+2) \to \infty$, so $m = \lfloor b_i(n)/C\rfloor - 1 = \omega(\log n)$ and
  the controller's resource clock $M = \poly(n)$ satisfies $M^{18}/\sqrt{2^m} = o(1)$. Reserve the
  block for $(n,i)$, let $K'$ be the maximum of $K$, the controller's worst-case query length, and
  the maximum address length of the block for $(n,i)$, fix all other still-free bits of length at
  most $K'$ to $0$, and set the presence bit to $1$. By Lemma~\ref{lem:linked-collisions} and Markov's inequality applied to the instance-dependent gap
$\Delta(F,G)$, for large $n$ there exist good maps $(F,G)$ on which $\Delta(F,G) < 1/3$; set $H$
to the case ($0$ or $\1_R$) where $A_{\PDQP}$ fails to decide with probability $2/3$, freeze the
block, and update $K \gets K'$.
  \item \emph{Search stage for $A_{\CDQP}$:} Choose $n > K$ large enough that the controller's
  clock satisfies $c + 2Q\sqrt{2^n T} < 2^n/3$. Reserve the search block at $n$, let $K'$ be the
  maximum of $K$, the controller's worst-case query length, and the search block length $2n+2$,
  and fix all other still-free bits of length at most $K'$ to $0$. By
  Theorem~\ref{thm:cdqp-search}(1), there is a zero-or-one marked database in the search block on
  which $A_{\CDQP}$ fails under the circuit Dieks theory; install and freeze it, and update
  $K \gets K'$.
\end{itemize}
Fill all remaining oracle bits with $0$. Define $L_{\mathrm{search}}^O$ as the unary language of
lengths $n$ whose search block is nonempty, and $L_{b_i}^O$ as the unary language of lengths $n$
with a present $H = \1_R$ block at index $i$. Since $L_{\mathrm{search}}^O \in \NP^O$ (indeed,
one singleton-recovery query from Theorem~\ref{thm:one-two-query}(1) followed by one classical
verification read in the search block already decides it exactly), Theorem~\ref{thm:np-in-dqp}
gives $L_{\mathrm{search}}^O \in \DQPcom^O$, while diagonalization ensures
$L_{\mathrm{search}}^O \notin \CDQP^O$. Likewise, every $L_{b_i}^O \in \CDQP^O \setminus \PDQP^O$
(in particular $b(n) = n$ witnesses $\PDQP^O \subsetneq \CDQP^O$). Together with
Theorem~\ref{thm:pdqp-in-cdqp}, this proves $\PDQP^O \subsetneq \CDQP^O \subsetneq \DQPcom^O$
and the sharpness of temporary protection on the single oracle $O$.
\end{proof}

%% file: sections/robust_theories.tex
\section{Robust Hidden-Variable Theories, Prescriptions, and Transport}\label{sec:robust}

Sections~\ref{sec:counting}, \ref{sec:search-lower}, and~\ref{sec:random-oracle} all require
constructing hidden-variable theories in $\mathcal H$ that realize prescribed transitions on target
unitaries while satisfying polynomial robustness globally across every density matrix and unitary.
We develop this shared machinery once in this section. As a direct structural consequence, we also
prove that under the common-threshold convention $\DQPcom$, the robustness axiom is computationally
redundant (Proposition~\ref{prop:robust-redundant}).

\subsection{Component matching and residual nonexpansion}\label{sec:comp-match}

Let $u, v$ be nonnegative vectors of remaining incoming and outgoing probability masses inside a
part (or component), with totals $A = \sum_i u_i$ and $B = \sum_j v_j$. Define the \emph{component
match} $K(u,v)$ and \emph{residual pair} $(u', v')$ by
\begin{equation}\label{eq:comp-match}
  K(u,v) = \frac{v u^{\mathsf T}}{\max(A,B)}, \qquad
  u' = \left(1 - \frac{B}{A}\right)_+ u, \qquad
  v' = \left(1 - \frac{A}{B}\right)_+ v,
\end{equation}
taking $K(u,v) = 0$ and $(u',v') = (u,v)$ whenever $A = 0$ or $B = 0$. Note that $K(u,v)$ matches
mass $\min(A,B)$ internally, its column and row sums are $u - u'$ and $v - v'$, and at least one
of $u', v'$ vanishes.

\begin{lemma}[Lipschitz matching and nonexpansive residuals]\label{lem:component-match}
For any two nonnegative pairs $(u_1, v_1)$ and $(u_2, v_2)$ of the same dimensions,
\[
  \|K(u_1,v_1) - K(u_2,v_2)\|_1 \le 2\bigl(\|u_1 - u_2\|_1 + \|v_1 - v_2\|_1\bigr)
\]
and
\[
  \|u'_1 - u'_2\|_1 + \|v'_1 - v'_2\|_1 \le \|u_1 - u_2\|_1 + \|v_1 - v_2\|_1.
\]
\end{lemma}

\begin{proof}
Write $A_r = \|u_r\|_1$, $B_r = \|v_r\|_1$, and $M_r = \max(A_r, B_r)$ for $r \in \{1,2\}$. Assume
without loss of generality that $M_1 \ge M_2$. If $M_1 = 0$ both joints vanish; if $M_2 = 0$ then
$\|K(u_1,v_1)\|_1 = \min(A_1,B_1) \le A_1 + B_1$. When $M_1 \ge M_2 > 0$, add and subtract
$v_2 u_2^{\mathsf T} / M_1$:
\begin{align*}
  \|K(u_1,v_1) - K(u_2,v_2)\|_1
  &\le \frac{\|v_1 u_1^{\mathsf T} - v_2 u_2^{\mathsf T}\|_1}{M_1}
     + \|v_2 u_2^{\mathsf T}\|_1\left(\frac{1}{M_2} - \frac{1}{M_1}\right) \\
  &\le \frac{B_1 \|u_1 - u_2\|_1 + A_2 \|v_1 - v_2\|_1}{M_1}
     + \frac{A_2 B_2}{M_1 M_2}(M_1 - M_2).
\end{align*}
Since $B_1 \le M_1$, $A_2 \le M_2 \le M_1$, $A_2 B_2 \le M_2^2 \le M_1 M_2$, and
$M_1 - M_2 \le |A_1 - A_2| + |B_1 - B_2| \le \|u_1 - u_2\|_1 + \|v_1 - v_2\|_1$, the sum is at
most $2(\|u_1 - u_2\|_1 + \|v_1 - v_2\|_1)$.

For the residual map, pass to signed vectors $w_r = (u_r, -v_r)$, on which the map
$T(u, -v) = \bigl((1-B/A)_+ u,\, -(1-A/B)_+ v\bigr)$ preserves the coordinate sum
$\sum_i u'_i - \sum_j v'_j = A - B = \sum_i u_i - \sum_j v_i$ and is coordinatewise nondecreasing:
increasing a coordinate of $u$ (hence increasing $A$) increases $(1-B/A)_+ u$ and increases
$-(1-A/B)_+ v$, and decreasing a coordinate of $v$ (increasing $-v$) does the same. By the
Crandall--Tartar lemma~\cite{CrandallT80}, any coordinatewise nondecreasing map preserving the
signed sum is $\ell_1$-nonexpansive: writing $w_{\min} = w_1 \wedge w_2$ for the coordinatewise
minimum, $T(w_{\min}) \le T(w_1) \wedge T(w_2)$ gives
\[
  \|T(w_1) - T(w_2)\|_1
  = \sum\bigl(T(w_1) + T(w_2) - 2(T(w_1)\wedge T(w_2))\bigr)
  \le \sum\bigl(w_1 + w_2 - 2 w_{\min}\bigr)
  = \|w_1 - w_2\|_1. \qedhere
\]
\end{proof}

\subsection{Threshold repair and polynomial Lipschitz continuity}\label{sec:threshold-repair}

We work with two undirected threshold graphs of a $D\times D$ unitary $U$ at cutoff $t > 0$:
\begin{itemize}
  \item the \emph{ordinary} threshold graph $G_t^{\mathrm{ord}}(U)$ on vertex set $\{1,\dots,D\}$,
  joining $i$ and $j$ whenever $|U_{ji}| \ge t$ or $|U_{ij}| \ge t$;
  \item the \emph{bipartite} threshold graph $G_t^{\mathrm{bip}}(U)$ on $2D$ vertices (column
  copies and row copies of $\{1,\dots,D\}$), joining column $i$ to row $j$ whenever $|U_{ji}| \ge t$.
\end{itemize}
In either convention, let $G_+(U)$ be the full support graph (all nonzero entries). For any subset
$S \subseteq \{1,\dots,D\}$, write $E_S$ for the diagonal orthogonal projector onto the coordinates
in $S$. Every connected component of $G_+^{\mathrm{ord}}(U)$ is an invariant basis block of $U$
(and refines every ordinary block-diagonal partition), while every connected component $(I,J)$ of
$G_+^{\mathrm{bip}}(U)$ satisfies $U E_I = E_J U$ (and refines every generalized block-diagonal
partition).

Given a scale $\alpha \in (0,1]$ and a density matrix $\rho$ with Born marginals $p = \diag(\rho)$
and $q = \diag(U\rho U^*)$, \emph{threshold repair} draws $z \sim \mathrm{Unif}[1,2)$, sets
$t_k = z\alpha 2^{-k}$ for $k = 0,1,2,\dots$, and starting from an initial feasible partial joint
$J^{(0)}$ (with nonnegative residual marginals $p^{(0)} = p - (J^{(0)})^{\mathsf T}\1$ and
$q^{(0)} = q - J^{(0)}\1$) that is supported inside the connected components of $G_{t_0}(U)$,
successively applies the component match~\eqref{eq:comp-match} inside each connected component of
$G_{t_k}(U)$ for $k = 0,1,2,\dots$, summing the matched joints and averaging over $z$. The
\emph{default rule} uses $J^{(0)} = 0$ and $\alpha = 1$.

\begin{lemma}[Threshold repair]\label{lem:threshold-repair}
In either the ordinary or bipartite graph convention, suppose $J^{(0)}(\rho, U)$ is a feasible
partial joint supported inside the components of $G_{t_0}(U)$ (for every $z \in [1,2)$) on a
domain $\mathcal D$ of pairs $(\rho, U)$ in dimension $D \ge 2$. Then threshold repair produces a
nonnegative joint matrix $J(\rho, U)$ satisfying:
\begin{enumerate}
  \item \emph{Exact marginals and indifference:} $J^{\mathsf T}\1 = p$, $J\1 = q$, and $J$ is
  supported inside the components of $G_+(U)$.
  \item \emph{Lipschitz continuity:} For any two pairs $(\rho, U)$ and $(\rho', U')$ in $\mathcal D$
  with $\max(\|\rho - \rho'\|_{\max}, \|U - U'\|_{\max}) \le \delta$, writing
  $e = \|J^{(0)}(\rho,U) - J^{(0)}(\rho',U')\|_1$, we have
  \[
    \|J(\rho, U) - J(\rho', U')\|_1
    \le (4D + 1) e + \left(16 D^3 + \frac{2 D^2}{\alpha} + 16 D^4\right)\delta
  \]
  (with $4D+1$ replaced by $8D+1$ and $16D^3$ by $32D^3$ in the bipartite convention).
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), fix $z \in [1,2)$. At level $k$, all matches performed up to and including level $k$ are
internal to each component $C$ of $G_{t_k}(U)$. Writing $E_I$ and $E_J$ for the coordinate
projections onto the column and row sets of $C$ (with $I = J$ in the ordinary convention), only
one side of $C$ can retain positive residual mass after level $k$, and that total residual equals
\begin{equation}\label{eq:comp-residual}
  |p(I) - q(J)|
  = \bigl|\Tr\bigl(\rho(E_I - U^* E_J U)\bigr)\bigr|
  \le \|U E_I - E_J U\|_\op
  \le D t_k,
\end{equation}
because every nonzero entry of $U E_I - E_J U$ crosses the boundary of $C$ and therefore has
modulus strictly below $t_k$. Once $t_k$ falls below the smallest nonzero entry modulus of $U$,
$G_{t_k}(U) = G_+(U)$ and the commutator $U E_I - E_J U$ vanishes, so all residual mass vanishes
after finitely many levels. Averaging over $z$ preserves exact marginals and support in $G_+(U)$.

For (2), first bound the initial Born marginal perturbation: since $\|A\|_\op \le D\|A\|_{\max}$,
expanding $U\rho U^* - U'\rho'(U')^*$ gives $\|p - p'\|_1 + \|q - q'\|_1 \le 4 D^2\delta$.
Couple the two runs using the same $z \in [1,2)$. Because the component partitions coarsen with
$k$ and repeated partitions do nothing, at most $D$ (ordinary) or $2D$ (bipartite) effective
component matches occur before the first level $k$ where $G_{t_k}(U) \ne G_{t_k}(U')$. By
Lemma~\ref{lem:component-match}, the accumulated $\ell_1$ difference across all common levels plus
$J^{(0)}$ is at most $e + 2D(4D^2\delta + 2e) = (4D+1)e + 8D^3\delta$ in the ordinary convention,
and $e + 4D(4D^2\delta + 2e) = (8D+1)e + 16D^3\delta$ in the bipartite convention.

Now bound the contribution of a first graph discrepancy at level $k$:
\begin{itemize}
  \item At $k = 0$, the remaining joint mass on both runs together is at most $2$. An entry
  $(j,i)$ disagrees at threshold $t_0 = z\alpha$ only if $z\alpha$ falls between $|U_{ji}|$ and
  $|U'_{ji}|$, which occurs with probability at most $\delta/\alpha$. Summing over $D^2$ entries
  contributes at most $2 D^2 \delta / \alpha$.
  \item At $k \ge 1$, the two runs agreed at level $k - 1$, so by~\eqref{eq:comp-residual} summed
  over the at most $D$ (or $2D$) components, the total remaining mass on both runs together is at
  most $2 D^2 t_{k-1}$ (or $4 D^2 t_{k-1}$). Write $w_k = \alpha 2^{-k}$, so $t_{k-1} \le 4 w_k$.
  For each entry $(j,i)$, the probability that $z w_k$ separates $|U_{ji}|$ and $|U'_{ji}|$ equals
  the length of the intersection of the interval between $|U_{ji}|, |U'_{ji}|$ with $[w_k, 2w_k]$,
  divided by $w_k$. Because the intervals $[w_k, 2w_k]$ ($k \ge 1$) have pairwise disjoint
  interiors, summing over all $k \ge 1$ and all $D^2$ entries contributes at most
  $8 D^4 \delta$ (ordinary) or $16 D^4 \delta$ (bipartite).
\end{itemize}
Combining the common-prefix and graph-discrepancy bounds yields (2).
\end{proof}

In Section~\ref{sec:counting}, the preliminary match $J^{(0)}$ is built from the random threshold
graph $G_{t_0}(U)$ itself and therefore depends on $z$. The same coupling immediately covers this
case.

\begin{corollary}[Threshold repair with graph-dependent initialization]\label{cor:rand-init-repair}
In Lemma~\ref{lem:threshold-repair}, suppose instead that for each $z \in [1,2)$ we are given a
feasible partial joint $J_z^{(0)}(\rho, U)$ (measurable in $z$) supported inside the components of
$G_{t_0}(U)$ ($t_0 = z\alpha$), such that whenever $G_{t_0}(U) = G_{t_0}(U')$ we have
$\|J_z^{(0)}(\rho,U) - J_z^{(0)}(\rho',U')\|_1 \le e_0$. Then averaging threshold repair over
$z \sim \mathrm{Unif}[1,2)$ still produces an exact indifferent joint matrix $J(\rho,U)$
satisfying the Lipschitz bound of Lemma~\ref{lem:threshold-repair}(2) with $e$ replaced by $e_0$.
\end{corollary}

\begin{proof}
Exact marginals and support in $G_+(U)$ hold pointwise for every $z\in[1,2)$ by the same proof as
Lemma~\ref{lem:threshold-repair}(1). For continuity, couple $z\in[1,2)$ across $(\rho,U)$ and
$(\rho',U')$. On the event $G_{t_0}(U) = G_{t_0}(U')$, the common-prefix and $k\ge 1$ discrepancy
estimates of Lemma~\ref{lem:threshold-repair}(2) apply verbatim with $e \le e_0$. On the
complementary event $G_{t_0}(U) \ne G_{t_0}(U')$---which has probability at most
$D^2\delta/\alpha$---the two full joints differ in $\ell_1$ by at most $2$, contributing at most
$2D^2\delta/\alpha$, which is already the $k = 0$ bound in Lemma~\ref{lem:threshold-repair}(2).
\end{proof}

We also define the \emph{local ball match} on an undirected graph $G$ (used in
Lemma~\ref{lem:dim-uniform-prescribe} and Section~\ref{sec:counting}): given a positive integer
radius $r$, let $B_r(v)$ be the closed radius-$r$ ball around vertex $v$ in $G$ (with $B_0(v)=\{v\}$)
and $b_r(v) = |B_r(v)|$. Split each incoming mass $p_i$ equally among the centers $c\in B_r(i)$
(giving share $p_i/b_r(i)$ at each $c$) and each outgoing mass $q_j$ equally among the centers
$c\in B_r(j)$ (giving share $q_j/b_r(j)$ at each $c$). At every center $c$, apply the component
match~\eqref{eq:comp-match} to the vectors of incoming and outgoing shares at $c$, sum the
resulting joints over all centers $c$, and pool the residual shares back at their vertices.
Averaging over $r \sim \mathrm{Unif}\{1,\dots,R\}$ gives a feasible partial joint supported inside
the components of $G$. Because splitting into center shares is an $\ell_1$-isometry and pooling residuals back is an
$\ell_1$-contraction (by the triangle inequality), Lemma~\ref{lem:component-match} implies that
for any fixed graph $G$ and radius $r$, the local ball match is $2$-Lipschitz in the Born
marginals (contributing $e_0 \le 8 D^2\delta$ for maximum-entry perturbation $\delta$, independent
of $G$ and $R$), and its residual map is $\ell_1$-nonexpansive.

\subsection{Finite prescriptions, robustness redundancy, and dimension-uniform extensions}\label{sec:prescriptions}

We now derive the two prescription lemmas used across Sections~\ref{sec:counting},
\ref{sec:search-lower}, and~\ref{sec:random-oracle}: first, realizing any finite list of
prescribed joints in one dimension (with constants allowed to depend on the list); second,
realizing clustered prescriptions with a \emph{dimension-uniform} polynomial Lipschitz bound.

\begin{lemma}[Finite prescriptions]\label{lem:finite-prescribe}
Fix a dimension $D \ge 1$ and finitely many distinct pairs $(\rho_1,U_1),\dots,(\rho_k,U_k)$.
For each $r \in \{1,\dots,k\}$, let $J_r^*$ be any nonnegative joint matrix with column sums
$p_r^* = \diag(\rho_r)$, row sums $q_r^* = \diag(U_r\rho_r U_r^*)$, and support contained in the
connected components of $G_+^{\mathrm{ord}}(U_r)$ (respectively, $G_+^{\mathrm{bip}}(U_r)$). Then
there exists an ordinarily (respectively, generalized) indifferent, polynomially robust theory
$\mathcal T \in \mathcal H$ whose joint matrix at $(\rho_r, U_r)$ equals $J_r^*$ for every
$r \in \{1,\dots,k\}$.
\end{lemma}

\begin{proof}
For $D = 1$, the only joint is $[1]$. For $D \ge 2$, write
$\dist_{\max}((\rho,U),(\rho',U')) = \max(\|\rho-\rho'\|_{\max}, \|U-U'\|_{\max})$. Choose a
positive radius $\eta > 0$ in $\dist_{\max}$ so small that the closed balls $B_r$ of radius $\eta$
around $(\rho_r, U_r)$ are pairwise disjoint, and choose $\alpha \in (0,1]$ so small that for every
$r$ and every $(\rho,U) \in B_r$, every originally nonzero entry of $U_r$ stays above $2\alpha$ in
modulus. (This is possible by finiteness, even if distinct centers share the same $U_r$ or the
same $\rho_r$.)

On each ball $B_r$, define the local preliminary joint $J_r^{(0)}(\rho,U) = \lambda_r(\rho,U) J_r^*$,
where
\[
  \lambda_r(\rho,U) = \min\Bigl(\{1\}
    \cup \bigl\{p_i / p_{r,i}^* : p_{r,i}^* > 0\bigr\}
    \cup \bigl\{q_j / q_{r,j}^* : q_{r,j}^* > 0\bigr\}\Bigr).
\]
Because the positive denominators $p_{r,i}^*, q_{r,j}^*$ are finitely many fixed positive numbers,
$\lambda_r(\rho,U)$ is Lipschitz on $B_r$, equals $1$ at $(\rho_r, U_r)$, and makes the residual
marginals nonnegative everywhere on $B_r$. Moreover, every originally nonzero entry of $U_r$
exceeds $2\alpha > t_0$ on $B_r$, so $J_r^*$ is supported inside the components of $G_{t_0}(U)$
throughout $B_r$. Running threshold repair (Lemma~\ref{lem:threshold-repair}) with scale $\alpha$
yields a locally Lipschitz joint $J_r^{\mathrm{loc}}$ on $B_r$ with $J_r^{\mathrm{loc}}(\rho_r,U_r) = J_r^*$.

Let $J^{\mathrm{def}}$ be the global default rule (Lemma~\ref{lem:threshold-repair} with
$J^{(0)} = 0$, $\alpha = 1$). On each ball $B_r$, blend $J_r^{\mathrm{loc}}$ into
$J^{\mathrm{def}}$ with bump weight $w_r(\rho,U) = \bigl(1 - \dist_{\max}((\rho,U),(\rho_r,U_r))/\eta\bigr)_+$
(defining the $r$-th summand to be $0$ outside $B_r$):
\[
  J(\rho,U) = J^{\mathrm{def}}(\rho,U)
    + \sum_{r=1}^{k} w_r(\rho,U)\bigl(J_r^{\mathrm{loc}}(\rho,U) - J^{\mathrm{def}}(\rho,U)\bigr).
\]
This convex combination equals $J_r^*$ at every center $(\rho_r,U_r)$, respects exact marginals
and indifference everywhere, and is Lipschitz in dimension $D$ (a comparison involves at most two
balls, and each bump term changes by at most $2\delta/\eta$ across its boundary, contributing at
most $4\delta/\eta$ in total). Use the default rule in all other dimensions
$D' \ne D$. Since only one dimension has exceptional Lipschitz constant, $\mathcal T$ satisfies
polynomial robustness across all dimensions. Finally, obtain the column-stochastic matrix
$S(\rho,U)$ by dividing each positive column of $J(\rho,U)$ by $p_i$; on a column $i$ with
$p_i = 0$, place the identity column $e_i$ (in the ordinary convention) or the uniform column over
all rows $j$ with $U_{ji}\ne 0$ (in the bipartite convention), preserving indifference on every
column.
\end{proof}

Lemma~\ref{lem:finite-prescribe} immediately shows that robustness has no computational effect
under the common-threshold convention.

\begin{proposition}[Common-threshold robustness redundancy]\label{prop:robust-redundant}
For every Boolean oracle $O$ (including no oracle), a language $L$ belongs to $\DQPcom^O$ if and
only if there exist a polynomial-time $\DQP^O$ controller $A$ and a common threshold $n_0$ such
that $A$ decides every $x$ of length at least $n_0$ with probability at least $2/3$ under
\emph{every} (not necessarily robust) ordinarily indifferent theory.
\end{proposition}

\begin{proof}
The ``if'' direction is immediate by restriction to $\mathcal H$. Conversely, suppose
$L \in \DQPcom^O$ via controller $A$ and common threshold $n_0$. Fix any input $x$ of length
$n \ge n_0$ and any ordinarily indifferent theory $\mathcal T_0$ (possibly discontinuous).
On input $x$, the deterministic controller's classical preprocessing determines a fixed circuit
list $(C_1,\dots,C_T)$ in some dimension $D$, encountering finitely many distinct actual pairs
$(\rho_1,U_1),\dots,(\rho_k,U_k)$ along its unmeasured quantum evolution. Applying
Lemma~\ref{lem:finite-prescribe} in dimension $D$ to the joints
$J_r^* = J_{\mathcal T_0}(\rho_r,U_r)$ yields a polynomially robust theory $\mathcal T \in \mathcal H$
whose joint matrices agree identically with those of $\mathcal T_0$ at every step of the list.
Since zero-probability incoming labels are reached with probability $0$, induction shows that
$\mathcal T$ and $\mathcal T_0$ induce the exact same history distribution on $x$, and hence the
exact same acceptance probability. Because $n \ge n_0$ is a \emph{common} threshold over all
theories in $\mathcal H$, $A$ decides $x$ with probability at least $2/3$ under $\mathcal T$, and
therefore also under $\mathcal T_0$.
\end{proof}

Notice that the proof of Proposition~\ref{prop:robust-redundant} does not extend to
theory-dependent thresholds $\DQPdep$: the realizing theory $\mathcal T$ depends on the input $x$,
so a theory-dependent threshold $n_0(\mathcal T)$ could exceed $|x|$. For $\DQPdep$, we instead
need a \emph{dimension-uniform} Lipschitz extension that does not depend on the number or spacing
of prescribed unitaries inside a cluster.

\begin{lemma}[Dimension-uniform clustered prescriptions]\label{lem:dim-uniform-prescribe}
Fix a dimension $D \ge 2$, a parameter $\tau = D^{-c}$ (for a fixed constant $c \ge 1$), and a
finite collection of disjoint finite clusters $\mathcal C_1,\dots,\mathcal C_m$ of $D\times D$
unitaries separated in operator (or Frobenius) norm by at least $4\omega$, where
$\omega \in (0, \tau/4]$ is inverse polynomial in $D$. Suppose either:
\begin{enumerate}
  \item \emph{(Bipartite partition mode)} every cluster $\mathcal C_a$ is assigned a partition
  $\Pi_a$ of the $2D$ bipartite vertices refining the components of $G_\tau^{\mathrm{bip}}(U)$ for
  every $U \in \mathcal C_a$; or
  \item \emph{(Ordinary local ball mode)} every cluster $\mathcal C_a$ is assigned a fixed
  ordinary graph $G_a$ on $\{1,\dots,D\}$ whose components lie within the components of
  $G_{\tau/2}^{\mathrm{ord}}(U)$ for every $U \in \mathcal C_a$, together with a radius budget
  $R_a \in \{1,\dots,D\}$.
\end{enumerate}
Then there exists an indifferent theory rule in dimension $D$---satisfying generalized indifference
in mode~(1) and ordinary indifference in mode~(2)---that, at every $U \in \mathcal C_a$ and every
$\rho$, performs the prescribed match (component match in $\Pi_a$, or local ball match on $G_a$
with radius $r\sim\mathrm{Unif}\{1,\dots,R_a\}$) followed by threshold repair at scale
$\gamma = \tau/4$ in mode~(1) or $\gamma = \tau/8$ in mode~(2), and whose joint matrix is
Lipschitz from maximum-entry distance to entrywise $\ell_1$ distance with a polynomial constant
$O(D^4 + D^2/\omega)$ completely independent of $m$, the clusters $\mathcal C_a$, the partitions
$\Pi_a$, and the graphs $G_a, R_a$.
\end{lemma}

\begin{proof}
In the open neighborhood $N_a = \{U : \dist(U, \mathcal C_a) < \omega\}$ around each cluster
$\mathcal C_a$, every $U \in N_a$ lies within distance $\omega \le \tau/4$ of some member
$U_0 \in \mathcal C_a$. In mode~(1), every entry of $U_0$ of modulus at least $\tau$ stays above
$\tau - \omega \ge 3\tau/4 > 2\gamma = \tau/2$ in $U$; in mode~(2), every entry of $U_0$ of
modulus at least $\tau/2$ stays strictly above $\tau/2 - \omega \ge \tau/4 = 2\gamma$ in $U$. Thus
the prescribed preliminary joint $J_a^{(0)}(\rho,U)$ (which is $2$-Lipschitz in the Born marginals
by Lemma~\ref{lem:component-match} and the local ball splitting/pooling bounds, hence
$8D^2$-Lipschitz in maximum-entry norm, independent of $\Pi_a, G_a, R_a$) is supported inside the components of
$G_{t_0}(U)$ throughout $N_a$. Applying threshold repair (Lemma~\ref{lem:threshold-repair}) with
scale $\gamma$ in the corresponding graph convention gives a local rule $J_a^{\mathrm{loc}}$ on
$N_a$ with Lipschitz constant $O(D^4 + D^2/\gamma)$. Because the neighborhoods $N_a$ are pairwise
disjoint, blending each $J_a^{\mathrm{loc}}$ into the global default repair rule at scale $\gamma$
(in the same graph convention) with bump weight $\bigl(1 - \dist(U, \mathcal C_a)/\omega\bigr)_+$
(defined to be $0$ outside $N_a$) changes at most two weights in any pairwise comparison, each by
at most $D\delta/\omega$. The resulting Lipschitz constant is
$O(D^4 + D^2/\gamma + D/\omega) = O(D^4 + D^2/\omega)$, completely uniform in the choices.
\end{proof}

\subsection{Comparing Markov histories}\label{sec:history-compare}

Finally, we record the two step-by-step comparison inequalities for Markov histories used in
Sections~\ref{sec:counting}, \ref{sec:search-lower}, and~\ref{sec:random-oracle}.

\begin{lemma}[Markov history comparison in $\ell_1$ and Hellinger distance]\label{lem:history-comparison}
Let $P$ and $P'$ be the distributions of two Markov histories $(v_0,\dots,v_T)$ starting at the
same deterministic label $v_0 = 0^w$, with step-$t$ transition joint matrices $J_t$ and $J'_t$
(and incoming marginals $p_{t-1}$ and $p'_{t-1}$). Then:
\begin{enumerate}
  \item $\TV(P, P') \le \sum_{t=1}^{T} \|J_t - J'_t\|_1$.
  \item $h^2(P, P') \le \sum_{t=1}^{T} h^2(J_t, J'_t)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $S_t(\cdot\mid i)$ and $S'_t(\cdot\mid i)$ for the step-$t$ transition kernels. For (1),
telescope by replacing $S_t$ with $S'_t$ one step at a time from $t = T$ down to $t = 1$. At step
$t$, the incoming marginal is $p_{t-1}$, and post-processing by subsequent kernels contracts total
variation, so the step-$t$ cost is
\begin{align*}
  \frac12\sum_{i} p_{t-1}(i)\sum_j |S_t(j\mid i) - S'_t(j\mid i)|
  &\le \frac12\sum_{i,j} |p_{t-1}(i)S_t(j\mid i) - p'_{t-1}(i)S'_t(j\mid i)| \\
  &\quad + \frac12\sum_i |p_{t-1}(i) - p'_{t-1}(i)|
   \le \|J_t - J'_t\|_1,
\end{align*}
using the triangle inequality and $\|p_{t-1} - p'_{t-1}\|_1 \le \|J_t - J'_t\|_1$. Summing over
$t = 1,\dots,T$ gives (1).

For (2), let $A_t = A(P_{\le t}, P'_{\le t})$ be the prefix affinity through step $t$ (with
$A_0 = 1$), and let $\alpha_t(i) = \sum_j \sqrt{S_t(j\mid i) S'_t(j\mid i)}$ be the conditional
transition affinity from label $i$. Extending prefixes by step $t$ and applying Cauchy--Schwarz
over prefixes ending at label $i$ gives
\begin{align*}
  A_{t-1} - A_t
  &= \sum_i \bigl(1 - \alpha_t(i)\bigr) \sum_{h:\,\mathrm{last}(h)=i}\sqrt{P_{\le t-1}(h) P'_{\le t-1}(h)} \\
  &\le \sum_i \bigl(1 - \alpha_t(i)\bigr)\sqrt{p_{t-1}(i) p'_{t-1}(i)}
   = A(p_{t-1}, p'_{t-1}) - A(J_t, J'_t)
   \le 1 - A(J_t, J'_t).
\end{align*}
Summing over $t = 1,\dots,T$ and multiplying by $2$ yields
$h^2(P, P') = 2(1 - A_T) \le \sum_{t=1}^T 2(1 - A(J_t, J'_t)) = \sum_{t=1}^T h^2(J_t, J'_t)$.
\end{proof}

%% file: sections/counting.tex
\section{Counting-Hierarchy Simulations of Whole-Circuit \texorpdfstring{$\DQP$}{DQP}}\label{sec:counting}

In this section we prove upper bounds on whole-circuit $\DQP$ under both quantifier conventions.
Under the common-threshold convention, $\DQPcom$ lies in $\BPP^{\PP} \subseteq \PP^{\PP}$, matching
the classical counting upper bound of~\cite{AaronsonBFL16} for $\PDQP$ and improving the previously
known $\EXP$ bound~\cite{Aaronson05}. Under the theory-dependent convention, $\DQPdep$ lies in
$\BPP^{\Sigma_2^{\Pcls,\PP}} \subseteq \Pcls^{\PP^{\PP}}$ (contained in the third level of the
counting hierarchy, $\PP^{\PP^{\PP}}$), and drops to $\BPP^{\PP}$ whenever the submitted unitaries
have stable ordinary support components at inverse-polynomial precision.

\begin{theorem}[Common-threshold counting simulation]\label{thm:dqp-com-upper}
$\DQPcom \subseteq \BPP^{\PP} \subseteq \PP^{\PP}$. The same inclusion holds for polynomial-time
quantum controllers making polynomially many adaptive classical history queries under the common
eventual correctness threshold, and the simulating theories satisfy generalized indifference and
basis-relabeling equivariance.
\end{theorem}

\begin{theorem}[Theory-dependent counting simulation]\label{thm:dqp-dep-upper}
$\DQPdep \subseteq \BPP^{\Sigma_2^{\Pcls,\PP}} \subseteq \Pcls^{\PP^{\PP}}$. This holds even for
polynomial-time quantum controllers (over $\Gset{2}$ with projective computational-basis
measurements) making polynomially many adaptive classical requests for fresh histories from the
same theory.

Furthermore, for standard single-list $\DQPdep$, if there exists a fixed integer $a\ge 1$ such that
for every submitted whole unitary $U$ of dimension $D$ (on sufficiently long inputs), deleting all
entries of modulus strictly below $D^{-a}$ leaves the connected components of the ordinary support
graph $G_+^{\mathrm{ord}}(U)$ unchanged---or alternatively, if there exists a fixed polynomial $p$
such that every submitted whole unitary $U$ has at most $p(n)$ distinct entry moduli---then the
language belongs to $\BPP^{\PP}$.
\end{theorem}

Both simulations rest on a \emph{local ball coupling} on a support graph $G$ of the whole unitary
$U$. We first analyze the ideal ball transition and its unmatched mass, then develop the modular
reverse sampler that implements it in $\BPP^{\PP}$ for Theorem~\ref{thm:dqp-com-upper}, and finally
combine compactness across dimensions with hash-based sampling and a relativized Toda argument to
prove Theorem~\ref{thm:dqp-dep-upper}.

\subsection{Local ball couplings and the cost of omitting repair}\label{sec:ball-coupling}

Let $U$ be a $D\times D$ unitary, $\rho$ a density matrix with Born marginals $p = \diag(\rho)$
and $q = \diag(U\rho U^*)$, and $G$ an undirected graph on the vertex set $V$ with loops at every
vertex. We use two variants of $V$:
\begin{itemize}
  \item In Theorem~\ref{thm:dqp-com-upper}, $V$ is the bipartite vertex set of $2D$ vertices
  (separate column and row copies of $\{1,\dots,D\}$), so all matches satisfy generalized
  indifference;
  \item In Theorem~\ref{thm:dqp-dep-upper}, $V = \{1,\dots,D\}$ identifies the column and row
  copies of each basis label, matching ordinary indifference.
\end{itemize}
In both variants, for $h > 0$, let $G_h(U)$ denote the undirected graph with an edge joining $i$
and $j$ whenever $|U_{ji}| \ge h$ (in the single-vertex variant, whenever $|U_{ji}| \ge h$ or
$|U_{ij}| \ge h$), and let $G_0(U) := G_+(U)$ denote the exact nonzero support graph. For an integer radius
$r \ge 0$, let $B_r(v)$ be the closed ball of radius $r$ around $v$ in $G$ (with $B_0(v) = \{v\}$),
and write $b_r(v) = |B_r(v)| \ge 1$.

Fix a positive integer $R$. Given $r \in \{1,\dots,R\}$, the \emph{local ball match} on $G$
(Section~\ref{sec:threshold-repair}) splits each incoming column mass $p_i$ equally among all
centers $c \in B_r(i)$ (assigning share $p_i/b_r(i)$ to each $c$), and simultaneously splits each
outgoing row mass $q_j$ equally among all centers $c \in B_r(j)$ (assigning share $q_j/b_r(j)$ to
each $c$). At every center $c\in V$, let $x^{(c)}_i = p_i\1[c\in B_r(i)]/b_r(i)$ and
$y^{(c)}_j = q_j\1[c\in B_r(j)]/b_r(j)$ be the vectors of incoming and outgoing shares, with totals
\[
  \mu_r(c) = \sum_i \frac{p_i\,\1[c\in B_r(i)]}{b_r(i)}, \qquad
  \nu_r(c) = \sum_j \frac{q_j\,\1[c\in B_r(j)]}{b_r(j)}.
\]
Match mass $y^{(c)}(x^{(c)})^{\mathsf T}/\max(\mu_r(c), \nu_r(c))$ at each center $c$ (zero when
both totals vanish), sum over all centers $c$, and pool the remaining unmatched masses back at
their original vertices. Averaging over $r \sim \mathrm{Unif}\{1,\dots,R\}$ and repairing the
residual masses via threshold component matching (Lemma~\ref{lem:threshold-repair} when $G$ is
fixed, or Corollary~\ref{cor:rand-init-repair} when $G = G_{t_0}(U)$) produces a valid indifferent
robust joint matrix $J_{\mathrm{ball}}(\rho,U)$ whenever every component of $G$ lies inside a
component of $G_{t_0}(U)$.

Now consider the \emph{ideal ball transition} that omits the repair stage altogether: given
incoming label $i$, draw $r \sim \mathrm{Unif}\{1,\dots,R\}$, draw a uniform center
$c \in B_r(i)$, and then draw the outgoing label $j$ with probability proportional to
\[
  w_r(j,c) = \frac{q_j\,\1[c\in B_r(j)]}{b_r(j)}
\]
(using an arbitrary default if $\nu_r(c) = 0$).

\begin{lemma}[Error of the ideal ball transition]\label{lem:ball-error}
Suppose $G \supseteq G_h(U)$ for some $h \ge 0$ (where $G_0(U) = G_+(U)$). Let
$J_{\mathrm{ideal}}$ be the joint distribution of $(i,j)$ when $i \sim p$ and $j$ is drawn from
the ideal ball transition, and let $J_{\mathrm{ball}}$ be the repaired joint matrix averaged over
the same $r \sim \mathrm{Unif}\{1,\dots,R\}$. Then
\[
  \TV\bigl(J_{\mathrm{ideal}}, J_{\mathrm{ball}}\bigr)
  \le \E_r\bigl[\TV(\mu_r, \nu_r)\bigr]
  \le \frac{2\ln(|V|)}{R} + 3 D |V| h
\]
(which equals $2\ln(2D)/R + 6 D^2 h$ in the bipartite variant $|V| = 2D$ and
$2\ln(D)/R + 3 D^2 h$ in the single-vertex variant $|V| = D$).
Moreover, if at each $r$ we replace the forward draw $c\mid i$ by an algorithm with total variation
error at most $\eps$ for every $i$, and replace the reverse draw $j\mid c$ by an algorithm whose
expected total variation error under $c\sim \nu_r$ is at most $\eps$, then the resulting simulated
joint $J_{\mathrm{sim}}$ satisfies
\[
  \TV\bigl(J_{\mathrm{sim}}, J_{\mathrm{ball}}\bigr)
  \le 2\left(\frac{2\ln(|V|)}{R} + 3 D |V| h\right) + 2\eps.
\]
\end{lemma}

\begin{proof}
For each fixed $r$, at every center $c$ with $\nu_r(c) > 0$, the ideal step assigns joint mass
$x^{(c)}_i y^{(c)}_j / \nu_r(c)$, which dominates the local ball match
$x^{(c)}_i y^{(c)}_j / \max(\mu_r(c),\nu_r(c))$ entrywise. Since both $J_{\mathrm{ideal}}$ and
$J_{\mathrm{ball}}$ are probability distributions, the total variation distance between them is at
most the total unmatched mass of the local ball match, which equals
$\sum_c (\nu_r(c) - \mu_r(c))_+ = \TV(\mu_r,\nu_r)$.

To bound $\TV(\mu_r,\nu_r)$, fix a center $c\in V$ and define functions on columns and rows by
\[
  f_c(i) = \frac{\1[c\in B_r(i)]}{b_r(i)}, \qquad
  g_c(j) = \frac{\1[c\in B_{r-1}(j)]}{b_{r+1}(j)}.
\]
Whenever $(i,j)$ is an edge of $G$, the triangle inequality in $G$ gives $c\in B_{r-1}(j) \implies
c\in B_r(i)$ and $B_r(i) \subseteq B_{r+1}(j)$, hence $f_c(i) \ge g_c(j)$. For any threshold
$s \in (0,1]$, let $I_s = \{i : f_c(i) \ge s\}$ and $J_s = \{j : g_c(j) \ge s\}$. No edge of $G$
connects $I_s^c$ to $J_s$. When $h = 0$ ($G \supseteq G_+(U)$), no nonzero entry of $U$ connects $I_s^c$
to $J_s$, so $E_{J_s} U (I - E_{I_s}) = 0$; when $h > 0$, every entry connecting $I_s^c$ to $J_s$
has modulus strictly below $h$, so $\|E_{J_s} U (I - E_{I_s})\|_\op \le D h$. Thus in either case
$\|E_{J_s} U (I - E_{I_s})\|_\op \le D h$.
For any unit vector $v$, $\|E_{J_s} U v\|_2 \le \|E_{I_s} v\|_2 + D h$; squaring and averaging over
the spectral decomposition of $\rho$ yields $q(J_s) \le p(I_s) + 3 D h$ (which is trivial when
$D h > 1$). Integrating over $s\in (0,1]$ gives
\[
  \sum_j q_j g_c(j) \le \sum_i p_i f_c(i) + 3 D h = \mu_r(c) + 3 D h.
\]
Hence
\[
  \nu_r(c) - \mu_r(c)
  \le \sum_j q_j \bigl(\1[c\in B_r(j)]/b_r(j) - g_c(j)\bigr) + 3 D h.
\]
Summing the positive part over all $|V|$ centers $c\in V$ (with the first term summing to
$\sum_j q_j (1 - b_{r-1}(j)/b_{r+1}(j))$) gives
\[
  \TV(\mu_r,\nu_r) \le \sum_j q_j \left(1 - \frac{b_{r-1}(j)}{b_{r+1}(j)}\right) + 3 D |V| h.
\]
Using $1 - u \le -\ln u$ for $u > 0$, averaging over $r = 1,\dots,R$ telescopes:
\[
  \frac{1}{R}\sum_{r=1}^{R}\ln\frac{b_{r+1}(j)}{b_{r-1}(j)}
  = \frac{1}{R}\ln\frac{b_{R+1}(j) b_R(j)}{b_1(j) b_0(j)}
  \le \frac{2\ln(|V|)}{R},
\]
since $1 \le b_r(j) \le |V|$. This proves the first inequality.

For the second inequality, the reverse sampler's expected error under the forward center law
$\mu_r$ exceeds its expected error under $\nu_r$ by at most $\TV(\mu_r,\nu_r)$ (because total
variation distances lie in $[0,1]$). Replacing the forward draw last adds at most $\eps$, yielding
total error at most $2\E_r[\TV(\mu_r,\nu_r)] + 2\eps$.
\end{proof}

\subsection{Modular reverse sampling and proof of Theorem~\ref{thm:dqp-com-upper}}\label{sec:modular-sample}

To implement the ideal ball transition in $\BPP^{\PP}$ without nesting counting oracles, we need a
general subroutine that reverses a $\GapP$-defined incidence relation using only a single $\PP$
oracle. Recall that a $\GapP$ function is a difference of two $\#\Pcls$ witness counts (equivalently,
a sum of polynomial-time signs in $\{-1,0,1\}$ over polynomial-length witnesses). Polynomial-size
uniform arithmetic formulas whose leaves are $\GapP$ integers and polynomial-bit constants again
define $\GapP$ integers (summing over extra guessed strings and multiplying by concatenating
witnesses), and a $\PP$ oracle recovers the exact value of any $\GapP$ integer by binary search.

\begin{lemma}[Modular reverse sampling in $\BPP^{\PP}$]\label{lem:modular-reverse}
Let $u \in \{0,1\}^l$ and $v \in \{0,1\}^m$ be polynomial-length binary labels, and let $G(u,v)$ be
a $\GapP$ function such that every $u$ has positive degree $D_u = |\{v : G(u,v)\ne 0\}| \ge 1$.
Assign each $u$ a nonnegative weight $w_u = a_u + b_u\sqrt 2 \ge 0$ with $\GapP$ integers
$a_u,b_u$ and total weight $W = \sum_u w_u > 0$, and define the joint distribution
\[
  P(u,v) = \frac{w_u}{W}\cdot \frac{\1[G(u,v)\ne 0]}{D_u}.
\]
Given unary precision $1/\eps$ ($0 < \eps < 1$), a randomized polynomial-time algorithm with a
$\PP$ oracle:
\begin{enumerate}
  \item given $u$, samples a uniform neighbor $v \in \{v : G(u,v)\ne 0\}$ to total variation error
  at most $\eps$;
  \item given $v$, samples $u$ from a distribution $K_v$ satisfying
  $\E_{v\sim P_V}\bigl[\TV(P(\cdot\mid v), K_v)\bigr] \le \eps$.
\end{enumerate}
\end{lemma}

\begin{proof}
Fix a dyadic parameter $\eta \in [\eps/200, \eps/100]$, and let $B = \poly(l+m)$ bound the bit
length of $|G(u,v)|$ over all $(u,v)$.

\paragraph{Step 1: Modular deletion.}
Draw a prime $p$ uniformly from a power-of-two list of at least $B/\eta$ primes (of size less than
$2B/\eta + 2$) strictly above a polynomial cutoff $p_0$ chosen below; by the prime number theorem,
trial division generates this list in time $\poly(B/\eta, p_0)$. Keep the pairs $(u,v)$ for which
$H_p(u,v) = G(u,v)^{p-1} \bmod p = 1$ (taking residues in $\{0,\dots,p-1\}$). By Fermat's little
theorem, $H_p(u,v) = 0$ whenever $G(u,v)=0$ (no false edges), and each true edge $G(u,v)\ne 0$ has
at most $B$ prime divisors, so it is deleted with probability at most $\eta$. Write
$D'_u = \sum_v H_p(u,v)$ for the retained degree of $u$, and define the sub-probability array
$Q(u,v) = (w_u/W)\, H_p(u,v)/D'_u$ (zero on rows with $D'_u = 0$). Then
\[
  \E_p \|P - Q\|_1
  \le 2\sum_u \frac{w_u}{W}\,\E_p\left[1 - \frac{D'_u}{D_u}\right]
  \le 2\eta.
\]

\paragraph{Step 2: $p$-adic modulus lifting.}
Following Beigel and Tarui~\cite{BeigelT94}, for any integer expression $z$ congruent to $0$ or $1$
modulo $p$ and any polynomial integer $s \ge 1$, define
\[
  L_s(z) = z^s \sum_{j=0}^{s-1} \binom{s+j-1}{j}(1-z)^j.
\]
Clearly $L_s(z) \equiv 0 \pmod{p^s}$ whenever $z \equiv 0 \pmod p$, and truncating the identity
$(1 - (1-z))^{-s} = \sum_{j\ge 0}\binom{s+j-1}{j}(1-z)^j$ shows $L_s(z) \equiv 1 \pmod{p^s}$
whenever $z \equiv 1 \pmod p$. Because $s$ is polynomial, $L_s(z)$ has polynomial formula size.
Summing $L_s(G(u,v)^{p-1})$ over any prefix of $v$'s and reducing modulo $p^s > 2^m$ recovers the
exact count of retained neighbors of $u$ in that prefix using polynomially many queries to a
single $\PP$ oracle via binary search. Sampling bit by bit from prefix ratios (with an arbitrary
default if $D'_u = 0$) already proves item~(1).

\paragraph{Step 3: Reciprocal degree estimation inside a single $\GapP$ sum.}
To sample $u$ given $v$, we need to sum $w_u H_p(u,v)/D'_u$ over prefixes of $u$ without making an
inner oracle call to compute $1/D'_u$. We instead estimate $1/D'_u$ via pairwise-independent
hashing modulo $p$ and encode the entire estimator as a constant-depth arithmetic formula.

For each $k \in \{0,1,\dots,K\}$ with $K = m + \lceil\log_2(32/\eta)\rceil$, draw $M$ independent
uniform $\F_2$-affine maps $h_{k,1},\dots,h_{k,M}\colon \F_2^m \to \F_2^k$. For a fixed $u$ with
$D = D'_u > 0$, each map $h_{k,t}$ tests whether the sum of $G(u,v)^{p-1}$ over $v \in h_{k,t}^{-1}(0^k)$
is nonzero modulo $p$ by raising that sum to the $(p-1)$-st power. Writing $X$ for the number of
retained neighbors of $u$ hashing to $0^k$ and $\lambda = D 2^{-k}$, pairwise independence gives
$\lambda - \lambda^2 \le \Pr[X = 1] \le \Pr[X \not\equiv 0 \pmod p] \le \Pr[X \ge 1] \le \lambda$
(using $\1[X=1] \ge X - X(X-1)$). Notice that no behavior of dense buckets ($X \ge 2$) is needed.

Let $t_k \in [0,1]$ be the empirical fraction of the $M$ hashes at scale $k$ that register nonzero
modulo $p$. Choosing $M = \lceil 10^6 \eta^{-4}(m + K + \lceil\log_2(1/\eta)\rceil + 10)\rceil$
and requiring our prime cutoff $p_0 > M + 2$, Hoeffding's inequality and a union bound guarantee
that every $t_k$ is within $\eta^2/1000$ of its expectation except with probability at most
$\eta 2^{-m}$. Let $k^*$ be the largest $k$ with $t_k \ge \eta/8$. On the good event, some $k$ has
$\lambda \in [\eta/4, \eta/2]$ and passes, forcing the chosen $k^*$ to have
$\lambda \in [\eta/10, \eta/2]$ and hence $\widehat D = 2^{k^*} t_{k^*}$ within relative error
$\eta$ of $D$. Clip $\widehat D$ to $[1, 2^m]$ (using $1$ if no $k$ passes), set
$s_0 = m + \lceil\log_2(1/\eta)\rceil + 2$, and define the integer reciprocal estimate
$J(u,z) = \lfloor 2^{s_0}/\widehat D\rfloor$, where $z$ denotes the full hash seed. Averaging
over $z$ yields
\[
  \left|D'_u \cdot \frac{\E_z[J(u,z)]}{2^{s_0}} - 1\right| \le 4\eta
\]
(inversion adds at most $2\eta$, rounding adds at most $\eta$, and the failure event contributes at
most $2^m \cdot \eta 2^{-m} = \eta$).

For fixed $u$ and $z$, the sum $S_k \in \{0,\dots,M\}$ of the $M$ residue bits at scale
$k$ satisfies $S_k < p$, so the exact equality indicator $\1[S_k = i]$ is congruent modulo $p$ to
$1 - (S_k - i)^{p-1}$. Summing these mutually exclusive indicators over $i \ge \lceil \eta M / 8\rceil$
gives a modulo-$p$ indicator for passing at scale $k$; multiplying a passing-count indicator at
$(k,i)$ by the failure indicators for all $k' > k$ isolates the unique chosen pair $(k^*, i^*)$
(whose integer value $J_{k^*,i^*}$ is explicitly known in polynomial time). To cover the fallback
$\widehat D = 1$ when no scale passes, include the additional term $J_{\mathrm{none}} = 2^{s_0}$
multiplied by the product of all $K+1$ scale-failure indicators. Applying the lifting polynomial
$L_s$ once to each choice indicator times $H_p(u,v)$ and multiplying by its known integer value
yields a polynomial-size arithmetic formula over $\GapP$ leaves, with no nested exponentiation in
$K$.

\paragraph{Step 4: Prefix sampling.}
For any prefix of $u$, summing the lifted formula for $w_u H_p(u,v) J(u,z)$ over all extensions of
$u$ and all hash seeds $z$ yields two $\GapP$ integers (the coefficients of $1$ and $\sqrt 2$).
Let $B_w = \poly(l+m)$ bound the bit length of $|a_u|,|b_u|$. Because the hash seed length $|z|$
is polynomial in $l + m + 1/\eps$, choosing $s = \poly(l + m + B + B_w + 1/\eps)$ large enough
that $p^s > 2^{l + |z| + s_0 + B_w + 2}$ and taking centered residues modulo $p^s$ recovers the
exact prefix sums of the nonnegative array
$\widetilde Q(u,v) = (w_u/W)\, H_p(u,v)\, \E_z[J(u,z)] / 2^{s_0}$ (up to the common scaling
$W \cdot 2^{|z|+s_0}$). By Step~3, $\|\widetilde Q - Q\|_1 \le 4\eta$, so
$\E_p \|P - \widetilde Q\|_1 \le 6\eta$.

Let $K_v$ normalize column $v$ of $\widetilde Q$ (arbitrary default on zero columns). Rescaling
each column of $\widetilde Q$ to have total mass $P_V(v)$ changes the joint matrix by at most
$\|P_V - \widetilde Q_V\|_1 \le \|P - \widetilde Q\|_1$ in $\ell_1$, so
\[
  \E_p \sum_v P_V(v)\,\TV\bigl(P(\cdot\mid v), K_v\bigr)
  \le \E_p \|P - \widetilde Q\|_1 \le 6\eta.
\]
Thus drawing $p$ independently after seeing $v$ and sampling $u$ bit by bit from the exact prefix
ratios of $\widetilde Q(\cdot, v)$---rounding each branching probability down to a multiple of
$2^{-b}$ with $(l+m+1)2^{-b} \le \eta$ (comparing $\Q(\sqrt 2)$ numbers by sign and squaring)---adds
at most $\eta$ in total variation, giving expected error at most $7\eta < \eps$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dqp-com-upper}]
Fix an input length $n$ and a polynomial bound $T \ge 2$ on all steps, gates, qubits, and
measurements across all possible queries at length $n$. Set $R = 10^5(T+1)^3$. Because only
finitely many circuits can be submitted at length $n$, there exists $\alpha \in (0,1]$ so small
that every nonzero entry of every submitted whole unitary at length $n$ exceeds $2\alpha$ in
modulus. Define a hidden-variable theory $\mathcal T_n$ as follows: in every dimension $D$
occurring at length $n$, use the bipartite local ball match with radius $r \sim \mathrm{Unif}\{1,\dots,R\}$
on $G = G_{t_0}(U)$ at initial threshold $t_0 = z\alpha D^{-8}$ ($z \sim \mathrm{Unif}[1,2)$),
followed by bipartite threshold repair; in all other dimensions, use the bipartite default repair
rule ($\alpha = 1$, $J^{(0)} = 0$). By Corollary~\ref{cor:rand-init-repair}, $\mathcal T_n$ is
indifferent (even under generalized indifference and simultaneous basis-label permutations of
$(\rho, U)$) and polynomially robust (since $\alpha$ affects only the finite set of dimensions
appearing at length $n$). Because $\DQPcom$ requires a \emph{common} length threshold $n_0$ across
all theories in $\mathcal H$, for every $n \ge n_0$ the $\DQPcom$ controller must decide every
input of length $n$ correctly with probability at least $2/3$ under $\mathcal T_n$.

On every submitted circuit at length $n$, all nonzero entries exceed $2\alpha > t_0$, so
$G_{t_0}(U) = G_+(U)$ is the exact nonzero support graph (hence $h = 0$ in
Lemma~\ref{lem:ball-error}). Over our gate set $\Gset{2}$, a circuit with $h_0$ Hadamard gates has
unitary entries that are integer combinations of eighth roots of unity divided by $2^{h_0/2}$;
summing over Hadamard paths gives $\GapP$ counts for each phase, so every squared modulus
$|U_{ji}|^2$ has the form $(a_{ji} + b_{ji}\sqrt 2)/2^{h_0+1}$ with $\GapP$ integers
$a_{ji},b_{ji}$, and similarly every Born probability $q_j$ has the form
$(a_j + b_j\sqrt 2)/2^{h_0^{\mathrm{pre}}+1}$ where $h_0^{\mathrm{pre}}$ is the Hadamard count of
the entire circuit prefix up to that boundary. Consequently, the nonnegative $\GapP$ integer
$a_{ji}^2 + b_{ji}^2$ is nonzero if and only if $U_{ji} \ne 0$. Adding self-loops of weight $1$
and summing over all length-$r$ walks between $u$ and $v$ the product of edge weights yields a
$\GapP$ integer $G_r(u,v)$ that is nonzero if and only if $v \in B_r(u)$ in $G_+(U)$.

Our $\BPP^{\PP}$ simulator never needs to know $\alpha$: at each step of a history, it draws
$r \sim \mathrm{Unif}\{1,\dots,R\}$ (to variation error $\eps = 1/(10^4 T)$ by dyadic rounding)
and runs the forward and reverse samplers of Lemma~\ref{lem:modular-reverse} on $G_r$ with error
$\eps$. By Lemma~\ref{lem:ball-error} (with $h = 0$ and $\log_2 D \le T$), replacing steps in
reverse chronological order---so each replacement sees the true incoming Born law $p_{t-1}$---incurs
total variation error at most $4\ln(2D)/R + 3\eps$ per step, summing to less than $1/100$ across
the entire execution (including adaptive classical requests and quantum control, where conditional
measurement probabilities are again ratios of $\GapP$ squared norms). Amplifying the resulting
constant bias by independent repetitions and hardwiring inputs of length below $n_0$ places the
language in $\BPP^{\PP}$, and hence in $\PP^{\PP}$.
\end{proof}

\subsection{Theory-dependent simulations and proof of Theorem~\ref{thm:dqp-dep-upper}}\label{sec:td-upper}

Under $\DQPdep$, we can no longer pick a fresh $\alpha$ for each input length $n$: the simulating
theory must have one uniform continuity modulus across infinitely many dimensions. We resolve this
using a dimension-uniform threshold $\gamma = D^{-8}$ (without $\alpha$) and a compactness
argument over the schedule of ball radii $R(D)$.

\begin{proof}[Proof of Theorem~\ref{thm:dqp-dep-upper}]
We work with the single-vertex support graphs $G_t(U)$ on $V = \{1,\dots,D\}$ (matching ordinary
indifference).

\paragraph{Part 1: Unrestricted $\DQPdep \subseteq \BPP^{\Sigma_2^{\Pcls,\PP}} \subseteq \Pcls^{\PP^{\PP}}$.}
For any schedule of integer radii $R(D) \in \{1,\dots,D\}$ ($D \ge 2$), define a theory
$\mathcal T_R$ using the local ball match with radius $r\sim\mathrm{Unif}\{1,\dots,R(D)\}$ on
$G = G_{t_0}(U)$ at $t_0 = z D^{-8}$ ($z\sim\mathrm{Unif}[1,2)$), followed by ordinary threshold
repair (Corollary~\ref{cor:rand-init-repair}). Because $\gamma = D^{-8}$ is inverse polynomial in
$D$ and the Lipschitz bound of Corollary~\ref{cor:rand-init-repair} is independent of $R(D)$,
\emph{every} schedule $R = (R(D))_{D\ge 2}$ defines an admissible theory $\mathcal T_R \in \mathcal H$.

We claim that there exist a finite initial segment $(R(2),\dots,R(D_0))$ and a length $n_0$ such
that \emph{every} extension of this segment to all $D > D_0$ causes the $\DQPdep$ controller to
succeed with probability at least $2/3$ on every input of length $n \ge n_0$. Indeed, otherwise
one could inductively extend the finite segment at each stage by picking an extension that fails
on some longer input $x$, freezing its values $R(D)$ across the finitely many dimensions reachable
by the clocked controller on $x$ (which freezes the exact failure probability on $x$), and passing
to a limit schedule $\mathcal T_{R^*}\in\mathcal H$ that fails on infinitely many input lengths,
contradicting Definition~\ref{def:dqp-quantifiers}.

Hardwire this finite initial segment $(R(2),\dots,R(D_0))$ into our simulator. At input length
$n$, let $T \ge n+2$ be a polynomial clock bounding all gates, steps, qubits, measurements, and
requests, and set $L = 10^6(T+1)^3$, $\eps = 1/(10^4 T)$, and $M = 100(T+1)^2$. For all $D > D_0$,
define our target theory by $R(D) = \min(D, L)$. At every step, draw $z$ uniformly from the
midpoint grid of mesh $2^{-M}$ on $[1,2)$; rounding a continuous $z\sim\mathrm{Unif}[1,2)$ to this
grid changes a threshold graph $G_{t_k}(U)$ at any single level with probability at most
$D^2 2^{-M} \le 2^{2T - 100(T+1)^2}$.
\begin{itemize}
  \item \emph{Small dimensions ($D \le L$):} Since $D \le L = \poly(n)$, the simulator computes
  the exact entries of $\rho, U$ (in $\Q(i,\sqrt 2)$, with all Born probabilities, squared moduli,
  joint masses, and residuals in $\Q(\sqrt 2)$) using $\PP$ access and simulates the full
  local ball match and threshold repair explicitly through level $M$ (matching any tiny residual
  past level $M$ arbitrarily). To avoid iterated bit-length growth across the at most $D \le L$
  effective component merges, clear the polynomially many denominators in $\Q(\sqrt 2)$ after the
  local ball stage: after any component match on component $I$, only one side retains residual
  mass, and its total equals the fixed original Born-mass difference $|p(I) - q(I)|$. Consequently,
  before every strictly coarser merge, the two component totals are sums of these original
  polynomial-bit differences by side, so every surviving coordinate multiplies by one
  polynomial-bit ratio per effective stage (at most $D$ stages in all) and every joint entry is a
  sum of polynomial-bit fractions over a product of polynomially many denominators. Rounding
  bit-by-bit sampling probabilities to $2^{-M}$ and truncating repair at level $M$ incurs error at
  most $(M+3)D^2 2^{-M} + O(T 2^{-M}) \ll \eps$.
  \item \emph{Large dimensions ($D > L$):} Here $R(D) = L$, and Lemma~\ref{lem:ball-error} (in the
  single-vertex variant $|V| = D$) with $h = 2 D^{-8}$ gives ideal ball-transition error at most
  $2\ln(D)/L + 6 D^{-6} < \eps$, while rounding $z$ to the midpoint grid at level $k = 0$ changes
  $G_{t_0}(U)$ with probability at most $D^2 2^{-M} \ll \eps$. Testing whether $(i,j)$ is an edge
  of $G_{t_0}(U)$ is in $\Pcls^{\PP}$, so testing whether $v \in B_r(u)$ (existence of a path of
  length at most $r \le L$ in $G_{t_0}(U)$) lies in $\NP^{\PP}$.
\end{itemize}
To sample uniformly from any nonempty set $S \subseteq \{0,1\}^{m'}$ whose membership is decided
by an existence oracle $\mathcal E$, Stockmeyer's approximate counting~\cite{Stockmeyer85} tests
for $k = 0,1,\dots,m'+\lceil\log_2(16/\eta_{\mathrm{pre}})\rceil$ whether a random $\F_2$-affine
hash to $k$ bits hits $S$. Writing $X$ for the number of hits and $\lambda = |S|2^{-k}$, pairwise
independence ($\E[X^2] \le \lambda + \lambda^2$) and Cauchy--Schwarz give
$\lambda/(1+\lambda) \le \Pr[X > 0] \le \lambda$. Estimating each hit probability to accuracy
$\eta_{\mathrm{pre}}^2/1000$ by independent trials (with failure probability at most
$\xi_{\mathrm{pre}}$ simultaneously across all scales by Hoeffding's inequality) and taking the
first scale with empirical rate at most $\eta_{\mathrm{pre}}/4$ gives
$\lambda \in [\eta_{\mathrm{pre}}/10, \eta_{\mathrm{pre}}/3]$ and estimates $|S|$ to relative
error $\eta_{\mathrm{pre}}$ in time $\poly(m', 1/\eta_{\mathrm{pre}}, \log(1/\xi_{\mathrm{pre}}))$
using $\mathcal E$ (merging the hash test with the existential witness of $\mathcal E$). Estimating
both child counts bit by bit with $\eta_{\mathrm{pre}}, \xi_{\mathrm{pre}} \le \eps/(100(m'+1))$
(and $M$-bit rounding) samples uniformly from $S$ to total variation error at most $\eps$.

For the forward draw $c \in B_r(i)$, $\mathcal E = \NP^{\PP}$ suffices directly. For the reverse
draw $j \propto q_j \1[j \in B_r(c)] / b_r(j)$, set $\eta = \eps/50$ and fix \emph{one} common
random tape for the $\NP^{\PP}$ size estimator of $b_r(j)$ with relative error $\eta$ and failure
probability at most $\eta/D$ per $j$. By a union bound, with probability at least $1-\eta$ over
this tape, the estimated sizes $\widehat b_j$ are simultaneously accurate to relative error $\eta$
for \emph{all} $j \in \{1,\dots,D\}$. For every positive $q_j$, writing
$q_j = (a + b\sqrt 2)/2^{m_0+1}$ (with prefix Hadamard count $m_0 \le T$), the product
$(a+b\sqrt 2)(a-b\sqrt 2) = a^2 - 2b^2$ is a nonzero integer while $|a - b\sqrt 2| \le 2^{2T+2}$
by path expansion, whence $q_j \ge 2^{-(m_0+1)}/|a-b\sqrt 2| \ge 2^{-4(T+1)}$. Assigning each $j$
the integer weight $\1[j\in B_r(c)]\lfloor 2^M q_j/\widehat b_j\rfloor$ therefore preserves zeros
and distorts the target conditional distribution by at most $6\eta$ in total variation on the good
tape. Given the fixed tape, testing whether a pair $(j,u)$ satisfies
$0 \le u < \1[j\in B_r(c)]\lfloor 2^M q_j/\widehat b_j\rfloor$ is in $\Pcls^{\NP^{\PP}}$, so
applying the uniform prefix sampler above (with $\eta_{\mathrm{pre}}, \xi_{\mathrm{pre}} \le \eps/(100(m'+1))$
for its own string length $m' = O(T + M)$) uses only the second existential level
$\NP^{\NP^{\PP}} = \Sigma_2^{\Pcls,\PP}$. Replacing transitions in reverse chronological order
(and accounting for at most $T 2^{-M}$ from rounding ordinary quantum-controller measurements)
gives total variation error strictly below $1/100$, placing the language in
$\BPP^{\Sigma_2^{\Pcls,\PP}}$ after constant amplification and hardwiring inputs below $n_0$.

To deduce $\Pcls^{\PP^{\PP}}$, we apply Toda's theorem~\cite{Toda91} relativized to the $\PP$
oracle $A$. Write a $\Sigma_2^{\Pcls,A}$ predicate in $\exists y\,\forall z\, R^A(x,y,z)$ form.
Using Valiant--Vazirani~\cite{ValiantV86} random affine hashing (with independent repetitions so
that the inner error is exponentially small enough to union-bound over every outer string $y$ with
a single common inner seed), both quantifiers reduce to a randomized parity-of-$\GapP^A$ test with
error $2^{-\poly(n)}$. Replacing every adaptive $\Sigma_2^{\Pcls,A}$ query of the
$\BPP^{\Sigma_2^{\Pcls,A}}$ simulator by its randomized parity test with fresh seeds (charging
error up to the first divergence), and summing over all guessed oracle-answer transcripts (uniquely
padded after stopping) multiplied by their parity consistency indicators so that only the unique
true transcript survives modulo $2$, yields a single parity test $g(x,r) \bmod 2$ for each random
tape $r \in \{0,1\}^{m''}$ of the outer $\BPP$ machine with bounded outer error. Applying the
Beigel--Tarui lifting polynomial $L_{m''+1}(g(x,r))$ modulo $2^{m''+1}$ (as in
Lemma~\ref{lem:modular-reverse}) and summing over all $r \in \{0,1\}^{m''}$ yields a $\GapP^A$
integer whose residue modulo $2^{m''+1}$ is the exact number of accepting tapes, which a single
$\Pcls^{\PP^A} = \Pcls^{\PP^{\PP}}$ machine computes by binary search.

\paragraph{Part 2: Stable support components and few entry moduli in $\BPP^{\PP}$.}
Now consider a single-list $\DQPdep$ controller whose submitted unitaries (in dimensions $D > L$)
satisfy that deleting entries below $\tau = D^{-a}$ leaves the connected components of
$G_+^{\mathrm{ord}}(U)$ unchanged. Set $\gamma = \tau/8$. We use $G_+^{\mathrm{ord}}(U)$ as our
proxy graph (detected by the nonnegative $\GapP$ integer $a_{ji}^2 + b_{ji}^2$ summed over both
orientations, as in Theorem~\ref{thm:dqp-com-upper}). Using $\PP$ access in preprocessing, cluster
the at most $T$ submitted unitaries into connected components under Frobenius distance $\tau/(4T)$
(each cluster has diameter at most $\tau/4$). For each cluster, let $G$ be the \emph{union} of the
proxy graphs $G_+^{\mathrm{ord}}(U)$ of all unitaries in the cluster. Because every edge of $G$
joins two vertices connected by a path of entries of modulus at least $\tau$ in some cluster
member, every edge along that path has modulus at least $3\tau/4$ in every member of the cluster,
and at least $3\tau/4 - \omega > 2\gamma = \tau/4$ throughout the open Frobenius ball of radius
$\omega = \tau/(16T)$ around the cluster.

Mixing the local ball match on this fixed cluster union graph $G$ (with radius $R = L$ and repair
scale $\gamma$) into the default repair rule using the bump weight
$(1 - \dist_F(U,\text{cluster})/\omega)_+$ defines a theory in dimension $D$ whose Lipschitz
constant is bounded by a fixed polynomial in $D$ depending only on $a$ (by
Lemma~\ref{lem:dim-uniform-prescribe}). Because $G$ contains $G_+^{\mathrm{ord}}(U)$ for every
cluster member ($h = 0$ in Lemma~\ref{lem:ball-error}) and is a union of $\GapP$-detectable
graphs, walk existence of length $r \le L$ in $G$ is again a $\GapP$ nonvanishing predicate. Thus
the modular forward and reverse samplers of Lemma~\ref{lem:modular-reverse} simulate this theory
in $\BPP^{\PP}$ with step error at most $4\ln(D)/L + 3\eps \le 1/(100 T)$ (summing to at most
$1/100$ across all $T$ steps). For $D \le L$, use the explicit simulation of Part~1 with
$R(D) = D$. If this $\BPP^{\PP}$ simulation failed on infinitely many inputs of increasing
lengths, then either infinitely many distinct dimensions appear---in which case installing the
corresponding cluster rules simultaneously across a subsequence of distinct dimensions yields a
single admissible theory $\mathcal T\in\mathcal H$ violating eventual correctness---or one small
dimension recurs infinitely often, where the fixed explicit rule ($R(D) = D$) violates eventual
correctness.

Finally, suppose instead that there is a fixed polynomial $p(n)$ such that every submitted unitary
has at most $p(n)$ distinct entry moduli. Using $\PP$ preprocessing (clearing common power-of-two
denominators in $1, \sqrt 2$), the simulator learns the complete list of distinct squared-modulus
coefficient pairs $(a_k, b_k)$ of each unitary: given the pairs already found, testing whether an
entry $(j,i)$ has a new squared modulus is positivity of the nonnegative $\GapP$ product
$\prod_k \bigl[(a_{ji} - a_k)^2 + (b_{ji} - b_k)^2\bigr]$; summing over index completions lets
$\PP$ find a new index by prefix search until all at most $p(n)$ distinct values are recovered.
Retaining the pairs corresponding to squared moduli strictly below $D^{-16}$ (including $(0,0)$
whenever zero entries occur), the very same product over this shorter list detects precisely
entries of modulus at least $D^{-8}$, yielding the $\GapP$ proxy graph $G_{D^{-8}}^{\mathrm{ord}}(U)$.
Setting $a = 8$ ($\tau = D^{-8}$, $\gamma = \tau/8$), every edge of $G_{D^{-8}}^{\mathrm{ord}}(U)$
is its own path of modulus at least $\tau$, and the union graph $G$ of each cluster contains
$G_{D^{-8}}^{\mathrm{ord}}(U)$ ($h = D^{-8}$ in Lemma~\ref{lem:ball-error}), giving step error
$4\ln(D)/L + 6 D^{-6} + 3\eps \le 1/(100 T)$. The same cluster-union and compactness argument then
places the language in $\BPP^{\PP}$.
\end{proof}

%% file: sections/search_lower.tex
\section{Optimal Whole-Circuit Search Lower Bounds}\label{sec:search-lower}

Section~\ref{sec:fourier-np} showed that whole-circuit $\DQP$ solves exact unique search in one
internal query, zero-or-one search in two internal queries, and arbitrary nonemptiness in $O(n)$
internal queries ($N = 2^n$), with no classical database access. We now prove that both of these
query bounds are optimal under the common-threshold convention:
\begin{enumerate}
  \item With a single internal query, even deciding empty versus singleton databases requires
  $\Theta(N)$ observed transitions (Theorem~\ref{thm:one-query-lb}), so two queries are optimal
  for polynomial-length zero-or-one recovery.
  \item For arbitrary databases, deciding nonemptiness in a single polynomial-length history
  ($T \le n^a$ transitions) requires $\Omega_a(n) = \Omega_a(\log N)$ internal queries
  (Theorem~\ref{thm:dqp-search-lower}).
\end{enumerate}
Both lower bounds allow unlimited finite qubit width, arbitrary database-independent unitaries
between queries, and arbitrary deterministic decoding; the witness theories satisfy even
generalized indifference and polynomial robustness.

\subsection{Sharp \texorpdfstring{$\Theta(N)$}{Theta(N)} one-query transition bound for zero-or-one search}\label{sec:one-query-lb}

\begin{theorem}[One-query zero-or-one transition complexity]\label{thm:one-query-lb}
Let $N = 2^n$, $n \ge 1$. Consider whole-circuit $\DQP$ algorithms with no classical database
queries that use a single controlled phase query and $T$ observed transitions, and decide empty
versus singleton databases with worst-case error at most $1/3$ for every indifferent robust theory.
\begin{enumerate}
  \item \emph{Lower bound:} Necessarily $T = \Omega(N)$, even with arbitrary finite width,
  database-independent unitaries, and unrestricted decoding.
  \item \emph{Matching upper bound:} Conversely, one controlled phase query and $O(N)$ transitions
  (with $\poly(n)$ gates per transition) suffice to recover a unique mark or report absence with
  error at most $1/4$ under every indifferent theory (without robustness).
\end{enumerate}
\end{theorem}

The key challenge in the lower bound is that the controller may reuse the empty-database query
unitary $U$ at many other transitions in the history; a valid theory must apply the \emph{same}
function $S(\rho, U)$ at every occurrence of $U$. To prevent repeated occurrences of $U$ from
amplifying a tiny difference into constant total variation, we construct a transition rule for $U$
that is close to a desired reference coupling $J$ at the query yet Lipschitz in Hellinger distance
with respect to the input Born marginals.

\begin{lemma}[Hellinger-stable family of couplings]\label{lem:hellinger-stable}
Let $U$ be a unitary with bipartite support components, and let $J$ be a reference joint matrix
supported inside those components with marginals $p_*, q_*$. Fix $\eps \in (0,1]$. For any other
pair of Born marginals $(p,q)$ of $U$, define $H(p,q)$ by first allocating
\[
  K_{ji} = (1-\eps) J_{ji} \min\!\left(1, \frac{p_i}{p_{*i}}\right) \min\!\left(1, \frac{q_j}{q_{*j}}\right)
\]
(taking the ratio to be $1$ at zero denominator) and then filling the residual column and row
marginals $p - K^{\mathsf T}\1$ and $q - K\1$ via the independent product coupling inside each
bipartite support component of $U$. Then:
\begin{enumerate}
  \item $H(p,q)$ is supported inside the bipartite support components of $U$ with marginals $p,q$,
  and $\TV(H(p_*,q_*), J) \le \eps$.
  \item For any two pairs $(p,q)$ and $(p',q')$,
  \[
    h\bigl(H(p,q), H(p',q')\bigr) \le C_\eps\bigl(h(p,p') + h(q,q')\bigr)
  \]
  for a constant $C_\eps$ independent of the dimension $D$. In particular, changing a pure input
  vector by Euclidean distance $\delta$ changes $H$ by $O_\eps(\delta)$ in Hellinger distance.
\end{enumerate}
\end{lemma}

\begin{proof}
Item~(1) is immediate: $K \le (1-\eps)J$ leaves residual marginals $p_i - (K^{\mathsf T}\1)_i \ge \eps p_i$
and $q_j - (K\1)_j \ge \eps q_j$, and within every bipartite component $(I,J_0)$ of $U$, unitarity
gives $p(I) = q(J_0)$, so the residual column and row totals in $(I,J_0)$ agree and the product
fill restores exact marginals.

For (2), write $h(a,b) = \|\sqrt a - \sqrt b\|_2$. Changing one factor at a time in $\sqrt K$
costs at most $h(p,p') + h(q,q')$, because summing $J_{ji}$ over $j$ gives $p_{*i}$ and
$u \mapsto \min(1, u)$ is $1$-Lipschitz. Since marginalization contracts $h$ (by the reverse
triangle inequality on each slice), the marginals $b$ of $K$ satisfy $h(b,b') \le h(p,p')+h(q,q')$.
On the cone $0 \le v \le \sqrt{1-\eps}\,u$, the residual square-root map $(u,v)\mapsto \sqrt{u^2-v^2}$
has gradient norm bounded by $\sqrt{(2-\eps)/\eps} \le 2/\sqrt{\eps}$ (and when $\eps = 1$,
$K = 0$ so the residual marginals are simply $p, q$), so the residual marginals obey the same
Lipschitz bound with factor $2/\sqrt{\eps}$. Within each component, if the residual square-root
vectors $r,s$ have common Euclidean norm $m$, then the square root of the product fill is
$s\otimes r / m$ (defined as $0$ when $m = 0$), whose Euclidean change between $(r,s,m)$ and
$(r',s',m')$ is at most $\|r-r'\|_2 + \|s-s'\|_2 + |m-m'|$ (comparing numerators over
$\max(m,m')$ and then denominators). Summing squared norms across
components and combining $K$ with the fill (whose joint supports can be viewed as marginalizing an
allocation index, which contracts $h$) yields (2). Because $\bigl||\psi_i| - |\phi_i|\bigr| \le |\psi_i - \phi_i|$
and $U$ is unitary, $h(p,p') + h(q,q') \le 2\|\psi - \phi\|_2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:one-query-lb}]
We prove the lower bound first and then the matching long-history construction.

\paragraph{Lower bound.}
Suppose $T < N/2$ (otherwise there is nothing to prove). Let $U$ be the empty-database unitary of
the single circuit containing the query, and let $V_x$ be its unitary on singleton database $x$.
Conjugating the controlled address projection onto $x$ by the pre-query gates gives mutually
orthogonal nonzero projections $P_1,\dots,P_N$ such that $V_x = U(I - 2P_x)$. Hence the $V_x$ are
pairwise distinct and all differ from $U$. Discard the at most $T - 1$ addresses $x$ for which
$V_x$ equals any other circuit's unitary in the list; at least $N/2$ addresses remain.

Let $\ket{\psi}$ be the common pure pre-state immediately before the query circuit. Let
$(A_i, B_i)$ be the column and row projections of the bipartite support components of $U$ (so
$U A_i = B_i U$), and let $(C_j, D_j)$ be those of $V_x$ (so $V_x C_j = D_j V_x$). Then
\[
  \sum_{i,j} \bigl\|V_x C_j A_i \ket{\psi} - D_j B_i U\ket{\psi}\bigr\|_2^2
  = \sum_i \bigl\|(V_x - U) A_i \ket{\psi}\bigr\|_2^2
  = 4\sum_i \bigl\|P_x A_i \ket{\psi}\bigr\|_2^2.
\]
Summing this quantity over all $x\in\{1,\dots,N\}$ gives at most $4$ (by orthogonality of the
$P_x$ and of the $A_i$), and likewise $\sum_x \|(V_x - U)\ket{\psi}\|_2^2 \le 4$. Hence among the
at least $N/2$ remaining addresses, there exists $x$ satisfying
\[
  \sum_{i,j} \bigl\|V_x C_j A_i \ket{\psi} - D_j B_i U\ket{\psi}\bigr\|_2^2
  + \bigl\|(V_x - U)\ket{\psi}\bigr\|_2^2 \le \frac{16}{N}.
\]

For this $x$, the squared norms $\|V_x C_j A_i\ket{\psi}\|_2^2 = \|C_j A_i\ket{\psi}\|_2^2$ and
$\|D_j B_i U\ket{\psi}\|_2^2$ are precisely the input and empty-output masses of the common
refinement blocks $(i,j)$. Therefore their total variation distance is at most $4/\sqrt{N}$ by
Cauchy--Schwarz. Replacing the empty-output Born law $q^\emptyset$ by the singleton-output Born
law $q^x$ adds at most $\|(V_x - U)\ket{\psi}\|_2 \le 4/\sqrt{N}$ in total variation. Inside each
refinement block $(i,j)$, match total mass
$\min\bigl\{p(A_i\cap C_j),\, \sum_{b\in B_i\cap D_j}\min(q^\emptyset_b, q^x_b)\bigr\}$ via the
product coupling between the block's input law and pointwise-minimum output law; this leaves
unmatched mass $O(1/\sqrt{N})$ by the two total variation bounds, and refilling the remaining mass
separately within the original bipartite components of $U$ and $V_x$ produces two valid joints $J$
(for $U$) and $J_x$ (for $V_x$) at input $\ket{\psi}$ with $\TV(J, J_x) = O(1/\sqrt{N})$.

Now prescribe our transitions for the finite set of $(\rho, W)$ pairs encountered on the empty and
singleton-$x$ runs:
\begin{itemize}
  \item at every occurrence of $U$, use the Hellinger-stable coupling $H(p,q)$ from
  Lemma~\ref{lem:hellinger-stable} with reference joint $J$ and $\eps = 1/100$;
  \item at the single occurrence of $V_x$ (which never occurs elsewhere in either run), prescribe
  $J_x$;
  \item at every other circuit unitary $W$, use the independent product coupling within its
  bipartite support components (which is the $\eps = 1$ case of Lemma~\ref{lem:hellinger-stable},
  hence also Hellinger-Lipschitz).
\end{itemize}
By the finite-prescription lemma (Lemma~\ref{lem:finite-prescribe}), there is a single indifferent
robust theory $\mathcal T \in \mathcal H$ realizing all of these finitely many joints exactly.

By the Hellinger subadditivity inequality for Markov histories (Lemma~\ref{lem:history-comparison}),
the squared Hellinger distance $h^2(P_\emptyset, P_x)$ between the empty and singleton-$x$ history
laws is at most the sum of squared Hellinger distances of their step-by-step joint matrices.
Before the query step, the two runs are identical ($0$ loss). At the query step,
$h^2(H(p_*,q_*), J_x) \le 2\TV(H(p_*,q_*), J_x) \le 2\eps + O(N^{-1/2})$. At every subsequent step,
the pure pre-states differ by Euclidean distance $\|(V_x - U)\ket{\psi}\|_2 \le 4/\sqrt{N}$, so
Lemma~\ref{lem:hellinger-stable}(2) bounds each step's squared Hellinger loss by $O(1/N)$.
Summing over at most $T$ steps gives
\[
  \frac{1}{9} \le \TV(P_\emptyset, P_x)^2 \le h^2(P_\emptyset, P_x)
  \le \frac{2}{100} + O(N^{-1/2}) + O(T/N),
\]
forcing $T = \Omega(N)$.

\paragraph{Matching upper bound.}
Using one controlled phase query after initial Hadamards, prepare the state
$(2N)^{-1/2}\sum_{y,b} (-1)^{b f(y)}\ket{y,b}$ in one circuit. A \emph{probe} applies $H$ to the
flag qubit $b$ in one circuit (so Born support forces $b = f(y)$) and undoes $H$ in the next
circuit, preserving $y$ throughout. Between probes, a \emph{mix} prepares a uniform $n$-bit mask $r$ in a fresh register by Hadamards
(independent of the past by indifference), applies a pair Hadamard on each XOR pair
$\{y, y\oplus r\}$ (acting as the identity when $r = 0^n$; for $r \ne 0^n$, using a reversible
linear coordinate change sending $r$ to coordinate $1$, a controlled Hadamard on coordinate $1$
implemented cleanly over $\Gset{2}$ as in Lemma~\ref{lem:swap-embed}, and the inverse change;
clean work is invariant so indifference enforces the pair blocks) in one circuit and undoes it in
the next circuit, and finally resets the mask $r$ by Hadamards. Because every amplitude
in a pair $\{y, y\oplus r\}$ has equal magnitude and real sign $\pm 1$, the first pair Hadamard
collapses the pair's Born support to a single outcome, so the second pair Hadamard draws a fair
member of $\{y, y\oplus r\}$ independently of the past. Averaging over uniform $r$ maps any
incoming address distribution to $\frac12(\text{old address}) + \frac12(\text{uniform})$.
Repeating $4N$ rounds of mix-and-probe finds a unique mark with probability at least
$1 - (1 - 1/(2N))^{4N} \ge 1 - e^{-2} > 3/4$ and never errs on $f\equiv 0$.
\end{proof}

\subsection{Tight \texorpdfstring{$\Omega(\log N)$}{Omega(log N)} internal queries for arbitrary nonemptiness}\label{sec:log-lb}

We now prove the matching lower bound to Theorem~\ref{thm:log-nonempty}.

\begin{theorem}[Tight logarithmic internal-query lower bound]\label{thm:dqp-search-lower}
Let $N = 2^n$, $n\ge 1$, and fix an integer $a \ge 1$. Any single-history whole-circuit $\DQP$
algorithm with no classical database queries and at most $T \le n^a$ observed transitions that
decides whether an arbitrary Boolean database $f\colon \{0,1\}^n \to \{0,1\}$ is nonempty with
worst-case error at most $1/3$ simultaneously over all indifferent robust theories (common
threshold) requires
\[
  Q = \Omega_a(n) = \Omega_a(\log N)
\]
internal controlled phase queries. This holds with unlimited finite qubit width, arbitrary
database-independent unitaries, and arbitrary deterministic decoding.
\end{theorem}

The proof proceeds in four stages: (1) a self-contained polynomial support-growth inequality on
Boolean cubes (adapting the support-growth lemma and score-chain analysis of Claude~\cite{Claude26});
(2) an adaptive coordinate-pruning lemma ensuring that low-degree polynomial differences between
distinct empty-database unitaries rarely vanish simultaneously; (3) constructing a sparse random
database distribution $S$ on which distinct empty unitaries stay distinct and every nonzero entry
of an empty unitary rarely vanishes; and (4) combining Kantorovich duality, a Bernstein-type trigonometric derivative bound (proved
elementarily via Cauchy's estimate), and finite prescriptions to couple the empty and marked
histories.

\subsubsection{Polynomial support growth and zeros along a thinned chain}

All polynomials below are real multilinear polynomials on $\{0,1\}^m$. A \emph{monomial} of $P$
means a subset $S\subseteq \{1,\dots,m\}$ with nonzero coefficient in $P$. For $B\subseteq\{0,1\}^m$
and $R\subseteq \{1,\dots,m\}$, write $B^R = \{x\in\{0,1\}^m : \exists S\subseteq R,\; x\oplus S \in B\}$
for the set of points that can reach $B$ by flipping coordinates in $R$, and write $\mu$ for the
uniform probability measure on $\{0,1\}^m$.

\begin{lemma}[Support growth under random coordinate flips~\cite{Claude26}]\label{lem:support-growth}
Let $P\colon \{0,1\}^m \to \R$ be a multilinear polynomial of degree at most $d$, and let
$B = \{x : P(x)\ne 0\}$ be its support. If $R \subseteq \{1,\dots,m\}$ includes each coordinate
independently with probability at most $\eta \in (0,1)$, then
\begin{equation}\label{eq:support-growth}
  \E_R\bigl[\mu(B^R)\bigr] \le \exp\bigl(3 d \eta^{1/3}\bigr)\,\mu(B).
\end{equation}
In particular, if a degree-$h$ polynomial ($h\ge 1$) has $M$ pairwise disjoint degree-$h$
monomials, then its zero fraction satisfies
\begin{equation}\label{eq:disjoint-monomials}
  \mu(P = 0) \le \exp\bigl(3 h \eta^{1/3}\bigr) - 1 + \exp(-M \eta^h).
\end{equation}
\end{lemma}

\begin{proof}
If $\mu(B) = 0$ then $B^R = \emptyset$. Assume $\mu(B) > 0$. Fix $\rho \in (0,1)$, set
$t = (1-\rho)/(1+\rho)$, and for each $A\subseteq \{1,\dots,m\}$ define $w_A = t^{|A|}/(1+t)^m$.
The vectors $v_x \in \R^{2^m}$ with coordinates $(v_x)_A = \sqrt{w_A}(-1)^{\sum_{i\in A}x_i}$ satisfy
$\langle v_x, v_y\rangle = \rho^{\dist_H(x,y)}$ (where $\dist_H$ is Hamming distance). Let $\Pi$
be the orthogonal projector onto $\operatorname{span}\{v_x : x\in B\}$.

For each $j \ge 0$, let $N_j = \sum_{r=0}^j \binom{m}{r}$ count subsets of size at most $j$. The
principal submatrix of $\Pi$ on coordinates $|A| \le j$ has trace at most its rank, which equals
the dimension of the space of restrictions to $B$ of degree-$\le j$ polynomials. Multiplying by
$P$ maps this restriction space injectively into the space of degree-$\le(j+d)$ functions supported
on $B$ (since the kernel consists precisely of functions vanishing on $B$). The orthogonal
projector onto degree-$\le(j+d)$ functions supported on $B$ has diagonal entries $0$ outside $B$
and at most $2^{-m} N_{j+d}$ inside $B$ (by comparison with the full degree-$\le(j+d)$ Fourier
basis), so its trace---and hence the rank---is at most $\mu(B) N_{j+d}$. Writing
$w_A = \sum_{j = |A|}^{\infty} a_j$ with $a_j = (1-t) t^j / (1+t)^m$ (summing to $w_A$ by the
infinite geometric series) gives
\[
  \E_{x\sim\mu}\bigl[\|\Pi v_x\|_2^2\bigr]
  = \sum_A w_A \Pi_{AA}
  = \sum_{j=0}^{\infty} a_j \sum_{|A|\le j} \Pi_{AA}
  \le \mu(B)\sum_{j=0}^{\infty} a_j N_{j+d}.
\]
Reversing the order of summation in $\sum_{j=0}^{\infty} a_j N_{j+d}$ yields
\[
  \sum_{j=0}^{\infty} a_j N_{j+d}
  = \sum_{k=0}^{m} \binom{m}{k} \sum_{j = \max(0,k-d)}^{\infty} a_j
  = \sum_{k=0}^{m} \binom{m}{k} \frac{t^{\max(0,k-d)}}{(1+t)^m}
  \le t^{-d}\sum_{k=0}^{m} \binom{m}{k} \frac{t^k}{(1+t)^m}
  = t^{-d},
\]
so $\E_{x\sim\mu}[\|\Pi v_x\|_2^2] \le \mu(B) t^{-d}$.

Now fix $x\in\{0,1\}^m$ and let $E$ be the event $x\in B^R$, with $\sigma(x) = \Pr_R[E]$. On $E$,
pick a minimal subset $S\subseteq R$ such that $x\oplus S \in B$. Restricting $P$ to the subcube
$x\oplus \{0,1\}^S$ gives a polynomial of degree at most $d$ that is nonzero only at the single
corner $x\oplus S$, forcing $|S| \le d$. Set $S = \emptyset$ outside $E$. The vector
$u = \E_R[\1_E \rho^{-|S|} v_{x\oplus S}]$ lies in the range of $\Pi$ and satisfies
$\langle u, v_x\rangle = \sigma(x)$. Letting $(E', S', R')$ be an independent copy,
\begin{align*}
  \|u\|_2^2
  &= \E\bigl[\1_{E\cap E'} \rho^{-|S|-|S'|+\dist_H(S,S')}\bigr]
   = \E\bigl[\1_{E\cap E'} \rho^{-2|S\cap S'|}\bigr] \\
  &\le \E\bigl[\1_E \rho^{-2|S\cap R'|}\bigr]
   \le \sigma(x)\bigl(1 + \eta(\rho^{-2} - 1)\bigr)^d.
\end{align*}
By Cauchy--Schwarz, $\sigma(x)^2 = \langle u, \Pi v_x\rangle^2 \le \|u\|_2^2 \|\Pi v_x\|_2^2$, so
$\sigma(x) \le \bigl(1 + \eta(\rho^{-2} - 1)\bigr)^d \|\Pi v_x\|_2^2$. Averaging over $x\sim\mu$
and setting $\rho = \tanh(\eta^{1/3})$ (so $t^{-1} = e^{2\eta^{1/3}}$ and
$1 + \eta(\rho^{-2}-1) = 1 + \eta/\sinh^2(\eta^{1/3}) \le 1 + \eta^{1/3} \le e^{\eta^{1/3}}$)
gives~\eqref{eq:support-growth}.

For~\eqref{eq:disjoint-monomials}, take a fresh random set $R \subseteq \{1,\dots,m\}$ including
each coordinate independently with probability \emph{exactly} $\eta$. Whenever $R$ contains all
coordinates of one of the $M$ disjoint degree-$h$ monomials, that monomial survives every
assignment outside $R$, so $B^R = \{0,1\}^m$ (every zero can escape into $B$). The probability
that $R$ misses all $M$ monomials is at most $(1-\eta^h)^M \le e^{-M\eta^h}$, while
$\E[\mu(B^R) - \mu(B)] \le (\exp(3h\eta^{1/3}) - 1)\mu(B)$ by~\eqref{eq:support-growth}; combining
the two gives~\eqref{eq:disjoint-monomials}.
\end{proof}

Next, we adapt the score-and-derivative chain argument of~\cite[Section~5]{Claude26} so that it
tolerates \emph{adaptive coordinate deletions} between thinning steps.

\begin{lemma}[Zeros along a thinned chain with adaptive deletions]\label{lem:chain-zeros}
Start with any finite coordinate set $T_0$. At each step $j = 0,1,\dots,m-1$, form $T_{j+1}$ by
retaining each coordinate of $T_j$ independently with probability $\theta = 1/8$ and then
optionally deleting any further subset of surviving coordinates (chosen adaptively based on the
past and the current thinning, without looking ahead). Let $P$ be a fixed multilinear polynomial of
degree $d \ge 0$ with $P(0) \ne 0$, and write $P_j$ for the restriction of $P$ obtained by setting
all coordinates outside $T_j$ to $0$. Then there is an absolute constant $C_0$ such that
\begin{equation}\label{eq:chain-zeros}
  \sum_{j=0}^{m-1} \E\bigl[\mu(P_j = 0)\bigr] \le C_0 d.
\end{equation}
\end{lemma}

\begin{proof}
The case $d = 0$ is trivial since $P(0) \ne 0$. Assume $d \ge 1$. Extend the chain indefinitely
for $j \ge m$ by independent $\theta$-thinning with no further adaptive deletions, and realize
all thinnings using an infinite array of independent $\mathrm{Bernoulli}(\theta)$ coins for every
site and every step $j \ge 0$. From any set $T_j$, let $U_c^{(j)}$ ($c \ge 0$) be the subset
surviving $c$ subsequent thinnings \emph{ignoring} future adaptive deletions, so $U_0^{(j)} = T_j$.
For every subset $W$, define its \emph{future rank} at step $j$ and the \emph{step-$j$ score} by
\[
  r_j(W) = \min_{c \ge 1}\bigl(|W \cap U_c^{(j)}| + c - 1\bigr), \qquad
  \Phi_j = \max_{S\text{ monomial of }P_j} \bigl(|S| + r_j(S)\bigr).
\]
Every score $\Phi_j$ is an integer in $[0, 2d]$. Shifting the coins by one step shows that if a
monomial $S$ survives into $T_{j+1}$, then $r_j(S) = \min(|S|, 1 + r_{j+1}(S)) \ge r_{j+1}(S)$, so
$(\Phi_j)_{j\ge 0}$ is nonincreasing. Hence, apart from $j = 0$ and the at most $2d$ steps where
$\Phi_j < \Phi_{j-1}$ (which contribute at most $2d + 1$ to the left side
of~\eqref{eq:chain-zeros}), we have $\Phi_j = \Phi_{j-1}$, which forces any score-maximizing
monomial $S$ of $P_j$ to satisfy $r_j(S) = |S| = s$ (where $\Phi_j = 2s$, since
$r_{j-1}(S) = \min(|S|, 1 + r_j(S))$ cannot exceed $r_j(S)$).

Fix such a nonexceptional step $j$ temporarily, write $U_c = U_c^{(j)}$, and for $b \ge 0$ define
\[
  B_b(s) = \bigcup_{\substack{W \subseteq U_{b+1} \\ \forall c \ge b+1,\; |W\cap U_c| + c - 1 \ge s}}
           \supp(\partial_W P_j),
\]
where $\partial_W P_j$ differentiates $P_j$ once in each variable of $W$. At $b = 0$, the
maximizing monomial $S$ qualifies with $W = S$ and has constant nonzero derivative (no strictly
larger monomial contains $S$ by maximality of $\Phi_j$), so $B_0(s)$ is the entire cube
$\{0,1\}^{T_j}$. Once $U_{b+1} = \emptyset$ (which occurs almost surely for large $b$), only
$W = \emptyset$ can qualify when $b \ge s$, giving $B_b(s) = \supp(P_j)$. Setting
$R_b = U_b \setminus U_{b+1}$, we have $B_{b-1}(s) \subseteq B_b(s)^{R_b}$ for every $b \ge 1$
(intersecting a qualifying $W \subseteq U_b$ with $U_{b+1}$ yields a qualifying $W' \subseteq U_{b+1}$,
and $\partial_W P_j$ is an alternating sum of evaluations of $\partial_{W'} P_j$ over flips in
$W\setminus W' \subseteq R_b$). Moreover, every qualifying $W$ at level $b$ satisfies
$|W| \ge s - b$ and $r_j(W) \ge s - b$, so any monomial $S \supseteq W$ of $P_j$ has size at most
$s + b$ (otherwise $|S| + r_j(S) > 2s$); hence every derivative $\partial_W P_j$ in $B_b(s)$ has
degree at most $2b$.

To bound the drop $\mu(B_{b-1}(s)) - \mu(B_b(s))$ without conditioning on the random value $s$,
fix $b \ge 1$ and condition on the past through $T_j$ together with the future undeleted sets
$U_{b+1}, U_{b+2}, \dots$ (leaving the coins determining $R_b$ inside $T_j \setminus U_{b+1}$
random). Let $F$ be the score computed on $U_{b+1}$ with this undeleted future, and let $A$ be the
score computed on $T_j$ after granting survival through $U_1,\dots,U_b$ (replacing them by $T_j$).
Both $F$ and $A$ are measurable with respect to this conditioning, and
\[
  \Phi_{j+b+1} \le F \le \Phi_j \le A \le \Phi_{j-b}
\]
(taking $\Phi_{j-b} = 2d$ when $j < b$): indeed, adaptive deletions only shrink candidate sets
(giving $\Phi_{j+b+1} \le F$), and granting survival for the first $b$ future steps raises the
rank of any $W \subseteq T_j$ to at most $\min(|W|, r_j(W) + b)$, which is at most $r_{j-b}(W)$
because $W$ survived the preceding $b$ actual rounds (giving $A \le \Phi_{j-b}$).
\begin{itemize}
  \item If $A = F = 2s$, then any maximizing monomial $S$ at $U_{b+1}$ has $|S| = s$ and full
  rank there (otherwise its score would strictly increase one step earlier), so $W = S$ qualifies
  at level $b$ with constant nonzero derivative, making $B_b(s)$ the entire cube ($0$ loss).
  \item If $A > F$, let $\mathcal S_b$ be the list of at most $2(A-F)$ integers $s$ with
  $F \le 2s \le A$ for which all derivatives in $B_b(s)$ have degree at most $2b$. On the finite
  cube, each union $B_b(s)$ is the support of a single degree-$\le 2b$ polynomial (a generic real
  linear combination of its defining derivatives). Conditional on $T_j$ and $U_{b+1}$, each site
  of $T_j\setminus U_{b+1}$ belongs to $R_b = U_b\setminus U_{b+1}$ independently with probability
  $\frac{\theta^b(1-\theta)}{1 - \theta^{b+1}} \le 2\theta^b$. By Lemma~\ref{lem:support-growth},
  \[
    \E\Bigl[\sum_{s \in \mathcal S_b} \bigl(\mu(B_b(s)^{R_b}) - \mu(B_b(s))\bigr)\Bigr]
    \le 2(A - F)\Bigl(\exp\bigl(6b (2\theta^b)^{1/3}\bigr) - 1\Bigr).
  \]
\end{itemize}
On every nonexceptional step $j$, telescoping over $b \ge 1$ bounds $\mu(P_j = 0)$ by the sum of
the above drops at the true $s = \Phi_j/2$. Summing over $j = 0,\dots,m-1$ first,
$\sum_{j=0}^{m-1} (A_j - F_j) \le \sum_{j=0}^{m-1} (\Phi_{j-b} - \Phi_{j+b+1}) \le 2d(2b+1)$ by
telescoping (well-defined because the chain is extended past $m$). Since $\theta = 1/8$, the
factor $\exp(6b (2\cdot 8^{-b})^{1/3}) - 1 = O(b 2^{-b})$ is summable against $(2b+1)$ over
$b \ge 1$. Adding the at most $2d + 1$ exceptional steps yields
$\sum_{j=0}^{m-1} \E[\mu(P_j = 0)] \le C_0 d$.
\end{proof}

\subsubsection{Adaptive pruning to avoid unitary coincidences}

We cannot afford a union bound over all $\binom{T}{2}$ pairs of distinct empty-database unitaries
using Lemma~\ref{lem:chain-zeros} alone. Instead, we prune a small set of coordinates before each
thinning step so that any polynomial difference with non-negligible zero fraction is forced to
drop in degree by at least $\lceil\log n\rceil$ after $O(\log n)$ thinning steps.

\begin{lemma}[Adaptive pruning lemma]\label{lem:pruning}
Fix an integer $a \ge 1$, and let $n$ be sufficiently large. Set
$l = \lceil\log n\rceil$, $c = 10(a+1)$, $p = n^{-100c}$, and $\delta = n^{-c}$ (here $p$ is
polynomially tiny relative to $\delta$, so a $p$-random subset barely changes support size yet
still catches any degree drop).
Given any family of at most $n^{2a}$ real multilinear polynomials of degree at most $n$ (each
nonzero at $0$) on a finite coordinate set $U$, one can delete at most $2^{O_a(\log^2 n)}$
coordinates from $U$ so that on the remaining set $U'$, every polynomial $P$ in the family
satisfies the following: if $P|_{U'}$ has current degree $d$ and zero fraction
$\mu(P|_{U'} = 0) \ge \delta$, then on an independent $p$-random subset $R \subseteq U'$, the
restricted polynomial $P|_R$ has degree at most $d - l$ with probability at least $1/2$.
\end{lemma}

\begin{proof}
For a monomial $W$ of $P$, define its \emph{extension degree} in the current coordinate set to be
$\max\{|S\setminus W| : S \supseteq W \text{ is a monomial of } P\}$. For every polynomial $P$ in
the family and every pair of integers $0 \le u, h \le n$, track the probability $q(P,u,h)$ that a
$p$-random subset $R$ contains some monomial $W$ of $P$ of size $u$ whose extension degree (in the
full remaining set) is at least $h$. Under any coordinate deletion, $q(P,u,h)$ is nonincreasing by
coupling $R$. Set
\[
  \eta = n^{-12c}, \qquad M = \lceil n^{3c}\eta^{-l}\rceil, \qquad
  J = n^{10}, \qquad K = J(l+1)^3 M = 2^{O_a(\log^2 n)}.
\]
As long as there exists a subset of at most $K$ coordinates whose deletion decreases some tracked
probability $q(P,u,h)$ by at least $n^{-4}$, delete it. Since there are at most $n^{2a}(n+1)^2$
tracked numbers in $[0,1]$, this process terminates after at most $n^{2a}(n+1)^2 n^4$ deletions,
removing at most $2^{O_a(\log^2 n)}$ coordinates in total. Let $U'$ be the resulting stable set.

Suppose for contradiction that some $P$ in the family has current degree $d$, zero fraction at
least $\delta$, and $\Pr_R[\deg(P|_R) > d - l] > 1/2$. (Notice that when $d < l$, the condition
$\deg(P|_R) > d - l$ holds automatically because $P(0) \ne 0$, so the contradiction below rules
out $\mu(P|_{U'} = 0) \ge \delta$ in that edge case as well.) By averaging over the at most $l$
nonnegative values $u \in \{\max(0, d-l+1),\dots,d\}$, some $u$ occurs as the size of a monomial
inside $R$ with probability at least $1/(2l)$. Among the size-$u$ monomials inside $R$, let
$h \in \{0,\dots,l\}$ be the value most likely to be their \emph{maximum} extension degree in $U'$
(before fixing any coordinates); this event occurs with probability at least $1/(2l(l+1))$. Now
fix \emph{any} subset $H \subseteq U'$ of size at most $K$. Deleting $H$ decreases $q(P,u,h)$ by
less than $n^{-4}$ by stability. Hence with probability at least
$1/(2l(l+1)) - n^{-4} \ge 1/n$, the sample $R$ both attains maximum extension degree $h$ among its
size-$u$ monomials in $U'$ and contains a witnessing monomial $W \subseteq R$ of size $u$ that
still has a degree-$h$ extension completely disjoint from $H$. Because $h$ is the maximum
extension degree of $W$ in $U'$, no larger monomial containing coordinates of $H$ can cancel that
top-degree residual monomial after fixing $H$.

Now draw a uniform point $x \in \{0,1\}^{U'}$ and $J$ independent $p$-random subsets
$R_1,\dots,R_J \subseteq U'$. Expose $R_1,\dots,R_J$ sequentially while revealing bits of $x$
adaptively (letting $H$ be the set of revealed coordinates, maintained at size $|H| \le K$). At
trial $t \in \{1,\dots,J\}$, given $(R_t, H)$, with probability at least $1/n$ we find a witness
$W \subseteq R_t$ of size $u$ whose derivative $\partial_W P$ still has degree $h$ after fixing
the coordinates in $H$ to $x|_H$. We evaluate $\partial_W P(x)$ while exposing few bits of $x$:
while the residual polynomial has degree $r \ge 1$, if it contains $M$ pairwise disjoint
degree-$r$ monomials, halt and declare success (by~\eqref{eq:disjoint-monomials}, the conditional
false-success probability is at most $\exp(3l\eta^{1/3}) - 1 + \exp(-M\eta^l) < \delta/4$);
otherwise take a maximal disjoint family of degree-$r$ monomials (fewer than $M$ of them, so at
most $rM$ coordinates) and reveal their bits in $x$, strictly decreasing the degree. Reaching a
nonzero constant declares success, and reaching $0$ continues to trial $t+1$.

Each trial reveals at most $(l+1)^2 M$ bits of $x$ (so $|H| \le J(l+1)^2 M \le K$ throughout) and,
conditioned on finding a witness $W$, succeeds with probability at least $2^{-h} \ge 2^{-l}$
(fixing all bits outside one degree-$h$ monomial of $\partial_W P$). Whenever $\partial_W P(x)\ne 0$,
some corner of $x \oplus \{0,1\}^W$ lies in $\supp(P)$, so $x$ can reach $\supp(P)$ using flips in
$R_t \subseteq \bigcup_{t=1}^J R_t$. The probability of no declaration across all $J$ trials is at
most $(1 - 2^{-l}/n)^J < \delta/4$, and false declarations add at most $\delta/4$. Thus $x$ reaches
$\supp(P)$ using $R_{\mathrm{tot}} = \bigcup_{t=1}^J R_t$ with probability greater than
$1 - \delta/2$. Yet $R_{\mathrm{tot}}$ includes each coordinate independently with probability at
most $Jp$, so Lemma~\ref{lem:support-growth} bounds the reach probability by
$\exp(3n(Jp)^{1/3})(1 - \delta) < 1 - \delta/2$, a contradiction.
\end{proof}

\subsubsection{Sparse test distribution, Kantorovich transport, and proof of Theorem~\ref{thm:dqp-search-lower}}

\begin{proof}[Proof of Theorem~\ref{thm:dqp-search-lower}]
Let $T \le n^a$ be the number of submitted circuits, with $d_i$ internal queries in circuit $i$
and $\sum_{i=1}^T d_i = Q$ ($1 \le Q \le n$; $Q=0$ trivially fails). Write $U_i(S)$ for the whole
unitary of circuit $i$ on marked set $S \subseteq \{0,1\}^n$, and $V_i = U_i(\emptyset)$. Because
each controlled phase query is affine in the database bits, every entry of $U_i(S)$ is a complex
multilinear polynomial of degree at most $d_i$. Choose a generic real linear functional on
$\C^{D\times D}$ (avoiding finitely many proper hyperplanes) that maps each matrix $U_i(S)$ to a
single real multilinear polynomial $P_i(S)$ of degree at most $d_i$ such that $P_i(S) = P_j(S)$ if
and only if $U_i(S) = U_j(S)$ across all $S \subseteq \{0,1\}^n$.

\paragraph{Step 1: Constructing the test database distribution.}
Set $m = \lfloor n/100\rfloor$ and $b = \lceil 100 c \log n\rceil$ (so $\theta^b \le p = n^{-100c}$).
Draw a uniformly random initial pool of $\lfloor N^{1/5}\rfloor$ addresses, and apply
Lemma~\ref{lem:pruning} to the family $\{P_i - P_{i'} : V_i \ne V_{i'}\}$ (at most $T^2 \le n^{2a}$
polynomials) to obtain $T_0$. For $m + b$ rounds ($j = 0,1,\dots,m+b-1$), form $T_{j+1}$ from
$T_j$ by independently retaining each address with probability $\theta = 1/8$ and then applying
Lemma~\ref{lem:pruning} to the same family. Coupling with the unpruned thinning process (whose
expected surviving size at round $m$ is $\lfloor N^{1/5}\rfloor 8^{-m} \ge 2^{0.17n - 1}$, so a
Chernoff bound keeps it above $2^{0.16n}$ with probability $1 - o(1)$) and subtracting the at most
$(m+1)2^{O_a(\log^2 n)}$ pruned coordinates shows that $|T_j| \ge 2^{n/7}$ for all $j \le m$ with
probability $1 - o(1)$.

Call round $j \in \{0,\dots,m-1\}$ \emph{bad} if some pair $(i,i')$ with $V_i \ne V_{i'}$ has
$\mu((P_i - P_{i'})|_{T_j} = 0) \ge \delta$. By Lemma~\ref{lem:pruning},
at any bad round $j$, the offending difference $P_i - P_{i'}$ drops in degree by at least $l$ by
round $j + b$ with probability at least $1/2$. To charge these drops, define the potential $Z_j$
as the sum over $h = 1,\dots,n$ of (number of distinct degree-$\ge h$ coefficient lists among
$\{P_1|_{T_j},\dots,P_T|_{T_j}\}$ minus $1$). Initially $Z_0 \le \sum_{i=1}^T d_i = Q$ (only
circuits with $d_i \ge h$ can have nonzero degree-$\ge h$ coefficients), and $Z_j$ is
nonincreasing through $j = m + b$. Whenever a pair's difference drops from degree $r$ to at most
$r - l$, their equivalence classes merge at all $l$ levels $r-l+1,\dots,r$, reducing $Z$ by at
least $l$. Therefore
\[
  \frac{l}{2}\sum_{j=0}^{m-1} \Pr[j\text{ is bad}]
  \le \sum_{j=0}^{m-1} \E[Z_j - Z_{j+b}]
  \le b Q.
\]
Draw a uniform round $j \in \{0,\dots,m-1\}$ and a uniformly random subset $S \subseteq T_j$.
Then:
\begin{itemize}
  \item $\Pr[\exists i,i': V_i \ne V_{i'} \text{ and } U_i(S) = U_{i'}(S)] \le \frac{2bQ}{lm} + n^{2a}\delta$;
  \item $S$ is nonempty with probability $1 - o(1)$, and each address $x\in\{0,1\}^n$ belongs to
  $S$ with probability at most $N^{-4/5}$;
  \item by Lemma~\ref{lem:chain-zeros} applied to the polynomial $\Re(U_i(S)_{uv})$ or
  $\Im(U_i(S)_{uv})$ (choosing whichever is nonzero at $S = \emptyset$), every entry $(u,v)$ with
  $(V_i)_{uv} \ne 0$ satisfies
  \begin{equation}\label{eq:entry-vanish}
    \Pr_S\bigl[U_i(S)_{uv} = 0\bigr] \le \frac{C_0 d_i}{m}.
  \end{equation}
\end{itemize}

\paragraph{Step 2: Kantorovich transport bound per cluster.}
Cluster the time steps $\{1,\dots,T\}$ into connected components of the graph joining two steps
that have \emph{identical} empty unitary $V_i = V_{i'}$ and empty pure pre-states within Euclidean
distance $2 N^{-1/10}$ (minimized over global phase). Each cluster has pre-state diameter at most
$\gamma = 2 T N^{-1/10}$. Fix a cluster $C$ with total queries $q = \sum_{i\in C} d_i > 0$, common
empty unitary $V_0$, and representative empty pre-state $\ket{x}$ and post-state $\ket{y} = V_0\ket{x}$
with Born laws $p_c = |x_c|^2$ and $s_b = |y_b|^2$.

For a fixed database $S$, assign each basis label (input or output) a tuple naming its bipartite
support component in $U_i(S)$ for each queried $i\in C$, plus its bipartite component in $V_0$ for
each $i\in C$. Equip tuples with the weighted Hamming distance $d(\cdot,\cdot)$ giving weight $1$
to each queried coordinate and weight $T$ to each empty coordinate, and let $W_C(S)$ be the
minimum expected distance over all couplings of $p$ and $s$. We claim
\begin{equation}\label{eq:cluster-transport}
  \E_S\bigl[W_C(S)\bigr] \le \frac{7 C_0 q}{m}.
\end{equation}
Indeed, by finite linear programming duality (Kantorovich--Rubinstein duality), for each $S$
there is a $1$-Lipschitz function $f_S$ on tuples with values in $\{0,1,\dots,T^2+T\}$
(rounding $f_S$ down after adding a common uniform shift in $[0,1)$ preserves integer-distance
$1$-Lipschitzness and expectation) such that
$W_C(S) = \sum_b s_b f_S(b) - \sum_c p_c f_S(c)$. Set $g = \E_S[f_S]$. For every nonzero entry
$(V_0)_{bc} \ne 0$, the empty component names of $b$ and $c$ coincide, and each queried component
name can disagree only if $U_i(S)_{bc} = 0$. By~\eqref{eq:entry-vanish},
$|g(b) - g(c)| \le C_0 q / m$ whenever $(V_0)_{bc} \ne 0$. Because the test distribution is
rational, choose a common integer denominator $L$ for all values of $g$ and form the trigonometric
polynomial
\[
  H(\theta) = \sum_{b,c} \overline{y_b} (V_0)_{bc} x_c\, e^{i\theta L (g(b) - g(c))}.
\]
Because $V_0$ is unitary, $|H(\theta)| \le 1$ for all $\theta\in\R$; its integer degree $d_H$ is
at most $L C_0 q / m$; and since $V_0^* \ket{y} = \ket{x}$, its derivative at $\theta = 0$ is
$H'(0) = i L \E_S[W_C(S)]$. If $d_H = 0$, then $H$ is constant and $H'(0) = 0$, making
\eqref{eq:cluster-transport} immediate. Otherwise $d_H \ge 1$: multiplying $H$ by $z^{d_H}$
($z = e^{i\theta}$) gives an ordinary polynomial of degree at most $2 d_H$, whose modulus on
$|z| = 1 + 1/(2d_H)$ is at most $e$ by the maximum principle on the reversed polynomial; Cauchy's
derivative estimate at $z=1$ then gives $|H'(0)| \le (2e + 1) d_H < 7 d_H$. Dividing by $L$
establishes~\eqref{eq:cluster-transport}.

\paragraph{Step 3: Realizing the coupled histories.}
For any fixed input vector, the expected Euclidean distance between the empty and $S$-marked
states at any boundary is at most $2Q N^{-2/5}$ (since each address lies in $S$ with probability
at most $N^{-4/5}$). Call a database $S$ \emph{good} if $S\ne\emptyset$, distinct empty unitaries
remain distinct on $S$, and equal $(\rho, U)$ pairs on $S$ occur only within clusters. By Step~1
and Markov's inequality on pre-state drift over all $\binom{T}{2}$ pairs, $S$ fails to be good
with probability at most $2bQ/(lm) + o(1)$.

Fix a good $S$. In every queried cluster $C$, take an optimal coupling $M$ of $(p,s)$ achieving
$W_C(S)$. For each time $i\in C$ and each of the two runs ($\emptyset$ and $S$), with actual Born
marginals $(p',s')$, deterministically trim $M$ to $(p',s')$ by replacing each entry $M_{bc}$ with
$M_{bc}\min(1, p'_c/p_c)\min(1, s'_b/s_b)$ (taking $1$ at zero denominator, which removes mass at
most the marginal total variations from $(p,s)$, averaging to $O(\gamma + Q N^{-2/5})$), delete
all mass crossing the actual bipartite support components of that step, and refill inside each
actual component by its conditional product coupling. This rule is deterministic and assigns
identical joints to equal $(\rho, U)$ pairs within each run; across the empty and marked runs,
the crossing deletions in cluster $C$ sum to at most $2 W_C(S)$.
In clusters with $q = 0$, use conditional product couplings on the unchanged support components,
whose joint difference per step averages to $O(Q N^{-2/5})$ by Lemma~\ref{lem:component-match}.

By the finite-prescription lemma (Lemma~\ref{lem:finite-prescribe}), realize these prescribed
joints separately on the empty and marked runs by indifferent robust theories (permitted under the
common-threshold convention). By Lemma~\ref{lem:history-comparison}, history total variation is at
most the sum of step-by-step joint $\ell_1$ differences. Since every good $S$ is nonempty and must
be distinguished from $\emptyset$ with total variation at least $1/3$, taking expectations over $S$
and summing~\eqref{eq:cluster-transport} over all clusters yields
\[
  \frac{1}{3}
  \le \Pr[S\text{ not good}] + \sum_C 4\E_S[W_C(S)] + O\bigl(T(\gamma + Q N^{-2/5})\bigr)
  \le \frac{2bQ}{lm} + \frac{28 C_0 Q}{m} + o(1).
\]
Since $b/l = O_a(1)$ and $m = \lfloor n/100\rfloor$, this forces $Q = \Omega_a(n)$.
\end{proof}

%% file: sections/qcma.tex
\section{\texorpdfstring{$\QCMA$}{QCMA} and Theory-Dependent Robustness}\label{sec:qcma}

The algorithms of Section~\ref{sec:fourier-np} work under every indifferent theory without ever
invoking robustness. Once the eventual length threshold is allowed to depend on the hidden-variable
theory ($\DQPdep$), polynomial robustness becomes an algorithmic resource: if a quantum circuit is
within super-polynomially small operator norm (in Hilbert-space dimension $D$) of an exact
block-diagonal reflection, then for every fixed robust theory $\mathcal T\in\mathcal H$, the joint
transition matrices of the actual circuit and the ideal block-diagonal circuit are indistinguishable
on all sufficiently long inputs.

In this section we exploit that mechanism to prove $\QCMA \subseteq \DQPdep$ (including promise
$\QCMA$ and classical $\BQP$ processing with logarithmic adaptive and parallel $\QCMA$ queries).
Recall that a promise problem $(L_{\mathrm{yes}}, L_{\mathrm{no}})$ lies in $\QCMA$ if there is a
uniform polynomial-size quantum verifier circuit $V_x$ (over $\Gset{2}$) taking a classical witness
$y\in\{0,1\}^{w(|x|)}$ ($w = \poly(|x|)$) and clean ancillas, such that:
\begin{itemize}
  \item if $x\in L_{\mathrm{yes}}$, there exists $y\in\{0,1\}^w$ accepted with probability at least $2/3$;
  \item if $x\in L_{\mathrm{no}}$, every $y\in\{0,1\}^w$ is accepted with probability at most $1/3$.
\end{itemize}
On yes-instances, non-optimal witnesses may have arbitrary acceptance probabilities in $[0,1]$.

\begin{theorem}[$\QCMA$ in theory-dependent $\DQP$]\label{thm:qcma-in-dqp}
Every promise problem in $\QCMA$ belongs to $\DQPdep$ (with the same promise convention).
More generally, for total languages,
\[
  \Pcls^{\BQP,\,\QCMA[O(\log n)]} \subseteq \DQPdep,
\]
and the inclusion still holds when the outer deterministic polynomial-time machine may also issue
one final parallel batch of polynomially many $\QCMA$ queries (depending on all prior answers)
followed by polynomially many adaptive $\BQP$ queries.

Moreover, for every fixed constant $c > 1$ and dimension threshold $D_0 \ge 2$, the controller can
be chosen with a \emph{common} length threshold over the subfamily of theories satisfying the
quantitative continuity estimate that for all $D \ge D_0$, input perturbations of maximum-entry
norm at most $2^{-(1+\log_2 D)^c}$ change joint entries by at most $D^{-4}$. (For every fixed
$c > 1$ and every polynomial-Lipschitz theory $\mathcal T$, there exists $D_0(\mathcal T, c)$
beyond which this estimate holds; in particular, the subfamily is nonempty for sufficiently large
$D_0$, as witnessed by the default repair theory of Lemma~\ref{lem:threshold-repair}.)
\end{theorem}

The proof has four ingredients: (1) space-efficient amplitude amplification so that the verification
error falls below every inverse polynomial in the \emph{total Hilbert-space dimension} $D$ of the
history (which ordinary parallel repetition cannot achieve because it grows the qubit count
linearly with the exponent); (2) acceptance-band isolation following Aharonov, Ben-Or, Brand\~ao,
and Sattath~\cite{AharonovBBS22} to isolate a strong witness without retaining ambiguous ones;
(3) a conjugated-swap embedding that converts closeness on the clean-workspace subspace into
closeness of the \emph{full} $D\times D$ unitary; and (4) applying robustness to compare against
the exact Fourier-line reflection of Lemma~\ref{lem:fourier-line}.

\subsection{Space-efficient amplification and acceptance-band isolation}\label{sec:qcma-amp}

We first build a narrow-workspace amplifier in the spirit of Fefferman, Kobayashi, Lin, Morimae,
and Nishimura~\cite{FeffermanKLMN16}.

\begin{lemma}[Narrow-workspace error reduction]\label{lem:narrow-amp}
Let $V$ be a polynomial-size quantum verifier over $\Gset{2}$ taking a classical witness $y$ and
clean ancillas, and let $0 \le l < u \le 1$ be rationals with $u - l \ge 1/\poly(n)$. For every
integer $k \ge 1$ supplied in unary, there is a uniform quantum circuit $A_k$ over $\Gset{2}$ (leaving
$y$ read-only) of size $2^{O(k)}\poly(n)$ and logical width $\poly(n) + O(k)$ (plus reusable clean
ancillas for multi-controlled gates, uncomputed at every interface) such that on every witness $y$:
\begin{itemize}
  \item if $V$ accepts $y$ with probability at least $u$, then $A_k$ accepts $y$ with probability
  at least $1 - 2^{-8\cdot 2^k}$;
  \item if $V$ accepts $y$ with probability at most $l$, then $A_k$ accepts $y$ with probability
  at most $2^{-8\cdot 2^k}$.
\end{itemize}
\end{lemma}

\begin{proof}
First build a base circuit $A_0$ by running $\lceil 20/(u-l)^2\rceil$ independent copies of $V$ on
the same read-only witness $y$ (using $\CNOT$ copies of $y$ as needed) and testing whether the
fraction of accepting runs exceeds $(l+u)/2$. By Hoeffding's inequality, $A_0$ has error at most
$e^{-10} < 2^{-8}$ whenever the acceptance probability of $V$ on $y$ lies outside $(l,u)$.

Next, given any unitary test $A$ on clean work with acceptance probability $p$ (marked on an output
qubit with projector $\Pi$), we construct a test $\mathcal{P}(A)$ with acceptance probability $p^4$
using only two additional persistent flag qubits ($f_1, f_2$) plus the output qubit:
\begin{enumerate}
  \item Apply $A$, copy the negation of the output bit into a fresh flag qubit $f_1$, and apply
  $A^*$ to the original work registers. On the all-zero state of the work registers and $f_1$, the
  resulting amplitude is $\bra{0}A^*\Pi A\ket{0} = p$.
  \item Record in a second fresh flag qubit $f_2$ whether any of the work registers or $f_1$ is
  nonzero, then repeat step~(1) on the same work registers and $f_1$. Accept if all work
  registers, $f_1$, and $f_2$ are zero (implemented via a reversible multi-controlled gate whose
  scratch qubits are immediately uncomputed).
\end{enumerate}
Because $f_2 = 0$ selects precisely the intermediate all-zero component, the amplitude of the
all-zero accepting configuration is $p^2$, so $\mathcal{P}(A)$ accepts with probability $p^4$.

Define one amplification round $\mathcal{E}(A)$ by applying $\mathcal{P}$, complementing the
answer bit, applying $\mathcal{P}$ again, and complementing again. The new acceptance probability is
$1 - (1 - p^4)^4$. For any $e \in [0, 2^{-8}]$, if $p \le e$ then
$1 - (1 - p^4)^4 \le 4p^4 \le 256 e^4$, and if $p \ge 1 - e$ then
$(1 - p^4)^4 \le (4e)^4 = 256 e^4$. Since $256 (2^{-8\cdot 2^r})^4 = 2^{8 - 32\cdot 2^r} \le 2^{-8\cdot 2^{r+1}}$
for every $r \ge 0$, iterating $\mathcal{E}$ for $k$ rounds starting from $A_0$ yields error at
most $2^{-8\cdot 2^k}$. Each round increases the circuit size by a constant factor plus polynomial
overhead for zero tests, and adds only $O(1)$ persistent logical qubits (the ancillas of the
multi-controlled zero tests are returned to $\ket{0}$ after each call and reused).
\end{proof}

To isolate a single accepting witness despite arbitrary intermediate acceptance probabilities, we
subdivide the gap into $w+1$ narrow bands, following~\cite{AharonovBBS22}.

\begin{lemma}[Acceptance-band isolation]\label{lem:band-iso}
Let $V$ be a $\QCMA$ verifier on witness length $w \ge 1$ (padding a zero-length witness with one
ignored bit), and partition $[2/5, 3/5]$ into $w+1$ adjacent equal intervals $I_r = [l_r, u_r]$
($r = 1,\dots,w+1$) of width $1/(5(w+1))$. On every yes-instance, there exist an interval
$I_r = [l_r, u_r]$ and a scale $j \in \{1,\dots,w+1\}$ such that a uniformly random $\F_2$-affine
map $h\colon \{0,1\}^w \to \{0,1\}^j$ satisfies the following event---which we call a \emph{good
hash}---with probability at least $1/16$:
\begin{quote}
  exactly one witness $y \in h^{-1}(0^j)$ has acceptance probability at least $u_r$, and every
  other witness $y' \in h^{-1}(0^j)\setminus\{y\}$ has acceptance probability strictly below $l_r$.
\end{quote}
On every no-instance, every witness has acceptance probability strictly below $l_r$ for every $r$.
\end{lemma}

\begin{proof}
For each $r \in \{1,\dots,w+1\}$, let $H_r$ be the set of witnesses with acceptance probability at
least $u_r$, and let $C_r$ be the set of witnesses with acceptance probability at least $l_r$.
Since $H_1 \supseteq C_2 \supseteq H_2 \supseteq \dots \supseteq C_{w+1} \supseteq H_{w+1}$ and
$|H_{w+1}| \ge 1$ on a yes-instance (because $u_{w+1} = 3/5 < 2/3$), if $|C_r| > 2|H_r|$ held for
every $r$, then $|C_1| > 2^{w+1}$, impossible since there are only $2^w$ witnesses. Hence some $r$
satisfies $|H_r| \ge 1$ and $|C_r| \le 2|H_r|$.

For that $r$, set $j = \lceil\log_2 |C_r|\rceil + 1 \in \{1,\dots,w+1\}$. By pairwise independence
of $h$, for each $y \in H_r$, the probability that $h(y) = 0^j$ and $h(y') \ne 0^j$ for all
$y' \in C_r\setminus\{y\}$ is at least $2^{-j}(1 - (|C_r|-1)2^{-j})$. Summing over $y \in H_r$
gives at least $|H_r| 2^{-j}(1 - |C_r| 2^{-j}) \ge \frac{|C_r|}{2} 2^{-j}(1 - |C_r| 2^{-j}) \ge 1/16$,
since $|C_r| 2^{-j} \in (1/4, 1/2]$.
\end{proof}

\subsection{From clean-subspace closeness to whole-unitary closeness}\label{sec:qcma-swap}

Fix a $\QCMA$ instance $x$, an interval $I_r = [l_r, u_r]$, a hash scale $j \in \{1,\dots,w+1\}$,
and an amplification depth $k = O(\log n)$ (so $A_k$ from Lemma~\ref{lem:narrow-amp} has polynomial
size, error $e = 2^{-8\cdot 2^k}$, and logical width $P_0(n) + O(k)$). Choose a binary field $F$ of
order $q = 2^m$ with $m \ge w + 7$ a power of two, an embedding $\iota\colon \{0,1\}^w \to E \subset F$,
and $128$ tags $d_1,\dots,d_{128} \in F$ in pairwise disjoint cosets of $E$.

In the Fourier-line reflection circuit for a tag $d$, a read-only hash seed register $S$ is
prepared uniformly in the preceding circuit; inside the reflection circuit $A_d$ itself, at each
valid frequency $(u,v)$ with $u\ne 0$, $v/u + d \in E$, and $h_S(\iota^{-1}(v/u+d)) = 0^j$, we
replace the exact phase oracle by running $A_k$ on witness $y = \iota^{-1}(v/u+d)$, applying
$Z = T^4$ to the answer bit, and applying $A_k^*$. Write $A_d$ for this entire reflection circuit
(including the surrounding $Z$ gates, Fourier transforms, origin negation, and clean address
uncomputation), and let $W$ denote the full workspace register, including all clean ancillas used
for gate synthesis in controlled-$A_d$ below. Let $E_0$ denote the isometry embedding the
(seed, data) registers into the full physical Hilbert space with $W = 0^W$.

For each hash $s$ that is \emph{good} for $(I_r,j)$ with unique high witness $y^*_s$, let $U_{d,s}$
be the exact Fourier-line reflection (Lemma~\ref{lem:fourier-line}) on the singleton $\{y^*_s\}$
with tag $d$; on a no-instance, let $U_{d,s}$ be the empty reflection ($P_{f,d} = \ketbra{\omega}{\omega}$,
independent of $d$) for every hash $s$. Because $A_k$ has acceptance error at most $e$ on every
retained witness in a good hash (or every witness on a no-instance), on each frequency the phase
mismatch has vector norm at most $2\sqrt{e}$. By orthogonality of distinct frequencies and
block-diagonality in $S$, on the subspace spanned by good hashes (all hashes on a no-instance),
\begin{equation}\label{eq:clean-approx}
  \|A_d E_0 - E_0 U_d\|_\op \le 2\sqrt{e}.
\end{equation}

The estimate~\eqref{eq:clean-approx} controls only the clean-workspace subspace, whereas robustness
measures distance across the \emph{entire} unitary matrix (including dirty workspace). We lift
clean-subspace closeness to whole-unitary closeness by conjugating a clean-subspace swap.

\begin{lemma}[Conjugated-swap embedding]\label{lem:swap-embed}
Adjoin a single sector qubit $b_{\mathrm{sec}}$, and let $O_0 = \ket{0}\otimes E_0$,
$O_1 = \ket{1}\otimes E_0$, and $J_d = \ket{1}\otimes (A_d E_0)$ be the isometries embedding
(seed, data) into the physical Hilbert space (so $O_0^* J_d = 0$). Let $R_{\mathrm{swap}}$ be the
unitary that swaps $\ket{0}\ket{s,a,b}\ket{0^W}$ with $\ket{1}\ket{s,a,b}\ket{0^W}$ and acts as
the identity on all dirty workspace states ($W \ne 0^W$, including all dirty gate-synthesis
scratch). Let $B_d$ be a polynomial-size circuit over $\Gset{2}$ that executes $A_d$ controlled on
$b_{\mathrm{sec}} = 1$ using clean synthesis scratch inside $W$, so that $B_d O_0 = O_0$ and
$B_d O_1 = J_d$ (with no requirement on dirty synthesis scratch). Then the physical circuit
\[
  W_d = B_d R_{\mathrm{swap}} B_d^*
\]
is implementable in polynomial size over $\Gset{2}$ and satisfies, identically on the entire
physical Hilbert space,
\[
  W_d = I - (O_0 - J_d)(O_0 - J_d)^*.
\]
In particular, $W_d O_0 = J_d$. Moreover, defining an ideal unitary
$W'_d = I - (O_0 - J'_d)(O_0 - J'_d)^*$ by replacing $A_d E_0$ with $E_0 U_d$ on the good hash
sectors (all hash sectors on a no-instance) and keeping $A_d E_0$ on all other hash sectors yields:
\begin{enumerate}
  \item $\|W_d - W'_d\|_\op \le 6\sqrt{e}$;
  \item $W'_d$ is block diagonal in the hash $s$, and on every good hash $s$ with unique high
  witness $y^*_s$ (slope $z^* = d + \iota(y^*_s)$), $W'_d$ preserves the partition of all basis
  labels in sector $s$ into the fibers of $a + z^* b$ (grouping both sector bits and all workspace
  inside each fiber);
  \item on a no-instance, the \emph{full} $D\times D$ unitary $W'_d$ is identical across all
  $128$ tags $d \in \{d_1,\dots,d_{128}\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $R_{\mathrm{swap}} = I - (O_0 - O_1)(O_0 - O_1)^*$, conjugating by the unitary $B_d$ gives
\[
  W_d = B_d R_{\mathrm{swap}} B_d^*
      = I - (B_d O_0 - B_d O_1)(B_d O_0 - B_d O_1)^*
      = I - (O_0 - J_d)(O_0 - J_d)^*
\]
on the entire physical Hilbert space, using only $B_d O_0 = O_0$ and $B_d O_1 = J_d$ (any action
of $B_d$ on dirty synthesis scratch cancels identically because $R_{\mathrm{swap}}$ is the identity
on the orthogonal complement of $\operatorname{im}(O_0)\oplus\operatorname{im}(O_1)$).

To implement $R_{\mathrm{swap}}$ over $\Gset{2}$ with exact identity on dirty workspace, we flip
$b_{\mathrm{sec}}$ controlled on $W = 0^W$, using a single borrowed data bit (temporarily
modifying it during the gate sequence and restoring its original value at completion): to toggle a
target by the AND of two disjoint control groups $G_1,G_2$ using a borrowed qubit $u$, toggle $u$
by $\mathrm{AND}(G_1)$, toggle the target by $u \wedge \mathrm{AND}(G_2)$, and repeat both steps
(so any initial value of $u$ cancels). Splitting the controls recursively into two roughly equal
halves and borrowing an unused control from the opposite half produces a polynomial-size $\Gset{2}$
circuit with no extra workspace. For $B_d$, each gate of $A_d$ controlled on $b_{\mathrm{sec}} = 1$
uses clean scratch inside $W$: controlled $T$ computes the AND into clean scratch, applies $T$, and
uncomputes; controlled $H$ conjugates controlled $Z$ on its target via
$H = R_y(\pi/4) Z R_y(-\pi/4)$, where up to global phase (which cancels between $R_y(\pi/4)$ and
$R_y(-\pi/4)$) the rotation $R_y(\pi/4)$ is a Clifford conjugate of $T$ over $\Gset{1}$. Thus both
$B_d$ and $W_d$ have polynomial size over $\Gset{2}$, and $B_d O_0 = O_0$, $B_d O_1 = J_d$.

Because $J'_d$ differs from $J_d$ only on orthogonal hash sectors where~\eqref{eq:clean-approx}
holds, $\|J_d - J'_d\|_\op \le 2\sqrt{e}$. Since $\|O_0 - J_d\|_\op = \|O_0 - J'_d\|_\op = \sqrt 2$,
we obtain
\[
  \|W_d - W'_d\|_\op
  \le \|(O_0 - J_d)(J_d - J'_d)^*\|_\op + \|(J_d - J'_d)(O_0 - J'_d)^*\|_\op
  \le 2\sqrt 2 \cdot 2\sqrt{e} < 6\sqrt{e}.
\]
For (2), on a good hash $s$ with slope $z^*$, both $O_0$ and $J'_d$ intertwine the projector onto
each fiber of $a + z^* b$ on the data register with the projector onto all labels carrying hash $s$
and that fiber; hence $W'_d = I - (O_0 - J'_d)(O_0 - J'_d)^*$ commutes with those fiber projectors.
For (3), on a no-instance $J'_d = \ket{1}\otimes (E_0 U_{\emptyset})$ is identical for every tag
$d$, so $W'_d$ is completely independent of $d$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:qcma-in-dqp}}\label{sec:qcma-proof}

\begin{proof}[Proof of Theorem~\ref{thm:qcma-in-dqp}]
We prove the simulation for a uniform polynomial list of $M = \poly(n)$ promise-$\QCMA$ tests on
input $x\in\{0,1\}^n$, requiring simultaneous correctness on every test satisfying its promise.

Fix a common width $m_{\mathrm{tot}} \ge n$ (padded with idle qubits if needed) for all trials, and
set $D = 2^{m_{\mathrm{tot}}}$. Because all circuits reuse the same wires across trials,
Lemma~\ref{lem:narrow-amp} gives $m_{\mathrm{tot}} \le P(n) + O(k)$ for a fixed polynomial $P$
independent of the amplification depth $k$. Given a constant $c > 1$ (take $c = 2$ for
$\DQPdep$), choose $k = O(\log(n+2))$ large enough that for all sufficiently large $n$,
\[
  6\sqrt{e} = 6 \cdot 2^{-4\cdot 2^k} \le 2^{-(1 + m_{\mathrm{tot}})^{c+1}}.
\]
Since $(1 + \log_2 D)^{c+1}$ dominates $a\log_2 D + \log_2 b$ for every fixed polynomial $s(D) = b D^a$,
for every fixed indifferent robust theory $\mathcal T \in \mathcal H$ there is a length threshold
$n_0(\mathcal T)$ such that for all $n \ge n_0(\mathcal T)$ and every trial unitary $W_d$,
$\|W_d - W'_d\|_{\max} \le \|W_d - W'_d\|_\op \le 6\sqrt{e}$ implies
\[
  \bigl\|J_{\mathcal T}(\rho_0, W_d) - J_{\mathcal T}(\rho_0, W'_d)\bigr\|_{\max} \le D^{-4},
\]
where $\rho_0$ is the common prepared state $\ket{0}\otimes (\text{uniform } S)\otimes\ket{\psi_0}\otimes\ket{0^W}$.
Summing over all $D^2$ entries shows that the probability of \emph{any} event on the boundary pair
differs between $W_d$ and $W'_d$ by at most $D^{-2}$. (For the quantitative subfamily in the
theorem statement, the threshold is common across the subfamily.)

Each trial for a test, interval $I_r$, scale $j$, and tag $d \in \{d_1,\dots,d_{128}\}$ runs three
circuits: prepare $\rho_0$, apply $W_d$, and invert both circuits together to reset all qubits to
$\ket{0}$ (making all trials mutually independent by Lemma~\ref{lem:basic-history}(3)). Call a
trial a \emph{hit} if the boundary labels $(a,b)$ and $(a',b')$ across $W_d$ satisfy
$\ell(b+b') = 1$ and $(a+a')/(b+b') \in d + E$.
\begin{itemize}
  \item \emph{Yes-instance:} By Lemma~\ref{lem:band-iso}, some $(I_r,j)$ has good-hash probability
  at least $1/16$. Under the ideal unitary $W'_d$, Lemma~\ref{lem:swap-embed}(2), Born marginal
  transport, and indifference guarantee a hit on every good hash (since $W'_d O_0 = J'_d$ shifts
  the distinguished bit from $0$ to $1$ and preserves the slope fiber). Hence under the actual
  unitary $W_d$, for this $(I_r,j)$ every tag $d_1,\dots,d_{128}$ has hit probability at least
  $1/16 - D^{-2}$.
  \item \emph{No-instance:} By Lemma~\ref{lem:swap-embed}(3), for every $(I_r,j)$, the ideal
  unitary $W'_d$ is identical across all $128$ tags. By Lemma~\ref{lem:basic-history}(4), the
  ideal ratios $(a+a')/(b+b')$ share one common distribution across all $128$ disjoint cosets
  $d_i + E$, so some tag has ideal hit probability at most $1/128$, and hence actual hit
  probability at most $1/128 + D^{-2}$.
\end{itemize}
Repeat every combination of (test, interval $I_r$, scale $j$, tag $d_i$) a total of
$R = \lceil 10^5 \ln(20 N_{\mathrm{freq}})\rceil$ times, where $N_{\mathrm{freq}} = \poly(n)$ is
the total number of combinations. By Hoeffding's inequality and a union bound, every empirical hit
frequency lies within $1/128$ of its true probability with probability at least $9/10$. The
controller declares a test to be a yes-instance if and only if for some $(I_r,j)$, every one of
the $128$ tags has empirical hit frequency at least $1/32$. For large $n$ (so $D^{-2} < 1/256$),
all promised tests are answered correctly simultaneously with probability at least $9/10$.

Finally, to prove the oracle-access extension for total languages, unroll the $O(\log n)$ adaptive
$\QCMA$ queries into a polynomial-size binary tree of decision paths, and pad the final parallel
$\QCMA$ batch at every leaf to a predetermined polynomial maximum size $B_{\max}(n)$ using dummy
no-instances. At each tree node (and each of the $B_{\max}(n)$ batch positions), computing the
query string along a candidate path uses polynomially many adaptive $\BQP$ calls; amplifying every
$\BQP$ call to error at most $1/(100\cdot(\text{total calls}+1))$, deferring measurements, and
amplifying the underlying $\QCMA$ verifier itself to error at most $1/100$ before composing it
with the query generator yields a single $\QCMA$ verifier (completeness at least
$(1-1/100)^2 > 2/3$, soundness at most $2/100 < 1/3$ on the true path) that generates the query
string and checks a witness for it. For each tree leaf (if $B_{\max}(n) = 0$, the leaf requires
only a single post-batch $\BQP$ test with empty witness) and each integer
$s \in \{0,\dots,B_{\max}(n)\}$, define one additional $\QCMA$ test that guesses $s$ distinct
batch positions together with their witnesses, verifies each of the $s$ witnesses using an
amplified $\QCMA$ verifier with error at most $1/(100(B_{\max}(n)+1))$ (composed with the
amplified query generator, so all $s$ verifications jointly succeed with error at most $2/100$ on
valid witnesses), and simulates the amplified post-batch $\BQP$ computation declaring exactly
those $s$ positions to be yes-answers. At the true count $s^*$ of yes-answers in the batch (on the
true path), any wrong $s^*$-subset contains a no-instance and fails with probability at least
$1 - 2/100$, so the test at $s^*$ has the required $\QCMA$ gap (no promise is needed on off-path
branches or for $s \ne s^*$). Evaluating all polynomially many $\QCMA$ tests simultaneously in one
$\DQPdep$ history (constructed using the outer input length $n$ so one threshold $n_0(\mathcal T)$
covers every test), the controller follows the answered path to a leaf, counts the yes-answers
$s^*$ in its padded batch, and outputs the answer of the corresponding leaf test.
\end{proof}

%% file: sections/random_oracle.tex
\section{The Random-Oracle Frontier of Whole-Circuit \texorpdfstring{$\DQP$}{DQP}}\label{sec:random-oracle}

Theorem~\ref{thm:np-in-dqp} established that whole-circuit $\DQP$ contains $\NP^O$ and
$\Pcls^{O,\NP^O[O(\log n)]}$ for every oracle $O$. A natural question is how much further
whole-circuit histories reach: can they simulate $\Pcls^{\NP}$, the second level of the polynomial
hierarchy, $\ParityP$, or $\PP$? We show that relative to a uniformly random Boolean oracle $O$,
the answer is no---even under the stronger theory-dependent threshold convention $\DQPdep$---and
that $O(\log n)$ adaptive $\NP$ queries is an exact threshold.

\begin{theorem}[Simultaneous random-oracle frontier for $\DQPdep$]\label{thm:random-oracle}
Let $O\colon \{0,1\}^* \to \{0,1\}$ consist of independent fair coin flips. With probability $1$
over $O$, there exists a \emph{single} indifferent robust hidden-variable theory $\mathcal T_O \in \mathcal H$
(satisfying generalized indifference and polynomial Lipschitz continuity uniformly across all
dimensions) that simultaneously defeats every polynomial-time whole-circuit $\DQP^O$ controller on
every one of the following languages:
\begin{enumerate}
  \item \emph{Parity} ($\ParityP^O \cap \Pcls^{\PP^O}$):
  $L_{\oplus}^O = \{1^n : \sum_{z\in\{0,1\}^n} O(z) \equiv 1 \pmod 2\}$.
  \item \emph{Strict majority} ($\PP^O$):
  $L_{\mathrm{maj}}^O = \{x : \sum_{y\in\{0,1\}^{|x|}} O(xy) > 2^{|x|}/2\}$.
  \item \emph{Missing row} ($\Sigma_2^{\Pcls,O}$): for $n\ge 2$, $N=2^n$, and
  $m = N\lfloor n\sum_{j=1}^n 2^{-j}/j\rfloor$, the unary language $L_{\mathrm{row}}^O$ of
  strings $1^n$ for which an $N\times m$ array of $n$-bit cells in $O$ (addressed by $1^n 0$
  followed by row, cell, and bit indices) has some row containing no all-ones cell.
  \item \emph{Adaptive $\NP$ budgets:} for every polynomially bounded nonnegative integer budget
  $q(n)$ computable in polynomial time on unary input $1^n$ with $q(n)/\log(n+2)$ unbounded, a
  language $L_q^O \in \Pcls^{O,\NP^O[q(n)]}$.
\end{enumerate}
Consequently, almost surely over $O$,
\[
  \PP^O \not\subseteq \DQPdep^O, \qquad
  \ParityP^O \not\subseteq \DQPdep^O, \qquad
  \Sigma_2^{\Pcls,O} \not\subseteq \DQPdep^O,
\]
and simultaneously for every polynomially bounded nonnegative integer budget $q(n)$ computable in
polynomial time on unary input $1^n$,
\[
  \Pcls^{O,\NP^O[q(n)]} \subseteq \DQPdep^O
  \quad\Longleftrightarrow\quad
  q(n) = O(\log(n+2)).
\]
\end{theorem}

The positive direction $q(n) = O(\log(n+2))$ already holds for every oracle under $\DQPcom$ by
Theorem~\ref{thm:np-in-dqp}(1). To prove the negative direction with a \emph{single} theory across
infinitely many dimensions, we combine the dimension-uniform clustered prescription of
Lemma~\ref{lem:dim-uniform-prescribe} (in bipartite partition mode with fixed dimension-only
parameters $\tau(D) = D^{-3}$ and $\omega(D) = D^{-3}/4$, which guarantees one globally uniform
polynomial Lipschitz bound across all dimensions) with a general \emph{sparse-change chain} lemma
that handles all four language families under one mechanism.

\subsection{A general lower bound for sparse-change chains}\label{sec:sparse-chain}

Consider a fixed clocked $\DQP^O$ controller at input length $n$ ($N = 2^n$), with polynomial
bounds $C, T, Q, w$ on its classical oracle reads, history transitions, quantum table queries, and
qubits. Fix all oracle bits outside a designated table of bits whose addresses have length at
least $n$. Suppose $X_1,\dots,X_K$ is a sequence of $K = 2^{o(n)}$ random tables adapted to a
filtration $(\mathcal F_j)_{j=1}^K$ such that:
\begin{itemize}
  \item conditional on $\mathcal F_j$, every individual table bit changes between $X_j$ and
  $X_{j+1}$ with probability at most $c/N$ (for a constant $c > 0$);
  \item there are $L = n^{\omega(1)}$ fixed disjoint consecutive pairs $(a_1, a_1+1), \dots,
  (a_L, a_L+1)$ ordered by time ($a_1 < a_2 < \dots < a_L$) and known at time $0$ (measurable with
  respect to initial auxiliary data) whose target language answers are opposite within each pair.
\end{itemize}
Fix any choices of dimension-uniform bipartite partition-mode rules from
Lemma~\ref{lem:dim-uniform-prescribe} (with the fixed parameters $\tau(D) = D^{-3}$ and
$\omega(D) = D^{-3}/4$) in all dimensions strictly below $N$. Call a table realization $X$
\emph{bad} if there exists an extension by Lemma~\ref{lem:dim-uniform-prescribe} (with those same
common parameters $\tau(D) = D^{-3}$ and $\omega(D) = D^{-3}/4$) in dimensions $D \ge N$ under
which the controller decides $X$ with probability strictly less than $2/3$.

\begin{lemma}[Sparse-change chain lemma]\label{lem:sparse-chain}
In the setting above, if we select a uniformly random designated pair $(a_r, a_r+1)$ and a
uniformly random endpoint $X \in \{X_{a_r}, X_{a_r+1}\}$, then
\[
  \Pr[X \text{ is bad}] \ge \frac{1}{2} - o(1),
\]
uniformly over the fixed exterior oracle bits and the rules fixed in dimensions below $N$.
\end{lemma}

\begin{proof}
Freeze the submitted circuit list at the leaf reached by the controller's pre-history classical
reads on $X_1$ (padding with ignored identities to $T \ge 1$). Because each table bit changes with
conditional probability at most $c/N$ per step, a union bound over the at most $C$ pre-read sites
and $K$ steps shows that the pre-read path ever changes across the chain with probability at most
$C K c / N = o(1)$. On the frozen list, if its Hilbert-space dimension satisfies $D < N$, then the
circuit cannot address any bit of the table (whose addresses have length at least $n$), so a
single history from the already-fixed rule works identically on all $X_j$ and the classical
decoder analysis in Step~3 applies immediately with one segment. Assume henceforth that $D \ge N$.

Write $U_s^j$ for the $s$-th whole circuit unitary on table $X_j$. For any unit vector $\ket{\xi}$
measurable with respect to $\mathcal F_j$, telescoping the $Q$ queries of circuit $s$ and charging
each query at most twice the square root of the pre-query probability mass on changed table bits
yields
\begin{equation}\label{eq:chain-step}
  \Bigl(\E\bigl[\|(U_s^{j+1} - U_s^j)\ket{\xi}\|_2^2 \mid \mathcal F_j\bigr]\Bigr)^{1/2}
  \le 2Q\sqrt{c/N} =: \eps.
\end{equation}
The same bound applies to prefixes of circuits, so the maximum Euclidean state drift $\Delta$ at
any boundary across the entire chain from the initial-table states satisfies
$\E[\Delta] \le K(T+1)\eps$, and every Born marginal moves by at most $2\Delta$ in $\ell_1$.

\paragraph{Step 1: Segmenting the chain into stable operator clusters.}
Independently of the chain, draw a random clustering threshold $\theta_{\mathrm{cl}}$ uniformly
from $[\lambda, 2\lambda]$, where $\lambda = N^{-1/5}$. At each table $X_j$, form the graph on
$\{1,\dots,T\}$ joining steps $s,t$ with $\|U_s^j - U_t^j\|_\op \le \theta_{\mathrm{cl}}$.
Between $X_j$ and $X_{j+1}$, testing $U_s^{j+1} - U_t^{j+1}$ on a maximizing unit vector for
$U_s^j - U_t^j$ shows that the expected positive decrease in operator distance is at most $2\eps$;
integrating over the independent threshold $\theta_{\mathrm{cl}}$ shows that an edge is added at
some step and pair with probability at most $2 K T^2 \eps / \lambda = o(1)$. Outside this event,
the cluster graph can only \emph{lose} edges, so the chain partitions into at most $T^2 + 1$
maximal consecutive segments of constant cluster graph. Within each segment, every connected
cluster $B$ has operator diameter at most $2T\lambda$, while distinct clusters are separated by
more than $\lambda > D^{-1} \ge 4\omega(D)$.

For each segment $[a,b]$ and each cluster $B$ of that segment, partition the $2D$ bipartite basis
labels by the tuple of their bipartite component names at threshold $\tau = D^{-3}$ across all
unitaries $U_t^j$ with $a \le j \le b$ and $t \in B$. For each table $X_j$ in $[a,b]$, prescribe
this common partition for every cluster $B$ via Lemma~\ref{lem:dim-uniform-prescribe} (using the
common parameters $\tau(D) = D^{-3}$ and $\omega(D) = D^{-3}/4$; different tables may receive
different extensions at this stage).

\paragraph{Step 2: Approximate commutation bounds the unmatched mass.}
Fix a segment $[a,b]$, a cluster $B$, a step $s\in B$, and the initial-table pre- and post-states
$\ket{\psi}, \ket{\phi}$ for step $s$. Independently of the chain and $\theta_{\mathrm{cl}}$,
assign every $(j,t) \in [a,b]\times B$ an independent uniform sign $\pm 1$ to each $\tau$-component
of $U_t^j$, forming diagonal sign matrices $F_c^{j,t}$ (on columns) and $F_r^{j,t}$ (on rows).
Since only entries of modulus below $\tau$ cross $\tau$-components,
$\|U_t^j F_c^{j,t} - F_r^{j,t} U_t^j\|_\op \le 2 D \tau$, and since
$\|U_s^j - U_t^j\|_\op \le 2T\lambda$, the triangle inequality gives
\[
  \|U_s^j F_c^{j,t} - F_r^{j,t} U_s^j\|_\op \le 2 D\tau + 4 T\lambda.
\]
Let $A_j$ and $D_j$ be the products of $F_c^{r,t}$ and $F_r^{r,t}$ over all $r \in \{a,\dots,j\}$
and $t \in B$. Starting from $\|U_s^a\ket{\psi} - \ket{\phi}\|_2 \le 2\Delta$ and commuting each
table's sign factors through $U_s^r$ before stepping from $U_s^r$ to $U_s^{r+1}$ gives
\[
  \|U_s^b A_b\ket{\psi} - D_b\ket{\phi}\|_2
  \le 2\Delta + K T (2 D\tau + 4 T\lambda)
    + \sum_{j=a}^{b-1} \|(U_s^{j+1} - U_s^j) A_j \ket{\psi}\|_2.
\]
By orthogonality of distinct sign products, the root-mean-square over the random signs of the left
side equals $\bigl(\sum_g \|U_s^b P_g\ket{\psi} - R_g\ket{\phi}\|_2^2\bigr)^{1/2}$, where $P_g, R_g$
project onto the columns and rows of tuple $g$, which dominates half the $\ell_1$ discrepancy
between the incoming and outgoing tuple masses. To keep every sign factor adapted to the filtration
$\widetilde{\mathcal F}_j$ obtained by enlarging $\mathcal F_j$ with the independent sign
randomness and independent threshold $\theta_{\mathrm{cl}}$, bound this by running the same product
for every deterministic start $a$ and step $s$ using the cluster of $s$ at time $a$; then
$A_j\ket{\psi}$ is $\widetilde{\mathcal F}_j$-measurable (and the future table transition from $j$
to $j+1$ is independent of the added randomness), so~\eqref{eq:chain-step} and Jensen's inequality
bound the expected root-mean-square of each term by $\eps$. Summing over all $(a,s)$ bounds the
expected maximum tuple discrepancy across the entire chain by
$2\E[\Delta] + K T(2D\tau + 4T\lambda) + K^2 T\eps = o(1/T)$ (since $D\tau = D^{-2} \le N^{-2}$
and $K = 2^{o(n)}$).

Consequently, within every segment, the prescribed joint matrices of any two tables differ in
$\ell_1$ by at most $O(\Delta)$ plus twice this unmatched mass (by Lemma~\ref{lem:component-match}).
By Lemma~\ref{lem:history-comparison}, letting $\delta_{\mathrm{seg}}$ be the maximum total
variation distance between the prescribed history distributions $P_j$ and $P_{j'}$ of any two
tables $X_j, X_{j'}$ in the same segment, we have $\E[\delta_{\mathrm{seg}}] = o(1)$.

\paragraph{Step 3: Short message prediction bounds classical post-reads.}
For a realization of the chain and $\theta_{\mathrm{cl}}$ (on the good event $\mathcal G$ of no
graph additions and no pre-read changes), let $\sigma(j)$ denote the first index of the segment
containing $j$, and let $p_j \in [0,1]$ be the controller's true acceptance probability on $X_j$
under its prescribed history $P_j$. Sample a random message $M$ of polynomial bit length
$m_0 = \poly(n)$ encoding the at most $T^2$ segment boundaries together with \emph{one} independent
history drawn from $P_{\sigma(j)}$ for each segment (using a fixed dummy message outside
$\mathcal G$). Let $D(X_j, M) \in \{0,1\}$ be the deterministic classical post-processing decision
on table $X_j$ when supplied the segment history specified by $M$ (with clocked defaults on invalid
encodings), and set
\[
  \widetilde p_j = \E_{M \mid \text{chain},\,\theta_{\mathrm{cl}}}\bigl[D(X_j, M)\bigr].
\]
On $\mathcal G$, the history passed to $D(X_j, M)$ has law $P_{\sigma(j)}$, which lies within total
variation $\delta_{\mathrm{seg}}$ of $P_j$; hence $|p_j - \widetilde p_j| \le \delta_{\mathrm{seg}}$
for every $j$. Whenever a designated pair $(a_r, a_r+1)$ lies in the same segment, the triangle
inequality yields
\begin{equation}\label{eq:msg-expect}
  |p_{a_r} - p_{a_r+1}|
  \le 2\delta_{\mathrm{seg}}
    + \E_{M \mid \text{chain},\,\theta_{\mathrm{cl}}}\bigl[\,|D(X_{a_r}, M) - D(X_{a_r+1}, M)|\,\bigr].
\end{equation}

Now consider any \emph{fixed} string $M' \in \{0,1\}^{m_0}$. At each earlier designated endpoint
$a_r$, running the classical decoder on $X_{a_r}$ with the history specified by $M'$ determines a
set of at most $C$ read addresses measurable with respect to $\mathcal F_{a_r}$, which intersects
the bits changing between $X_{a_r}$ and $X_{a_r+1}$ with conditional probability at most $C c / N$.
By iterated conditioning along the time-ordered pairs $(a_1, a_1+1), \dots, (a_L, a_L+1)$, the
probability that \emph{some} message $M'\in\{0,1\}^{m_0}$ hits a changing bit on at least
$r_0 = \lceil\sqrt{L}\rceil$ designated pairs is at most
\[
  2^{m_0}\binom{L}{r_0}\left(\frac{Cc}{N}\right)^{r_0} = o(1),
\]
because $m_0 = \poly(n)$, $\log L = o(n)$, and $r_0 = n^{\omega(1)}$. On the complement of this
bad-hit event and on $\mathcal G$, \emph{every} message $M$ (and hence the sampled message $M$
with probability $1$) satisfies $D(X_{a_r}, M) = D(X_{a_r+1}, M)$ on all but at most $T^2 + r_0 = o(L)$
designated pairs (at most $T^2$ split by a segment boundary and at most $r_0$ suffering a hit).
Averaging~\eqref{eq:msg-expect} over a uniform designated pair $(a_r, a_r+1)$ and then taking
expectation over the chain and $\theta_{\mathrm{cl}}$ (charging exceptional events at cost $1$)
gives $\E|p_{a_r} - p_{a_r+1}| = o(1)$. Because the two endpoints have opposite answers, if neither
endpoint were bad we would have $|p_{a_r} - p_{a_r+1}| \ge 1/3$. Thus a uniform designated endpoint
is bad with probability at least $1/2 - o(1)$.
\end{proof}

\subsection{Instantiating the four chains and building one single theory}\label{sec:four-chains}

We now instantiate Lemma~\ref{lem:sparse-chain} for each of the four language families and assemble
a single theory $\mathcal T_O \in \mathcal H$ via countable diagonalization.

\paragraph{Parity, strict majority, and missing row.}
For each of the first three languages, construct a chain of length $K = 2\lceil 2^{\sqrt n}\rceil$
with $L = \lceil 2^{\sqrt n}\rceil$ disjoint designated pairs $(1,2), (3,4), \dots$:
\begin{itemize}
  \item \emph{Parity ($L_\oplus^O$):} Start at a uniformly random $N$-bit table and flip one
  uniformly random bit at each step. Every marginal is uniform, every bit flips with conditional
  probability $1/N$, and adjacent tables have opposite parities.
  \item \emph{Strict majority ($L_{\mathrm{maj}}^O$):} On a fixed $x\in\{0,1\}^n$, start at a
  uniformly random $N$-bit table of Hamming weight $N/2$, and alternate flipping a uniform $0$ to
  $1$ and a uniform $1$ to $0$. Every marginal is uniform on weight $N/2$ or $N/2 + 1$, every bit
  changes with conditional probability at most $2/N$, and adjacent tables have opposite answers.
  \item \emph{Missing row ($L_{\mathrm{row}}^O$):} Start from a uniformly random $N\times m$ array
  of $n$-bit cells conditioned on having no empty row (where a cell is marked if it is $1^n$).
  Alternate deleting all marks from a uniformly random row (replacing each marked cell by an
  independent uniform non-mark) and refilling that empty row by marking an independent
  $\mathrm{Bernoulli}(1/N)$ subset of its cells conditioned on being nonempty. Because
  $\sum_{j=1}^n 2^{-j}/j = \ln 2 - O(2^{-n}/n)$, the choice
  $m = N\lfloor n\sum_{j=1}^n 2^{-j}/j\rfloor$ satisfies $m/N = n\ln 2 + O(1)$, so each row is
  empty with probability $(1 - 1/N)^m = \Theta(1/N)$ and the expected number of empty rows is
  $\Theta(1)$. Hence both the zero-empty-row and one-empty-row events have probability bounded
  below by a positive constant under the uniform oracle, each bit changes with conditional
  probability at most $2/N$, and the marginals alternate between the uniform oracle conditioned on
  zero and on one empty row.
\end{itemize}

\paragraph{Adaptive $\NP$ budgets ($L_q^O$).}
Given a polynomially bounded nonnegative integer budget $q(n)$ computable in polynomial time on
unary input $1^n$ with $q(n)/\log(n+2)$ unbounded, set $k = n^8$, $\ell = \lceil\log(k+1)\rceil$,
and for $n \ge 3$ with $q(n) \ge 1$ set
\[
  h = \min\Bigl\{\bigl\lfloor\sqrt{\lfloor\log n\rfloor}\bigr\rfloor,\;
                 \lfloor(q(n)-1)/\ell\rfloor\Bigr\}
\]
(defining $L_q^O$ to reject whenever $n < 3$ or $q(n) = 0$, using zero queries). For $n\ge 3$ and
$x\in\{0,1\}^n$, define a depth-$h$ \emph{occupancy tree} in $O$ (addressed by $1^n 0 x$ followed
by row, cell, and bit indices), where each row has $N$ cells of $n$ bits and is \emph{occupied}
if some cell is $1^n$. Under the uniform oracle, rows are occupied independently with probability
$p_0 = 1 - (1-1/N)^N \in (1/2, 2/3)$ for all $n \ge 3$ (since $(1-1/N)^N$ increases monotonically
from $(7/8)^8 > 1/3$ at $N = 8$ toward $e^{-1} < 1/2$). A depth-$0$ tree returns the occupancy of one row; a
depth-$i$ tree has $k$ root rows and $k+1$ disjoint child subtrees of depth $i-1$, and returns the
value of the child indexed by the number of occupied root rows. By binary search over the root
occupancy count at each level (testing whether at least $t$ root rows are occupied with one $\NP^O$
query), $L_q^O$ is decided in $\Pcls^{O,\NP^O[h\ell + 1]} \subseteq \Pcls^{O,\NP^O[q(n)]}$.

\begin{lemma}[Occupancy-tree sparse-change chain]\label{lem:occ-tree}
Along any subsequence of lengths $n \ge 3$ with $h = h(n) \to \infty$, for every sufficiently large
$n$ there exists a sparse-change chain of bit tables for the depth-$h$ occupancy tree on a fixed
$x \in \{0,1\}^n$ with $K = 2 L_h = 2^{o(n)}$, $L = L_h = n^{\omega(1)}$ designated disjoint
consecutive opposite-answer pairs, conditional bit-change probability at most $2/N$ per step, and
such that the $L^2$ norm (relative to the uniform bit oracle) of the density of a uniform
designated endpoint is $n^{o(1)}$.
\end{lemma}

\begin{proof}
We construct by recursion on depth $i = 0,1,\dots,h$ a coordinatewise nondecreasing chain of
occupancy-bit vectors with $L_i \in [(n/6)^i, n^i]$ designated disjoint consecutive pairs of
opposite tree answers (keeping only the subsequence of $2 L_i$ designated endpoints after each
step), such that for \emph{each} of the two endpoint positions (earlier and later) of a uniform
designated pair, the $L^2$ norm of its density relative to the product $\mathrm{Bernoulli}(p_0)$
occupancy measure is at most $B_i = 4 A^i$ for an absolute constant $A \ge 2$.

At depth $i = 0$, take the single pair $(0,1)$ with $L_0 = 1$. Since $p_0 \in (1/2, 2/3)$, the
earlier endpoint $0$ and later endpoint $1$ have densities with $L^2$ norms $(1-p_0)^{-1/2} < 2$
and $p_0^{-1/2} < 2$, both at most $B_0 = 4$.

For the inductive step from $i-1$ to $i \ge 1$, put $L = L_{i-1}$ and $u_0 = \lceil L/4\rceil$
(note that at $i = 1$, $L = 1$ and $u_0 = 1$). Let $r = n^4$, and choose $r$ consecutive root
occupancy counts centered within $1$ of $k p_0$. By Stirling's approximation (since $k = n^8$ and
$r = \sqrt{k}$), each count $c$ in this central window has binomial probability $p_c \ge c_0 / r$
for an absolute constant $c_0 > 0$. Sweep the root occupancy count upward across these $r$ window
counts via prefixes of a single uniformly random permutation of the $k$ root rows. Independently
activate each of the $r$ window children with probability $\alpha = n^{-3}$ (leaving all inactive
and non-window children at independent ordinary occupancy). For each active child, draw an
independent depth-$(i-1)$ chain, select a uniform pair among its first $u_0$ designated pairs and
a uniform pair among its last $u_0$ designated pairs, hold the child at the earlier endpoint of
the first choice before its root count is reached, traverse to the later endpoint of the second
choice while the root count equals that child's index, and hold it at that later endpoint
thereafter (at $i = 1$, $u_0 = 1$ simply holds the child at $0$ before its count and steps to $1$
at its count). Thus the combined occupancy chain is coordinatewise nondecreasing.

Condition on the event $\mathcal E_{\ge b}$ that at least $b = \lfloor n/2\rfloor$ window children
are activated; since the number of activations is $\mathrm{Binomial}(r, \alpha)$ with mean $n$ and
variance at most $n$, we have $\Pr[\mathcal E_{\ge b}] \ge 1/2$ for all sufficiently large $n$. In
each of the first $b$ active children, designate pairs $u_0$ through $L - u_0 + 1$ inclusive (all
of which are traversed and flip the tree output), and extract the subsequence of these
$2 L_i$ designated endpoints, where
\[
  L_i = b(L - 2u_0 + 2)
\]
(giving $L_1 = b$ at $i = 1$, and $L/2 \le L - 2u_0 + 2 \le L$ for all $L \ge 1$, so
$(n/6)^i \le L_i \le n^i$ by induction).

To bound the density $L^2$ norm of a uniform designated earlier (or later) endpoint at depth $i$,
fix a window count $c$ (corresponding to child $c$) and consider the sub-probability measure
$\nu_c$ of sampling an endpoint that lies in child $c$ under $\mathcal E_{\ge b}$. Because
$\Pr[\mathcal E_{\ge b}] \ge 1/2$ and each of the first $b$ active children receives conditional
sampling weight $1/b$, dropping $\mathcal E_{\ge b}$ and the requirement that $c$ is among the
first $b$ active children (retaining only that child $c$ is activated, which has probability
$\alpha$) dominates $\nu_c$ \emph{pointwise} as a measure:
\begin{equation}\label{eq:occ-dom}
  \nu_c \le \frac{2\alpha}{b}\, \mu_c^{\mathrm{ind}},
\end{equation}
where $\mu_c^{\mathrm{ind}}$ is the \emph{unconditioned} product law in which the root rows are
uniform of occupancy count $c$, child $c$ is drawn from a uniform designated middle earlier (or
later) endpoint of a depth-$(i-1)$ chain, every other window sibling $c' \ne c$ is
\emph{independently} held at its active start/end with probability $\alpha$ and ordinary occupancy
with probability $1-\alpha$, and all non-window children are ordinary.

We now bound the $L^2$ norm of the density of $\mu_c^{\mathrm{ind}}$ relative to the ordinary
occupancy law conditioned on root count $c$. Because all children are mutually independent under
$\mu_c^{\mathrm{ind}}$, the density factors across children:
\begin{itemize}
  \item For the active child $c$, the $L - 2u_0 + 2 \ge L/2$ designated middle pairs are a subset
  of at least half of all $L$ pairs at depth $i-1$, so its earlier (or later) endpoint density is
  pointwise at most twice that of a uniform depth-$(i-1)$ earlier (or later) endpoint, giving $L^2$
  norm at most $2 B_{i-1}$.
  \item For each held sibling $c' \ne c$, selecting a uniform pair among the first (or last) $u_0$
  pairs has earlier (or later) endpoint density $f_{\mathrm{held}}$ pointwise at most
  $(L/u_0) \le 4$ times the uniform depth-$(i-1)$ earlier (or later) endpoint density, so
  $\|f_{\mathrm{held}}\|_{L^2} \le 4 B_{i-1}$. Writing the sibling's mixture density as
  $1 + \alpha(f_{\mathrm{held}} - 1)$ (whose second term has mean $0$ and is orthogonal to $1$)
  gives squared $L^2$ norm
  \[
    \bigl\|1 + \alpha(f_{\mathrm{held}} - 1)\bigr\|_{L^2}^2
    = 1 + \alpha^2 \|f_{\mathrm{held}} - 1\|_{L^2}^2
    \le 1 + 16\alpha^2 B_{i-1}^2.
  \]
  Multiplying over the $r - 1$ independent window siblings gives squared $L^2$ norm at most
  $(1 + 16\alpha^2 B_{i-1}^2)^r \le \exp(16 r\alpha^2 B_{i-1}^2) \le 4$ (hence $L^2$ norm at most
  $2$) for large $n$, because $r\alpha^2 = n^{-2}$ while $B_{i-1} = 4 A^{i-1} = n^{o(1)}$ (as
  $h \le \sqrt{\log n}$).
\end{itemize}
Thus the density of $\mu_c^{\mathrm{ind}}$ conditioned on root count $c$ has $L^2$ norm at most
$4 B_{i-1}$. By~\eqref{eq:occ-dom}, dividing by the count probability $p_c \ge c_0/r$ and using
$2\alpha/b \le 6/r$ (for large $n$), the conditional $L^2$ norm of the global endpoint density on
root-count slice $c$ is at most $\frac{6/r}{c_0/r}\cdot 4 B_{i-1} = (24/c_0) B_{i-1}$. Because
the root-count slices are disjoint and their ordinary probabilities sum to at most $1$, averaging
the squared conditional norms proves the induction for $A = \max(2, 24/c_0)$.

Finally, reveal the extracted monotone occupancy chain of length $K = 2 L_h$ at time $0$, filling
every cell initially with an independent uniform non-mark. Whenever a row first becomes occupied
(including at the start), independently mark a $\mathrm{Bernoulli}(1/N)$ subset of its $N$ cells
conditioned on being nonempty, leaving all marks in place thereafter. Because future subsets are
unrevealed until a row turns from $0$ to $1$, each bit changes with conditional probability at most
$2/N$ per step; and conditional on any endpoint occupancy vector, the cell filling has the exact
conditional distribution of the uniform oracle, preserving the density $L^2$ norm bound
$B_h = 4 A^h = n^{o(1)}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:random-oracle}]
For the unary languages $L_\oplus^O$ and $L_{\mathrm{row}}^O$, the marginal of a uniform
designated endpoint is either exactly uniform ($L_\oplus^O$) or a $50/50$ mixture of the uniform
oracle conditioned on zero and on one empty row ($L_{\mathrm{row}}^O$), both of which have density
relative to the uniform oracle bounded by an absolute constant. Hence Lemma~\ref{lem:sparse-chain}
directly implies that under a uniform random oracle slice (for any fixed exterior bits and
low-dimension rules), the slice is bad with probability bounded below by a positive constant
$c_* > 0$.

For $L_{\mathrm{maj}}^O$ and $L_q^O$ (using Lemma~\ref{lem:occ-tree}), select a uniformly random
input $x\in\{0,1\}^n$, give $x$'s table the uniform-endpoint chain law, and leave the other
$2^n - 1$ tables independent and uniform. By Lemma~\ref{lem:sparse-chain}, some input
$x\in\{0,1\}^n$ is bad with probability at least $1/2 - o(1)$. Forgetting $x$, the density of this
joint distribution relative to the uniform oracle is the average of $2^n$ independent mean-$1$
densities, each having second moment at most $O(\sqrt N)$ (for majority, by the central binomial
coefficient) or $B_h^2 = n^{o(1)}$ (for the occupancy tree). Hence the variance of the average
density is $O(2^{-n}\sqrt N) = o(1)$, so its total variation distance from the uniform oracle is
$o(1)$ by Cauchy--Schwarz. Therefore, under the true uniform oracle slice, some input
$x\in\{0,1\}^n$ is bad with probability bounded below by a positive constant, uniformly in exterior
bits and low-dimension rules.

Enumerate all pairs consisting of a clocked $\DQP$ controller and one of the listed languages
(including every eligible computable budget $q$) in a countable list in which every pair appears
infinitely often. Fix deterministic rapidly increasing stage lengths $n_1 < n_2 < \dots$ so that
at stage $k$, $n_k$ exceeds all previously exposed oracle address lengths and qubit bounds, and
satisfies the asymptotic bounds for the $k$-th pair (with tree depth $h \ge j$ on the $j$-th visit
to a budget $q$). At stage $k$:
\begin{enumerate}
  \item Fill all previously unassigned dimensions below $2^{n_k}$ with the bipartite default rule
  of Lemma~\ref{lem:dim-uniform-prescribe} (using $\tau(D) = D^{-3}$ and $\omega(D) = D^{-3}/4$).
  \item Expose the random oracle bits up to the maximum address length reachable by the controller
  and the current table.
  \item If a bad input $x$ exists at length $n_k$ (which occurs with conditional probability at
  least $c_* > 0$ given the entire past), fix a witnessing extension from
  Lemma~\ref{lem:dim-uniform-prescribe} (with the same common parameters $\tau(D) = D^{-3}$ and
  $\omega(D) = D^{-3}/4$) through the maximum dimension reachable by the controller; otherwise fill
  those dimensions with defaults.
\end{enumerate}
Because all choices across dimensions use Lemma~\ref{lem:dim-uniform-prescribe} in bipartite
partition mode with the fixed dimension-only parameters $\tau(D) = D^{-3}$ and
$\omega(D) = D^{-3}/4$, the assembled theory $\mathcal T_O$ satisfies generalized indifference and
a single uniform polynomial Lipschitz bound across all dimensions, hence belongs to $\mathcal H$.
Moreover, every later stage preserves every previously witnessed failure (including failures in
small dimensions). For each controller--language pair and every starting visit index $m \ge 1$, the
probability of avoiding a witnessed failure on the first $J$ visits starting from visit $m$ is at
most $(1 - c_*)^J$, whose limit as $J\to\infty$ is $0$. Taking a countable intersection over all
pairs and all $m \ge 1$ shows that with probability $1$ over $O$, $\mathcal T_O$ defeats every
controller on every listed language at infinitely many lengths.
\end{proof}

%% file: sections/open.tex
\section{Open Problems}\label{sec:open}

Our results determine much of the structural and black-box picture for quantum hidden-variable
histories, while sharpening several open questions.

\begin{enumerate}
  \item \emph{Do the two quantifier conventions coincide?} We proved
  $\DQPcom \subseteq \BPP^{\PP}$ (Theorem~\ref{thm:dqp-com-upper}) and
  $\QCMA \subseteq \DQPdep \subseteq \BPP^{\Sigma_2^{\Pcls,\PP}}$
  (Theorems~\ref{thm:dqp-dep-upper} and~\ref{thm:qcma-in-dqp}). Does $\DQPcom = \DQPdep$? Even
  more concretely, can $\DQPdep \subseteq \BPP^{\PP}$ be proved without the stable-support
  hypothesis of Theorem~\ref{thm:dqp-dep-upper}, or can $\QCMA \subseteq \DQPcom$ be proved?

  \item \emph{Does robustness matter under theory-dependent thresholds?} Under common thresholds,
  Proposition~\ref{prop:robust-redundant} shows that omitting the robustness axiom leaves
  $\DQPcom$ unchanged. Does omitting robustness change $\DQPdep$, or is $\QCMA$ already contained in
  whole-circuit $\DQP$ without robustness?

  \item \emph{Stronger unrelativized inclusions in $\DQP$.} We showed
  $\BP\cdot\Pcls_{\parallel}^{\NP} \subseteq \DQPcom$ and $\QCMA \subseteq \DQPdep$, while
  Theorem~\ref{thm:random-oracle} rules out relativizing proofs of $\Pcls^{\NP} \subseteq \DQPdep$,
  $\Sigma_2^{\Pcls} \subseteq \DQPdep$, $\ParityP \subseteq \DQPdep$, or $\PP \subseteq \DQPdep$.
  Does $\QMA \subseteq \DQPdep$ or $\QSZK \subseteq \DQP$ (where $\QSZK$ is quantum statistical
  zero knowledge) hold unconditionally?

  \item \emph{Tighter counting upper bounds.} Can $\DQPcom \subseteq \BPP^{\PP}$ or
  $\CDQP \subseteq \BPP^{\PP}$ be derandomized to $\Pcls^{\PP}$, or improved (necessarily by
  non-relativizing methods, since $\SZK^O \not\subseteq \PP^O$~\cite{BoulandCHTV19}) to $\PP$?

  \item \emph{Unrelativized collapses among $\PDQP$, $\CDQP$, and $\DQP$.} We established
  $\PDQP \subseteq \CDQP \subseteq \DQPcom$ and proved that both inclusions are strict relative to
  an oracle (Theorem~\ref{thm:oracle-hierarchy}). Can any of these inclusions be separated
  under plausible complexity assumptions, or shown to collapse unconditionally?

  \item \emph{Theory-dependent search lower bounds.} Our $\Omega(\log N)$ internal-query lower
  bound for arbitrary nonemptiness (Theorem~\ref{thm:dqp-search-lower}) and our $\Omega(N)$
  one-query transition lower bound (Theorem~\ref{thm:one-query-lb}) use finite prescriptions and
  therefore apply to common-threshold histories. Do the same bounds hold when the eventual
  correctness threshold may depend on the hidden-variable theory?
\end{enumerate}

%% file: sections/appendix.tex
\section{Near-Quadratic Time and Linear Width for Whole-Circuit Search}\label{app:arith}

Section~\ref{sec:fourier-np} implemented one-query exact singleton recovery, two-query zero-or-one
recovery, and $O(n)$-query arbitrary nonemptiness in polynomial time using a power-of-two tower of
binary fields. Here we refine the field arithmetic to obtain linear quantum width $O(n)$ and
near-quadratic total time $O(n^2 \log n \log\log n)$ for arbitrary nonemptiness (and
$O(n \log n \log\log n)$ total time for unique and zero-or-one recovery), where total time counts
deterministic circuit generation (including explicit wire lists), all elementary gates over
$\Gset{2}$ and controlled phase queries, reading the history, and classical decoding on a word RAM
with $\Theta(\log(n+2))$-bit words.

The construction combines a ternary cyclotomic tower of binary fields (following Sch\"onhage's
characteristic-two polynomial multiplication method~\cite{Schonhage77}; see also Harvey and van der
Hoeven~\cite{HarveyH19}) with a transpose-phase multiplication recursion that pays for each
recursive pointwise product only once (cf.\ Kahanamoku-Meyer and Yao~\cite{KahanamokuMeyerY24} for
phase-based quantum integer multiplication).

\begin{theorem}[Linear-width, near-quadratic-time DQP search]\label{thm:fast-search}
Let $N = 2^n$, $n\ge 1$, $L = \log_2(n+2)$, and $B = L\log_2(2+L)$. In whole-circuit $\DQP$ with
no classical queries, under every indifferent theory:
\begin{enumerate}
  \item Exact singleton recovery (one query) and bounded-error zero-or-one recovery (two queries,
  error at most $1/4$) run in $O(n B)$ total time, $O(n)$ qubits, and circuit depth
  $O(L^{1+\log_2 3})$.
  \item Arbitrary-set nonemptiness (error at most $1/4$) runs in $O(n^2 B)$ total time, $O(n)$
  qubits, and $O(n)$ internal queries.
\end{enumerate}
\end{theorem}

\subsection{Cyclotomic binary fields and Sch\"onhage factorization}

For $j \ge 0$, set $t = 3^j$ and consider the quotient ring
\[
  K_t = \F_2[X]/(X^{2t} + X^t + 1), \qquad x = X \bmod (X^{2t} + X^t + 1).
\]
We verify that $K_t$ is a field of order $2^{2t}$. Any root $\zeta$ of $X^{2t}+X^t+1$ satisfies
$\zeta^{3t} = 1$ with $\zeta^t \ne 1$, so $\zeta$ has multiplicative order $3t$. For every integer
$h \ge 1$, the $3$-adic valuation satisfies $v_3(4^h - 1) = 1 + v_3(h)$ (cubing an integer
congruent to $1 \pmod 3$ increases its $3$-adic distance from $1$ by one, while raising to a power
coprime to $3$ preserves it). Hence the multiplicative order of $2$ modulo $3t = 3^{j+1}$ is $2t$,
so the Frobenius orbit $\{\zeta^{2^r} : 0 \le r < 2t\}$ has size $2t$ and $X^{2t}+X^t+1$ is
irreducible over $\F_2$. When $s \mid t$, the subfield $K_s \subseteq K_t$ is generated by
$x^{t/s}$, so subfield embedding and extraction are strided coordinate operations.

Represent elements of $K_t$ in the power basis $1, x, \dots, x^{2t-1}$. Multiplication by any
power $x^r$ and any Frobenius map $a \mapsto a^{2^h}$ permute exponents modulo $3t$ and then fold
$x^{2t+i} \mapsto x^i + x^{t+i}$ ($0\le i < t$). Both these $\F_2$-linear maps and their inverses
have bounded row and column weights (at most $3$). Any such sparse $\F_2$-linear map $M$ can be
added into a separate register ($v \gets v \oplus Mu$) in $O(t)$ CNOT gates and $O(1)$ depth by
greedily edge-coloring the bounded-degree bipartite graph of $M$; when $M$ is invertible with
sparse inverse, it acts in place with a clean buffer of width $2t$ by computing $Mu$, swapping,
and clearing the old register via $M^{-1}$. The same bounds hold for the binary transpose $M^{\mathsf T}$.

For $j \ge 2$, set $s = 3^{\lceil j/2\rceil}$ and $k = t/s$, so $3 \mid k$ and $2ks = 2t$. We
factor multiplication in $K_t$ into $2k$ pointwise multiplications in $K_s$:
\[
  ab = R\bigl((Ea)_i (Eb)_i : 1 \le i \le 2k\bigr),
\]
where $E = V J$ and $R = W V^{-1}$ are $\F_2$-linear maps constructed as follows.
\begin{itemize}
  \item \emph{Padding $J$:} split $a\in K_t$ into $2k$ consecutive chunks of $s$ bits, each padded
  with $s$ high zeros to form an element of $K_s$ (with generator $z$), viewed as a polynomial of
  degree less than $2k$ in $Y$ over $K_s$ modulo $Y^{2k} + Y^k + 1$.
  \item \emph{Evaluation $V$:} put $\eta = z^{s/k} \in K_s$ (of order $3k$) and $\omega = \eta^k$
  (satisfying $\omega^2 + \omega + 1 = 0$). Reduce modulo $Y^k + \omega^e$ ($e = 1,2$) by mapping
  each pair $(A_i, A_{i+k})$ to $(A_i + \omega A_{i+k}, A_i + \omega^2 A_{i+k})$, which is sparse
  and invertible since $\omega + \omega^2 = 1$. On branch $e$, twist coefficient $i$ by $\eta^{ei}$
  and run a radix-$3$ Fourier transform of length $k$ at powers of the primitive $k$-th root
  $\eta^3$, recursively splitting indices modulo $3$. Each length-$3$ butterfly uses only bounded
  sums of monomial shifts in $K_s$, so $V$, $V^{-1}$, and their binary transposes act in place in
  $O(t(j+1))$ gates, $O(j+1)$ depth, and $O(t)$ qubits.
  \item \emph{Folding $W$:} after pointwise products in $K_s$ and interpolation $V^{-1}$, each
  coefficient is an $\F_2$-sum of products of degree-$<s$ chunks, so it has degree at most $2s-2$
  in $z$ (no wraparound modulo $z^{2s}+z^s+1$). Substituting $z \mapsto X$ and $Y \mapsto X^s$ and
  reducing modulo $X^{2t}+X^t+1$ yields $ab$; adjacent shifted chunks overlap at most twice, so $W$
  and $W^{\mathsf T}$ are sparse.
\end{itemize}

\subsection{Transpose-phase multiplication and inversion}

Rather than computing recursive products into ancillas and uncomputing them (which would quadruple
the recursive work), we implement the trilinear phase
\[
  \ket{a,b,d} \longmapsto (-1)^{d\cdot (ab)}\ket{a,b,d}
\]
for $a,b,d \in K_t$, where $\cdot$ is the binary dot product in power coordinates. For $j < 2$,
expand the constant-size bilinear formula directly using controlled-controlled-$Z$ gates (Hadamards
around a Toffoli target). For $j \ge 2$, compute into fresh arrays
\[
  A = Ea, \qquad B = Eb, \qquad C = (V^{-1})^{\mathsf T} W^{\mathsf T} d,
\]
apply one recursive phase on each triple $(A_i, B_i, C_i) \in K_s^3$ ($i=1,\dots,2k$), and then
reverse only the linear maps producing $A,B,C$. Because
\[
  \sum_{i=1}^{2k} C_i \cdot (A_i B_i)
  = \bigl(W^{\mathsf T} d\bigr) \cdot V^{-1}\bigl((A_i B_i)_i\bigr)
  = d \cdot R\bigl((Ea)_i(Eb)_i\bigr) = d \cdot (ab),
\]
the phases sum to $(-1)^{d\cdot(ab)}$ while all scratch arrays return cleanly to $\ket{0}$ with
only \emph{one} recursive call per child. Conjugating the $d$-register by $H^{\otimes 2t}$ before
and after this phase gate computes $\ket{a,b,d}\mapsto \ket{a,b,d\oplus ab}$ cleanly.

Running the $2k$ children in three equal batches (possible since $3 \mid k$) bounds the active
child width per batch by $2t/3$, so geometric summation keeps total workspace $O(t)$. Writing
$F(j)$ for gate count divided by $t$ and $D(j)$ for circuit depth, we obtain
\[
  F(j) \le 2 F(\lceil j/2\rceil) + O(j+1), \qquad
  D(j) \le 3 D(\lceil j/2\rceil) + O(j+1),
\]
which solve to $F(j) = O((j+1)\log_2(j+2))$ and $D(j) = O((j+1)^{\log_2 3})$. Classical
multiplication uses the same forward factorization without uncomputation in $O(t(j+1)\log_2(j+2))$
word operations.

For field inversion in $K_t$ ($t > 1$, extended by $0 \mapsto 0$), set $q_0 = 2^{2t/3}$, compute
$b = a^{q_0} a^{q_0^2}$ and $d = ab$. Since $d^{q_0} = d$, the element $d$ lies in the subfield
$K_{t/3}$; recursively invert $d$ down to $K_1 = \F_4$ (where $a^{-1} = a^2$ for all $a\ne 0$ and
$0^2 = 0$), multiply $b d^{-1}$ ascending the tower while retaining all intermediate values, copy
the final result out, and then apply one single reversal of the entire forward computation (so
intermediate levels do not repeat compute-copy-uncompute). Since $t$ shrinks by a factor of $3$ at
each level, inversion (and hence division) takes $O(t(j+1)\log_2(j+2))$ gates and classical time,
$O(t)$ qubits, and depth $O((j+1)^{1+\log_2 3})$.

\subsection{Assembling the search circuits}

Given $n$ and $R_0 \in \{1, 2, 192(n+1)\}$ trials, choose the least $t = 3^j$ with
$2t \ge n + \lceil\log_2 R_0\rceil + 2$, so $t = O(n)$ and $j + 1 = O(L)$. Let $\ell\colon K_t \to \F_2$
extract the constant coefficient (the $x^0$ coordinate). Using $x^{2t+i} = x^i + x^{t+i}$, the
bilinear pairing matrix for $\ell(ua)$ is block diagonal with an identity block on coordinates
$\{0,t\}$ and $2\times 2$ blocks $\bigl(\begin{smallmatrix}0&1\\1&1\end{smallmatrix}\bigr)$ on
$\{i,t+i\}\times\{t-i,2t-i\}$ ($0 < i < t$). Hence the Fourier transform
$\ket{u,v}\mapsto \ket{\widehat{u,v}}$ uses $O(n)$ CNOTs and Hadamards, $O(1)$ depth, and no
ancillas.

Replacing the power-of-two field in Theorems~\ref{thm:one-two-query} and~\ref{thm:log-nonempty} by
$K_t$ (using the linear-width field hash $h_{\alpha,\beta}(y)$ from Lemma~\ref{lem:isolation} for
arbitrary nonemptiness, which adds one logical hash multiplication in $K_t$ per trial plus its
reversible cleanup) yields $O(n)$ qubits, $O(n B)$ total time and $O(L^{1+\log_2 3})$ depth per
trial, and $O(n^2 B)$ total time across the $192(n+1)$ trials of Theorem~\ref{thm:log-nonempty}.
All schedule indices, Frobenius exponents (stored reduced modulo $3t$), and sparse edge colorings
fit in $O(1)$ words of $\Theta(L)$ bits and are generated deterministically within the same time
bounds.

\section{Elementary XOR Queries in Gate-Level \texorpdfstring{$\CDQP$}{CDQP} Search}\label{app:xor}

Theorem~\ref{thm:cdqp-search} established the sharp tradeoff $Q^2 T = \Omega(N)$ for gate-level
$\CDQP$ unstructured search with controlled phase queries. Here we extend the total-cost lower
bound to designated elementary XOR queries $\ket{c,y,b}\mapsto\ket{c,y,b\oplus c f(y)}$.

\begin{proposition}[Gate-level $\CDQP$ search with elementary XOR queries]\label{prop:cdqp-xor}
In gate-level $\CDQP$ with arbitrary oracle-independent gates, controlled phase queries, and
designated elementary XOR queries (with $Q$ total queries and $T$ observed circuits, and no
classical reads), deciding empty versus singleton databases on $N = 2^n$ items with error at most
$1/3$ requires
\[
  2(T+Q)Q^2 + Q^2 \ge \frac{N}{18},
  \qquad\text{and hence}\qquad Q + T = \Omega(N^{1/3}).
\]
\end{proposition}

\begin{proof}
Because an elementary XOR query is a designated gate type in the circuit description (the
controller writes the query symbol without knowing $f$), define a circuit-indifferent theory
$\mathcal T_{\mathrm{split}}$ that splits each submitted circuit internally at every designated
XOR query: on each intervening segment (whose only database-dependent gates are diagonal phase
queries, so its gate-support components are independent of $f$), apply the circuit Dieks rule; at
each designated XOR query, apply the actual computational-basis permutation deterministically.
Composing these kernels along each circuit yields a valid circuit-indifferent theory (each step
preserves Born marginals and respects every common gate-preserved partition). Exposing the internal
split boundaries to the distinguisher can only decrease the final affinity $A_x$ between the empty
run and singleton $x$.

Between split boundaries, there are at most $T + Q$ nonempty segments, each having the same
component partition on $f\equiv 0$ and on singleton $x$. By the affinity-drop inequality
(Lemma~\ref{lem:affinity-drop}) and the standard hybrid bound $\sum_x \|\psi - \psi^x\|_2^2 \le 4Q^2$
(which holds equally for XOR queries), each segment contributes at most $2Q^2$ to
$\sum_x (1 - A_x)$. Let $I_{\mathrm{XOR}} \subseteq \{1,\dots,Q\}$ be the set of positions among \emph{all} $Q$
quantum queries (both phase and XOR) that are designated XOR queries. For any
$j \in I_{\mathrm{XOR}}$, there are $j - 1$ preceding queries of either type, so
$\sum_x \|\psi_{\mathrm{pre}} - \psi^x_{\mathrm{pre}}\|_2^2 \le 4(j-1)^2$. Let $w_{j,x}$ and
$w^x_{j,x}$ be the pre-query probabilities of enabling address $x$ on the empty run and on
singleton $x$, respectively. The deterministic permutation step changes the outgoing label only
when the incoming label enables address $x$, so its affinity drop on singleton $x$ is at most
$\sqrt{w_{j,x} w^x_{j,x}}$. Since
$\sqrt{w^x_{j,x}} \le \sqrt{w_{j,x}} + \|\psi_{\mathrm{pre}} - \psi^x_{\mathrm{pre}}\|_2$,
Cauchy--Schwarz gives
\[
  \sum_{x=1}^{N} \sqrt{w_{j,x} w^x_{j,x}}
  \le \sum_{x=1}^{N} w_{j,x}
    + \left(\sum_{x=1}^{N} w_{j,x}\right)^{1/2}
      \left(\sum_{x=1}^{N} \|\psi_{\mathrm{pre}} - \psi^x_{\mathrm{pre}}\|_2^2\right)^{1/2}
  \le 1 + 2(j-1) = 2j - 1.
\]
Summing over $j \in I_{\mathrm{XOR}}$ gives at most $\sum_{j=1}^Q (2j-1) = Q^2$. Adding the at most $T+Q$
segments yields $\sum_x (1 - A_x) \le 2(T+Q)Q^2 + Q^2$. On the other hand, distinguishing each
singleton $x$ from the empty database with total variation at least $1/3$ requires
$1 - A_x \ge \TV^2/2 \ge 1/18$ by~\eqref{eq:tv-affinity}, giving $N/18 \le 2(T+Q)Q^2 + Q^2$.
\end{proof}

\begin{remark}[Theories seeing only gate matrices]\label{rem:matrix-only-xor}
On the empty database, an XOR query acts as the identity matrix, so $\mathcal T_{\mathrm{split}}$
uses the query designation rather than the gate matrix alone. If one restricts attention to
circuit-indifferent theories that depend only on the list of gate matrices, splitting at every
monomial gate (every gate with one nonzero entry per column) yields the same proof with $T+G$ in
place of $T+Q$, giving $Q + T + G = \Omega(N^{1/3})$ where $G$ is the total gate count.
\end{remark}